\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,vmargin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage{microtype}
\usepackage{xcolor,tikz,needspace}
\definecolor{refblue}{RGB}{0,32,193}
\definecolor{linkink}{RGB}{14,81,100}
\definecolor{rededge}{RGB}{146,54,32}
\definecolor{unused}{RGB}{157,53,33}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,
  pdfauthor={Ruilin Shi},pdftitle={A 49/20 Bound for Tuza's Conjecture},
  pdfsubject={Triangle packing and covering in finite simple graphs}]{hyperref}
\usepackage{enumitem}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\K}{\mathcal K}

\newcommand{\bk}[2]{#1\mid #2}

\title{A $49/20$ Bound for Tuza's Conjecture}
\author{Ruilin Shi\thanks{Department of Mathematics, Duke University, Durham, NC 27710, USA.
\href{mailto:ruilin.shi@duke.edu}{\texttt{ruilin.shi@duke.edu}}}}
\date{\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
Let $\nu$ be the maximum number of pairwise edge-disjoint triangles
in a finite simple graph $G$ and $\tau$ the minimum number of edges
meeting every triangle. Tuza conjectured that $\tau\le 2\nu$.
We prove $\tau\le (49/20)\nu$. More precisely, for $\nu>0$,
\[
  20\tau\le 49\nu-
  \max\left\{\kappa,\ c\sqrt{\nu},\ \frac{c_1\nu}{4\Delta}\right\},
\]
where $\Delta$ is the maximum degree of $G$, $\kappa$ counts the
components of the graph on its triangles in which adjacency means
sharing an edge, and $c,c_1>0$ are explicit absolute constants.
The bounds have been formalized in Lean~4.

We choose edge-disjoint subgraphs, each a triangle or a pair
of triangles sharing an edge. We compare a deterministic
cover with one obtained from a random cut. The cost of omitting
edges from the first cover guides the choice of corrections in
the second. When several triangles require the same correction,
we charge it only once. On one branch of the cut, after fixing
the auxiliary choices, we bound the cost by a sum of at most
$30\nu$ integer-valued functions, each depending on at most
$21$ vertex colors. This yields the square-root and
degree-dependent savings.
\end{abstract}
\begin{center}
\end{center}

\section{Introduction}\label{sec:intro}
How many edges must we delete from a graph to destroy every
triangle? The presence of many edge-disjoint triangles gives a
lower bound. The question is how far that lower bound can be
from the number of edges we need.

A \emph{packing} is a collection of pairwise edge-disjoint triangles.
A \emph{cover} is a set of edges meeting every triangle. Write
$n=\nu(G)$ for the maximum size of a packing and $t=\tau(G)$ for the
minimum size of a cover. We have $n\le t\le3n$, since the union of
a maximum packing meets every triangle. Tuza conjectured that
$t\le2n$~\cite{eger,tuza}. The factor two would be sharp, as $K_4$ has
$n=1$ and $t=2$.

\begin{theorem}\label{main}
Every finite simple graph $G$ satisfies
\[
                           \tau(G)\le\frac{49}{20}\nu(G).
\]
\end{theorem}

Section~\ref{sec:finish49} proves Theorem~\ref{main}.
In Section~\ref{sec:square-root}, Theorem~\ref{thm:general-root} gives the square-root saving
and, by integrality, one unit per triangle component. Corollary~\ref{cor:spread} gives the degree-dependent saving.
The conjectured factor two remains open here. See
p.~\pageref{sec:formal} for the \href{https://github.com/shiruilin2026/tuza-lean}{Lean~4 formalization}.

\subsection{Previous work}
Haxell~\cite{haxell} obtained the factor $66/23$ by relating
triangle packings to a coloring of the edges. The preprints of
Yi~\cite{yi} and Wang~\cite{wang} give $63/22$ and $165/59$,
respectively. Both exploit restrictions on triangles with
two edges of one color and the third of another. Hughes~\cite{online}
obtains $81/29$, with a strict improvement from the constant
bit assignment. Eriksson~\cite{eriksson} gives a further
refinement of the coefficient. Vuong~\cite{vuong} obtains $8/3$
using a maximum packing, two auxiliary packings and five covers.
For the graph whose vertices are triangles and whose adjacencies
are shared edges, write $\kappa$ for the number of connected
components. Song~\cite{song} gives $27t+\kappa\le72n$.
The smaller factors in that paper, including $157/59$, have
additional hypotheses.

Krivelevich~\cite{krivelevich} established two fractional forms
of the conjecture. In a fractional packing each triangle receives
a nonnegative weight, and the weights of the triangles containing
any one edge sum to at most one. A fractional cover gives
nonnegative weights to edges summing to at least one on each
triangle. If $n^*$ and $t^*$ denote the maximum and minimum total
weights, respectively, then $t\le2n^*$ and $t^*\le2n$.
Chapuy, DeVos, McDonald, Mohar and Scheide~\cite[Theorem~1.6]{chapuy}
give a square-root improvement in the fractional comparison.
Our square-root term uses the integral packing number. We start
from the constant bit assignment used for strictness by Hughes
and exploit the small number of bits in each purchase.

We retain the optimization rule and several exchanges from
the author's work on pairs of triangles~\cite{shi}. We prove
them here. Our main change is to count a shared correction
once on the union of the events that require it.

\subsection{How the two covers interact}
Consider two triangles $uvx,uvy$ sharing $uv$. They use five edges
but contribute only one member to a packing. Taking $uv$ covers
both. If $xy$ is also an edge, taking $xy$ covers the other two
triangles on these vertices. This observation leads to the first
cover. We choose a family of single triangles and such pairs,
called books, with disjoint edge sets. We take all edges of the
singles, the shared edges of the books and their existing opposite
edges. Section~\ref{sec:end} bounds the additional cost of triangles
across three books in terms of the difference between $n$ and the
number of groups.

For the second cover, assign each vertex a bit, independently
and with equal probabilities for zero and one. A triangle
always has an edge whose endpoints agree. Taking all such edges
inside the family can still miss a triangle using an outside edge.
The optimization ensures that, after dealing with the books, each
remaining triangle can be corrected at a single. The difficulty
is that a triangle can involve two singles. Insisting that both
correct it throws away the saving. Letting each rely on the other
can leave it uncovered.

Two devices resolve this conflict. First, at a single where removing
an edge from the first cover exposes a choice of two other edges
to buy, we allow fractional purchases temporarily. The dual weights
give probabilities for assigning responsibility in the cut.
Second, a fixed edge shared by several possible corrections can
be purchased only when needed. For example, if two different
triangles require the same edge to cross and each has one further
independent fair test, two separate purchases have expected cost
$1/2$. One shared purchase costs $(1/2)(1-1/4)=3/8$.
Some of the actual tests share vertices. Section~\ref{sec:tickets}
identifies the dependencies and treats the cases where the product
calculation fails.

\paragraph{Organization.}
Sections~\ref{sec:groups}--\ref{sec:fans} establish the exchange
rules. Sections~\ref{sec:end} and~\ref{sec:overlap-prices} reduce
the comparison to local costs. For a first reading, proceed
to Section~\ref{sec:finish49} for the sum of these costs and
use Appendix~\ref{app:guide} to locate each case.
Section~\ref{sec:square-root} derives the additional savings.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{The optimized family}\label{sec:groups}
Throughout we work with finite simple graphs. We identify a
triangle with its edge set. Unqualified disjointness of
triangles means edge-disjointness. Two disjoint edges have no
common endpoint. Local vertex names in an exchange, such as
$d$, may also occur as numerical parameters elsewhere. The
letters $n,t$ in inequalities between the two graph parameters
retain the meanings above. All terminating decimals denote
exact rational numbers.
\subsection{Singles and books}

Write $xyz$ for the triangle on $x,y,z$. A \emph{group} is a single triangle, called a \emph{single}, or a two-page book $\bk{uv}{x,y}$ consisting of the pages $uvx,uvy$ on four distinct vertices. The base is $uv$, the tips are $x,y$, the spokes are $ux,vx,uy,vy$ and the closing pair is $xy$, called the closing when present. The two pages of a book are called opposite. We treat a single as its own sole page. A group's \emph{support} is the union of the edge sets of its pages. We say the group supplies each of these edges. A family of groups is \emph{feasible} if their supports are pairwise disjoint. The groups may have vertices in common. For a family of $p$ groups containing $a$ books write
\[
       s=p-a,\qquad C=\max(3p+a),\qquad B=\frac{5p+a}{2}.
\]
Here the maximum is over feasible families. Singles score three, books four. Thus it costs one point to replace a book by one page, and attaching a second page to a single gains one. Taking one page per group gives $p\le n$. The \emph{core} consists of all edges of singles and all bases. Write $D$ for the number of distinct existing closings outside the core, including closings that are spokes. Take all of them as a supplement to the core. The core and its supplement together cover every internal triangle, meaning one whose vertices lie among the four vertices of some book, since any such triangle avoiding the base contains the closing. The choice of a family below is independent of this supplement.
Choose a family attaining $C$ with the fewest groups. This is our only optimization rule. Unless stated otherwise $p,a,s,D,B$ refer to this family after the normalization in Section~\ref{sec:release}. Put $d=n-p\ge0$. A maximum packing, viewed as a family of
singles, shows that $3p+a\ge3n$. We use this also in the form
$a\ge3d$.

An \emph{exchange} removes some of the chosen groups and inserts
others whose supports are disjoint from one another and from all
groups left in place. The gain is the new score minus the old score.
We obtain a contradiction from a positive gain or from zero gain
with fewer groups. A local change preserving both quantities
gives another optimum.
\subsection{Blocks and contacts}
In any family of score $C$ let $O$ be the union of the supports. For each distinct closing outside $O$ choose one book with that closing and augment its support by the closing. The resulting copies of $K_4$ are called \emph{blocks}. Write $O^+$ for the enlarged union. A block is edge-disjoint from every other block and from the remaining groups. In particular, a block meets a single in at most one vertex. Its triangles are its faces. To avoid any one prescribed block edge, we may orient the book in the block to consist of the two faces avoiding this edge, based on the opposite edge. Here opposite means having no common endpoint. To avoid several edges at the same vertex we may retain just the face away from that vertex, losing one point. A book outside the blocks is \emph{ordinary}. Its closing, if present, belongs to $O^+$.

The following terminology accommodates several colorings of the edges. All single edges and ordinary spokes are blue. Certain ordinary bases, called released bases, may also be blue. The other ordinary bases are compulsory for the cover. All edges outside $O^+$ are red, as are specified edges of blocks. All other edges are uncolored. A \emph{contact} is a triangle having one red edge and two blue edges in distinct groups. A contact meets a single if it uses one of its edges. At a single $S$ met by a contact the vertex outside $S$ is the contact tip and the other blue group is its partner.

An \emph{input} at an ordinary book is a spoke that is the closing of an ordinary book. At a block it is any edge that is the closing of an ordinary book. For each selected input choose one such source book and release its base. The \emph{target} is the ordinary book supplying that spoke or the block containing that edge, even when the edge is outside the support of the book in the block. All selected inputs are distinct. As in Figure~\ref{fig:book}, rotating a source $\bk{uv}{x,y}$ to $\bk{xy}{u,v}$ introduces just the input $xy$ and frees $uv$. Neither $u$ nor $v$ lies in the target. Otherwise the two groups share three vertices, on which each has at least two support edges, an impossibility. In particular a triangle on the released base has no target edge. When an exchange needs an edge of a retained group, we call this a \emph{request} to free the edge. For instance, a source rotation requests its input from the target. Adjusting the target means changing it to avoid the requested edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.94, line cap=round]
\foreach \xpos/\basepair in {0/0,6.6/1}{
 \begin{scope}[shift={(\xpos,0)}]
 \coordinate (u) at (-1.46,0);
 \coordinate (v) at (1.46,0);
 \coordinate (x) at (0,1.07);
 \coordinate (y) at (0,-1.07);
 \draw[line width=0.9pt] (u)--(x)--(v)--(y)--cycle;
 \ifnum\basepair=0
    \draw[densely dashed,gray] (x)--(y);
    \draw[line width=1.6pt,linkink] (u)--(v);
 \else
    \draw[densely dashed,gray] (u)--(v);
    \draw[line width=1.6pt,linkink] (x)--(y);
 \fi
 \foreach \point/\pos in {u/left,v/right,x/above,y/below}{
   \fill (\point) circle (1.65pt) node[\pos] {$\point$};}
 \end{scope}
}
\draw[->,line width=0.75pt,linkink] (2.24,0)--node[above]{\small rotate} (4.36,0);
\end{tikzpicture}
\caption{Rotating the book $uv\mid x,y$ when $xy$ is present.
The heavy edge is the base, the dashed pair is outside the
support, and the four spokes stay fixed. If $xy$ belongs to
another group, that group must first make it available.}
\label{fig:book}
\end{figure}

\begin{lemma}\label{external}
Suppose no input in a block is red. Every triangle that is not a block face and avoids compulsory bases has at least two blue edges. If it contains a red edge it is a contact.
\end{lemma}
\begin{proof}
Such a triangle uses at most one edge in each block. Orient each touched block away from the touched edge. If no support edge remains on the triangle it may be added. If only one remains, it permits an attachment to a single, or dropping a page at an ordinary spoke and inserting the triangle. For a released base, rotate its source and retain a page or face avoiding the input at its target, which is untouched by the triangle. Adding the triangle again strictly improves the score. Thus there are at least two blue edges. Two edges from one page determine that page. Two incident spokes on different pages determine a triangle on their closing, which belongs to $O^+$ and cannot be red.
\end{proof}
\section{A cover saving on the distinct closings}\label{sec:release}

We first prove a bound using a fair coin. To \emph{buy}, \emph{pay
for} or \emph{take} an edge means to put it into a proposed cover
at a cost of one. Unless an explicit joint payment is made, we
count repeated purchases with multiplicity. An upper bound on the
mean cost gives the same upper bound on $t$, since the union is
a cover for each outcome. In the notation of Section~\ref{sec:groups}
the preliminary bound is
\begin{equation}\label{price}
                t\le B-D/2.
\end{equation}
In the \emph{full coloring}, select every input at every target, releasing one source base for each.
We call the corresponding construction of a cover the
\emph{full cut}. We will first choose which end of a
contact must correct it if the initial cover misses it.
The common coin will choose between two rules at blocks with
no inputs, called \emph{inputless} blocks. In a block $K$ let $J_K$ be its graph of inputs on all four vertices. Color every block edge outside $J_K$ red.

\subsection{Which contacts can occur together?}
The \emph{incidence} of a contact at a single is the pair of
the contact and that single. We call the edge of the single in
this pair the \emph{demand}. We also use this term for an edge
under consideration with its entire list of contacts, possibly
empty. At a single $S$, group all contacts with red edge in the same block into one class per block. For edges outside $O^+$ group contacts by the red edge itself. Each block meets $S$ in at most one vertex. Two contacts on different edges of $S$ with equal tips necessarily use the same red edge. Otherwise the two red edges would form a triangle with the third edge of $S$, contrary to Lemma~\ref{external}. Thus choosing three contacts on the three edges of $S$ in distinct classes gives three distinct tips and pairwise edge-disjoint triangles. Call such a choice a \emph{transversal at $S$}.

Pair two released sources when the inputs they represent are opposite edges at one target. These pairs are disjoint as pairs of sources, since a source has just one closing and each edge has at most one opposite in its target.

\begin{lemma}\label{structured}
Every contact meets a single. In a transversal at a single $S$, two of the partners are paired sources, used on their bases, with different base endpoints in $S$. The remaining partner is a single.
\end{lemma}
\begin{proof}
For a contact using two ordinary books, free a spoke by dropping its page, or free a released base by rotating the source and adjusting its target. Each target misses both endpoints of its source base, so it contains no edge of the contact. A block on its red edge can therefore omit it freely. If the targets are distinct, or a common target can retain a page or face avoiding the inputs, we can insert the contact for three points at a cost of at most two.

Otherwise both bases occur and share a vertex $u$. Their inputs are disjoint since a common endpoint would give a shared spoke at $u$. Write the sources as $\bk{ur}{a,x}$ and $\bk{us}{b,y}$, with target $\bk{ab}{x,y}$, orienting a block target this way if necessary. Replace the three books by
\[
               urs,\quad rax,\quad sby,\quad uay,\quad ubx .
\]
These triangles are disjoint. All edges except the red edge $rs$ lie in the three old groups or their target block. The score increases from twelve to fifteen. This proves the first assertion.

Consider a transversal $T_1,T_2,T_3$ at $S$. A partner used on a base has just one vertex in $S$, since that endpoint of the base is adjacent in its support to its other three vertices. Its closing therefore avoids $S$, hence lies on none of the $T_i$, all of whose edges touch $S$.

In fact a base contact at $S$ cannot target a block meeting $S$ in even one vertex. Suppose the source is $\bk{ur}{x,z}$, the target block is on $x,z,y,w$, and $S=uyv$. Here $u,r$ lie outside the target, and $v$ also lies outside it. For a contact $uvr$ with red edge $vr$, replace the single and the two books by the four singles $uvr,uyx,rxz,yzw$, scoring twelve against eleven. For a contact $uyr$ with red edge $yr$, keep $S$ and replace the two books by $urx,yrz$ and $\bk{xw}{y,z}$, scoring ten against eight. In both cases a further block containing the red edge can omit it at no cost.

Consequently no block target has to avoid a red edge used in a transversal. Every other block bears at most one used red edge by distinctness of the classes, and may omit that edge freely.

Suppose first that the partners are distinct. Remove $S$ and take $T_1,T_2,T_3$ as new singles. Attach each single partner to its corresponding triangle. Retain the other page of each spoke partner as a single, and plan to rotate every base partner. If $k$ partners are books and $b$ of these are used on bases, the old score was $12+k$ and the planned score before target adjustments is
\[
                9+(3-k)+3(k-b)+4b=12+2k+b.
\]
At a block where the requested inputs form a star, retain a face avoiding them. At an ordinary book receiving inputs on one page, proceed as follows.
\begin{itemize}
\item If it is not a partner, keep the other page, losing one point.
\item If it is a base partner, retain only its rotated face at its base endpoint in $S$. The incoming spokes avoid $S$ and so miss that face. This costs one point.
\item If it is a spoke partner, keep the planned page if possible. Otherwise the page avoiding the inputs contains the used spoke. Attach this page to the corresponding $T_i$ in place of keeping a separate single. This costs two points and that $T_i$ has no other attachment.
\end{itemize}
These decisions work simultaneously, including around a cycle of targets. Each edge introduced by a rotation is the corresponding input in its named target, distinct sources introduce distinct edges, and each retained group avoids all the requested incoming edges. The only other possible intersections with retained groups are the prescribed blue edges and red block edges, already accounted for.

If all targets admit these choices and $j$ of them are spoke partners, the net gain is at least $k+b-b-j=k-j$. It is positive for $k>0$, since $j\le k-b$ when $b>0$ and $j=0$ otherwise. For $k=0$ the score ties and the number of groups falls by one. This contradicts the minimality of $p$.

If a target does not admit the stated choices, it receives at least two requests. Discarding it costs at most four points against the plan. If that target was itself a source, cancel its outgoing request. Avoidance of a cancelled request elsewhere causes no harm. For $k=3,b=2$ the gain is at least $5-4$, and for $k=b=3$ it is at least $6-4-1$. Thus $k=b=2$. The target has two requested inputs, either on different pages of an ordinary book or opposite in a block.

For completeness consider repeated partners. Write $\mathbf1_A$ for the indicator of a condition $A$, equal to one if it holds and zero otherwise. If one partner $P$ occurs twice, and a different one $E$ once, use the three $T_i$ as singles. Discard a repeated single. A repeated book can still give at least one point. With a base and a spoke, attach the page avoiding the spoke to the contact using the base. With two spokes on the same page keep the other page. With spokes on different pages attach one page to the contact on its spoke. If $E$ is single attach it, and if used on a spoke keep its avoiding page. These contributions strictly exceed the old score $9+\mathbf1_{P\text{ book}}+\mathbf1_{E\text{ book}}$ when added to the nine new points. If $E$ is used on a base, rotate it, discard $P$ and pay at most one at the target, for at least twelve points against at most eleven. No rotation is required at the repeated partner. Finally one partner cannot serve three times. It would have to contain two vertices of $S$ and all three distinct tips.

It remains to check the geometry when $k=b=2$. If both sources have the same base endpoint $u$ in $S$, their inputs are opposite. With the labels from the five-triangle exchange and $S=uvw$, replace $S$ and the three books by the six singles
\[
                uvr,\quad uws,\quad rax,\quad sby,\quad uay,\quad ubx.
\]
This gains three. If the two inputs are adjacent on different ordinary pages, write the target as $\bk{ab}{x,y}$, the sources as $\bk{ur}{a,x},\bk{vs}{a,y}$, and $S=uvw$. Up to symmetry the following table gives replacements.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Base contacts & New singles & New book\\
\midrule
$uwr,vws$ & $uva,uwr,vws,ays$ & $\bk{ax}{b,r}$\\
$uvr,vws$ & $urx,vws,abx,ays$ & $\bk{va}{u,r}$\\
\bottomrule
\end{tabular}
\end{center}
In each row the supports are disjoint and use only old support edges and the indicated red edges. The base endpoints $u,r,v,s$ are outside the target and distinct, and $w$ can coincide with $b$ but with no other target vertex. The score increases from fifteen to sixteen. In both exchanges any red block edges used can be omitted by reorientation since the contacts belong to different classes. This leaves exactly the asserted case.
\end{proof}

\subsection{Assigning the exceptional contacts}
Call a contact incidence at $S$ \emph{dispensable} if the contact occurs as the one with a single partner in some transversal at $S$. The next lemma allows all such incidences to be discarded simultaneously.
\begin{lemma}\label{assign}
No contact has two dispensable incidences.
\end{lemma}
\begin{proof}
Suppose otherwise. Write the singles as $S=uvx$, $T=uwy$, and their common contact as $W=uvw$ with $vw$ red. The five vertices are distinct. In a certifying transversal at $S$ the two other contacts, on $ux,vx$, use a pair of sources by Lemma~\ref{structured}. Their tips differ from $w$. Similarly the two candidates on $uy,wy$ at $T$ use a pair of sources and have tips different from $v$. Within each triple all red classes differ. A block target of either pair is disjoint in vertices from the corresponding single because the two opposite inputs span its vertices and both avoid the single.

Neither $vy$ nor $wx$, if present, is red or in a block. Otherwise $vwy$ or $vwx$ would contradict Lemma~\ref{external}. The two source pairs are distinct. A shared base not incident to $u$ would have to be $xy$, by the excluded tips. At $S$ this would require $uy$ or $vy$ red, impossible. But only one source per pair can have its base through $u$. Since pairs form a matching, the four sources are distinct.

Choose one candidate $A$ at $S$ and one $Y$ at $T$. Temporarily forbid a choice if they share an edge or use the same red block. Among the four possible choices the following list accounts for all conflicts.
\begin{enumerate}
\item The pair on $ux,uy$ can share an edge $ud$ through an equal outside tip, or use the same red block through $u$. No other pair can use a common red block through $u$, as a block meets each single at most once. If the two source pairs have the same target, a shared edge $ud$ is impossible. Indeed inputs from distinct opposite pairs at the same target are adjacent. Their sources cannot share a base endpoint because of the spoke to the common input vertex. Yet $ud$ would be the same base twice or else red with $d$ on both bases.
\item Apart from this, a common edge could only be $xy$ for the candidates on $vx,wy$. A tip $y$ on $ux$ is impossible since $uy$ is a single edge, and similarly for $x$ on $uy$. Tips $w,v$ have already been excluded. A shared $xy$ must be red.
\item A shared red block avoiding $u$ contains a vertex of $\{v,x\}$ and one of $\{w,y\}$. It contains neither $vy$ nor $wx$, and a block containing $vw$ would repeat the class of $W$. Thus it contains $xy$. There is at most one such block, which occurs at most once on each side. If there is a shared red edge $xy$ then either it lies outside all blocks or this very pair of candidates accounts for that block. So the last two items together forbid at most one choice.
\end{enumerate}

For distinct targets choose an unforbidden pair. The same works for a common block target, since the two inputs are then incident. For a common ordinary target two choices use the same page. Prefer an unforbidden one of these. If both are forbidden one must be the pair on $ux,uy$ in the first item. Use this pair. As just shown, its contacts do not share an edge. Their two red edges lie in a common block and are both incident to $u$. Keep the face opposite $u$, losing one point. This block is distinct from the block of $W$, if any.

Remove $S,T$ and insert $W,A,Y$ as singles. Rotate both chosen sources. The two inputs introduced by these rotations are distinct ordinary spokes or nonred block edges, hence avoid the three insertions. A common ordinary target keeps the other page. A common block target misses both singles and keeps a face avoiding both inputs. For separate targets, a block targeted from $S$ misses $S$, so the only other possible request there is the red edge of $Y$. This red edge meets the chosen input, since the opposite of that input is itself an input from the unchosen mate. Thus one face suffices. The same holds on the other side. At a separate ordinary target retain an avoiding page. If it is the other source, retain only its rotated face at the base endpoint away from the incoming spoke. This prescription works simultaneously in either direction. Other blocks on a used red edge can omit it freely. There are at most two lost points, including the possible extra loss at the block through $u$ in the common-target case. The three insertions gain three over the two deleted singles, a contradiction.
\end{proof}

\subsection{The cut and the prices}
For this preliminary cover discard all dispensable incidences. The basic and full lists defined in the next section retain all incidences. A contact still occurs at some single by Lemmas~\ref{structured} and~\ref{assign}. For each single $S$ make a bipartite graph whose parts are its three edges and the red classes of its remaining contacts. Each contact joins its edge in $S$ to its class. When
more than one contact joins the same pair, one edge of the
bipartite graph suffices. No matching saturates the three edges, since such a matching would witness a transversal in which the incidence at $S$ of the contact with a single partner should have been discarded. By Hall's theorem some nonempty left subset $L$ has at most $|L|-1$ neighbors. To see this, take a maximum matching and start at the unmatched left vertices. Follow unmatched edges to the right and matched edges to the left. Each reached right vertex is matched, since switching matched and unmatched edges along a shortest path to an unmatched right vertex would increase the matching. Take $L$ to be the reached left vertices. Every neighbor of $L$ is reached, and its mate is in $L$. The unmatched starting vertices then give the strict inequality. The left vertices outside $L$ together with its neighbors meet every edge of the bipartite graph. There are at most two of these choices.

Give the vertices independent fair bits, taking values zero and
one with equal probabilities. Thus every assignment on $k$ distinct
vertices has probability $2^{-k}$. We write $\Pr(A)$ for the
probability of an event $A$ and $\mathbb E X$ for the mean of a
random variable $X$, weighting its possible values by their
probabilities. Conditioning on an event of positive probability
restricts to that event and divides the weights by its probability.
In particular, after fixing the bits on any prescribed vertex set,
the remaining bits are still independent and fair. We add expected
costs by linearity, even when two costs depend on some of the same
bits.

The assignment partitions the vertices into two
classes, which we call a cut. A block is \emph{balanced} when it
has two vertices of each bit. A face cover is a set of edges
meeting all four faces of a block. An edge is crossing if its ends differ in bit. Take all compulsory bases and all noncrossing edges of $O^+$ outside the blocks. In each block with a balanced split take its two noncrossing edges. Otherwise take a face cover containing every noncrossing input, as specified below. Thus every noncrossing block edge that is not red is paid. By Lemma~\ref{external} the only possible missed triangles are contacts with two crossing blue edges and an unpaid noncrossing red edge.

For a chosen left vertex pay its edge if crossing. For a chosen class consisting of an outside red edge, pay it if noncrossing. Each costs $1/2$ in expectation. A chosen block class involves only the two edges of $S$ through the vertex $v$ common to the block and $S$. Pay each of these edges only if a contact in that class on the edge still needs attention. An omitted noncrossing red edge through $v$ requires at least three vertices of the block to have the bit of $v$, an event of probability $1/2$. The other endpoint of the single edge lies outside the block and independently makes it cross with probability $1/2$. The two payments together cost at most $1/2$ in expectation. Thus one expected unit per single suffices, and the union of all payments is a cover.

Before savings, the charge is $5/2$ per single, including corrections, and three per book (one compulsory base and four half-spokes, or six half-edges of a block). Each released base saves $1/2$. All noncrossing edges in a block would have expected cost three. We now specify the rule for blocks.

For our fixed optimizing family we make the following normalization \emph{before} computing $D$. In every block with at least one input choose an input as the base of the book, omitting the edge opposite this base. This is just a reorientation, so neither the score nor the number of groups changes. All blocks remain valid. Their six-edge sets and $O^+$ are unchanged. Each new block closing lies outside the new union $O$ of the supports and all such closings are distinct. Every ordinary closing is still in $O^+$, so if outside the new $O$ it is a block closing and we can use the reoriented book as its representative. Thus all ordinary books, all singles, all input graphs and the full coloring remain unchanged.

Let $I$ denote the number of inputs on ordinary books, $\K$ the set of blocks and $k_0$ the number of blocks with no input. We have
\[
                D\le I+\sum_{K\in\K}|E(J_K)|+k_0.
\]
Indeed, take the distinct closings outside the core. Within a block they belong to the inputs together with the block's own closing. When the input graph is nonempty at least one input is now in the core.

On blocks with an input take all noncrossing edges, of expected cost three. For all blocks without inputs use \emph{one} common fair coin, independent of the vertex bits. On heads take all noncrossing edges in all these blocks. On tails take two opposite edges in each. At a balanced split take the two noncrossing edges. At every other split use a uniformly random opposite pair, independently at each such block and independently of the vertex bits and the random priorities used later. Either rule covers every face, and the expected cost at an inputless block is $5/2$. Since each input saves half a unit by a release, total savings are at least $D/2$. This proves~\eqref{price}. We call heads the \emph{all-edges case} of the full cut, meaning that every noncrossing block edge is taken.
A contact is \emph{active} if both of its blue edges cross.
If $k$ distinct contact tips on one demand are tested for activation,
the chance of at least one activation is $(1-2^{-k})/2$, by
conditioning on the bits at the demand. The same holds for a fixed
exterior red and distinct third vertices.
\section{Short lists at singles}\label{sec:single}
The full coloring allows us to save half an edge for each
released base, but it also introduces new contacts. We compare
its lists to those obtained by requiring every ordinary base
and taking all noncrossing block edges.

In the \emph{basic coloring} only the single edges and ordinary spokes are blue. Only the edges outside $O^+$ are red. We call the latter edges \emph{exterior}. Basic contacts are full contacts. A basic or full list at an edge of a single comprises the tips of all its contacts in the corresponding coloring. The tip specifies the triangle uniquely. An \emph{addition} is
a full contact absent from the basic list. The length of a list
is its number of tips. A list grows if it receives an addition. Call a contact used on an edge in an exchange a \emph{witness}. A book contact has a book partner. According as its blue edge in the partner is a spoke or a released base, it is a spoke or base contact.

Call an edge \emph{loose} if exterior or in a block. A red edge of a block in the full coloring is a \emph{mark}. A \emph{reserve} on a single edge is a triangle whose other edges are a single edge or ordinary spoke, and an edge of a block playing the role of a red edge. A \emph{marked reserve} is one whose block edge is a mark.
It is a full contact. We also allow reserves on block inputs for local exchanges, in which we specify which edges of a block have to be avoided.

No triangle on a single edge or an ordinary spoke has both remaining edges loose. Indeed the two loose edges cannot lie in one block, since then that block would contain the third edge as well. Reorienting the affected blocks away from these edges would allow an attachment to a single or the replacement of a book by two singles. In particular, two contacts on different edges of a single with the same tip have the same red edge. This holds also with reserves, taking the block edge as red. A tip cannot occur on all three lists, since the three edges to that tip cannot be pairwise of opposite colors. An exterior red edge used at a single determines the contact tip.

The three basic lists have no system of distinct representatives, that is, no choice of one tip per list with all three tips distinct. Such a choice would give distinct exterior red edges, hence a transversal without bases, contrary to Lemma~\ref{structured}. More generally, a transversal at a single cannot contain just one base contact or none. If no base is involved this last assertion also holds when we allow reserves even on block inputs and group all red edges by the same classes as before. Indeed each block used by the transversal has to avoid just one edge, and there are no target requests. We first record some further restrictions independent of the basic list sizes.

\begin{lemma}\label{two-book}
At a single the following hold in the full coloring.
\begin{enumerate}
\item On any one edge the base contacts have distinct red classes and their inputs are pairwise vertex-disjoint.
\item On two different edges a base contact and a spoke contact cannot have different red classes. Two base contacts of different classes must be paired.
\end{enumerate}
The base--spoke assertion also holds with a reserve on a spoke in place of the spoke contact.
\end{lemma}
\begin{proof}
If two base contacts on the same edge $ax$ share a class it comes from a block containing, say, $a$ and both tips $u,v$. Then $xu,xv$ are released bases and $uv$ is in the block. The proof of the two-book exclusion in Lemma~\ref{structured} applies to $xuv$, even if $uv$ is an input. Neither target can be this block since the targets miss $u$ and $v$, respectively. Hence the block can omit $uv$. If the inputs of two base contacts on the same edge $ax$ meet at $c$, their bases cannot share an endpoint, by disjointness of the spokes to $c$. Write the books as $\bk{au}{c,i}$ and $\bk{xv}{c,j}$ with $xu,av$ red. Replace them by $aui,xvj,avc,xuc$. These singles are disjoint, since $i\ne v$ and $j\ne u$ by the red edges. Their score is twelve against eight. The red edges, if marked, can be omitted in different blocks.

For the second part, choose the two contacts of distinct classes. They have distinct tips. Any marked edges or the block edge of a reserve can be freed independently by reorientation, since a block containing such an edge meets the single and cannot be targeted by one of these base contacts, by the block exclusion in Lemma~\ref{structured}. Two base contacts could replace the single for a gain of three before adjusting their targets. Separate targets, inputs on one page or incident inputs at a block allow both rotations at a cost of at most two. Even if a target is itself a source its rotated face at the base endpoint in the single avoids the incoming spoke. Adjacent inputs on different pages are excluded by the two-row table in Lemma~\ref{structured}, which uses just these two contacts. Thus the inputs must be opposite.

For a base and a spoke let $S=axy$, with contact $axu$ on the released base $\beta u$ of $B_1$, where $\{\alpha,\beta\}=\{a,x\}$ and $\alpha u$ is red. If the spoke is in $B_1$, rotate $B_1$ retaining the face avoiding the spoke, and adjust its target, at total cost at most two. If it is in a third book the separate adjustments again cost at most two. For a spoke on the same page as the input, retain the other page. All these possibilities give a strict gain.

There remains an ordinary target with input $cd$, where $c$ is a base endpoint, and the used spoke on its opposite page. Neither $\beta$ nor $u$ lies in the target. Nor can $\alpha$ lie there. It would have a spoke to some endpoint $e$ of $cd$, giving a two-book contact $\alpha ue$. Thus the spoke in the second contact is $yv$ with $av$ red. If $v$ equals $c$ or $d$, then for $\beta=a$ the edge $av$ would be a spoke. For $\beta=x$ the red edges $au,av$ would form a triangle with the spoke $uv$, also impossible. Thus the seven vertices are distinct. Use the following groups in place of $S,B_1$ and the target.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
$\beta$ & Target base & Three singles & One book\\
\midrule
$x$ & $yc$ & $axu,ayv,cdu$ & $\bk{xy}{c,d}$\\
$x$ & $vc$ & $axu,ayv,cxy$ & $\bk{cd}{u,v}$\\
$a$ & $yc$ & $axu,ady,cdu$ & $\bk{cv}{a,y}$\\
$a$ & $vc$ & $adv,cdu,cvy$ & $\bk{ax}{u,y}$\\
\bottomrule
\end{tabular}
\end{center}
Each row uses only the old supports and the two specified red edges. These disjoint groups score thirteen against eleven, concluding the proof.
\end{proof}

For an edge $xy$ of a single an \emph{ordinary choice} is a triangle $xyd$ with $xd,yd$ spokes of different ordinary books. The next lemma relates these books to any contact on a released base.

\begin{lemma}\label{baserigid}
At $S=xyz$ fix an ordinary choice $R=xyd$. Suppose $xzr$ is a full base contact and there is a full contact on $yz$ with a single partner and a different red class. Then the source of $xzr$ is the book on $xd$, with base $xr$ and tip $d$. Its target is the book on $yd$, with $d$ a base endpoint.
\end{lemma}
\begin{proof}
Write the source as $U=\bk{\beta r}{p,q}$, with $\{\alpha,\beta\}=\{x,z\}$ and $\alpha r$ red. Then $r\ne d$ since $xd$ is a spoke. The input $pq$ misses $S$ in vertices, and its target avoids $\beta,r$. If a block, the target misses $S$ altogether by Lemma~\ref{structured}. The contact $A$ on $yz$ in the hypothesis has tip different from $r$ and $d$, since $yd$ is a spoke. Thus $A,xzr,R$ are disjoint. No red block used is a target here.

In place of $S$ insert $xzr,R$ and attach $A$ to its partner. This gains four points before paying for books. Rotate $U$ onto $pq$, which appears in none of the new triangles. If $U$ supplies a spoke of $R$ keep only the rotated face avoiding that spoke. In each other book supplying a spoke of $R$, plan to retain its other page. If the target is untouched it can avoid $pq$ at cost one. Even a target supplying a spoke of $R$ can do so when that spoke and $pq$ lie on the same page. These costs total at most three, a contradiction. Thus the target is ordinary and supplies a spoke of $R$ on the page opposite $pq$.

The target cannot contain $\alpha$, since it would have a spoke from $\alpha$ to some endpoint $e$ of $pq$. This would give a two-book contact $\alpha re$. So it supplies $yd$. Suppose $d$ is outside $\{p,q\}$. Name $p$ the base endpoint of the input in the target. Its base is either $pd$ or $py$. The seven vertices $x,y,z,d,r,p,q$ are distinct. Free the spoke $xd$ by retaining the other page of its book, which is neither $U$ nor its target. In place of $S,U$ and the target use the following groups.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
$\beta$ & Target base & Three singles & One book\\
\midrule
$x$ & $pd$ & $dpy,dqx,rpq$ & $\bk{xz}{r,y}$\\
$z$ & $pd$ & $dxy,rxz,pyz$ & $\bk{pq}{d,r}$\\
$x$ & $py$ & $rpq,rxz,qxy$ & $\bk{dp}{x,y}$\\
$z$ & $py$ & $dxy,rpq,rxz$ & $\bk{yz}{p,q}$\\
\bottomrule
\end{tabular}
\end{center}
Each row consists of disjoint groups using only the released supports, $xd$ and $\alpha r$, which can be freed by reorientation if marked. The score increases by two before the one page loss.

Consequently $d$ is an endpoint of the input. If $\beta=z$, then $xd,rd$ are spokes and $xr$ is red, an impossible two-book contact. Hence $\beta=x$, so the source supplies $xd$. As $d$ is on two different pages in the target, it is a base endpoint there.
\end{proof}

\subsection{Which singles to keep intact}
Call $axy$ a \emph{fan} if the basic lists on $ax,ay$ consist of the same single tip $u$, and $xy$ has at least three basic tips. We call $a$ its apex, $ax,ay$ its short edges, $xy$ its long edge and $au$ its paired red edge. The paired partners are the groups supplying $xu,yu$. Uniqueness of a paired red edge always means among all fans. At a fan whose paired red edge is unique we may designate one short edge as \emph{latent} if its paired partner is a single and the short edge does not close an ordinary book. These are the only fan edges we will consider omitting in the deterministic cover.

Two basic lists of length at least two force the third to be empty. Indeed, otherwise Hall's theorem requires the union of the three lists to have size at most two. Some tip would occur on all three. Write $h=xy$ for an edge with empty basic list at $S=xyz$ when the two other edges, called the demands, have positive basic lengths and at least one has length at least two. Call $z$ the extra vertex. We specify which of these singles are \emph{strong}, so that we can try omitting $h$. We use the following three classes. In the last class we extend the same terminology to a demand whose basic list is empty.
\begin{enumerate}
\item An \emph{ordinary strong} single has both basic lengths at least two, subject to the two exceptions below, or has lengths $m,1$ with $m\ge2$ and a marked reserve on the shorter demand. For lengths $2,2$ and no marked reserve on either demand, make the following exceptions.
\begin{itemize}
\item Neither demand has any full base contact.
\item The two basic lists are identical and just one demand has a full base contact.
\end{itemize}
Call an ordinary strong single \emph{symmetric} if its basic lists on the demands are identical pairs and it has no marked reserve there. By definition it has a base contact on each demand. All four basic contacts have single partners by Lemma~\ref{two-book}, since each added base has a class different from both basic reds. At any nonsymmetric ordinary strong single, adding at most one marked reserve suffices to give both demands lists of size at least two with union at least three. A reserve tip cannot be a basic tip on either list.
\item For a \emph{medium} single the basic lengths on demands $f,g$ are $m,1$ with $m\ge2$. There is no marked reserve on $g$. Write $k$ for the number of full base contacts on $g$. The requirements are
\[
\begin{array}{ll}
m\ge3 & k\ge2,\\
m=2,\ \text{basic union of size three} & k\ge3,\\
m=2,\ \text{basic union of size two} & k\ge3\ \text{and the full list on } f \text{ has length at least four}.
\end{array}
\]
In the last line $f$ has a marked reserve. In fact whenever $k\ge3$, no book contact can occur on $f$. By Lemma~\ref{two-book} a book contact there would have to share the red class of a base contact on $g$ or be paired with it, which together account for at most two of those $k$ contacts.
\item A \emph{reserve strong} single has basic lengths $m,0,0$ on $f,g,h$, respectively, with $m\ge3$. On $g$ there is one base contact with exterior red edge, at most one further base contact with marked red edge, and marked reserves in at least two distinct inputless blocks. Take $f,g$ as its demands. We choose two of these reserves, in different inputless blocks, as witnesses at $g$. Their tips are distinct, and neither is a basic tip on $f$.
\end{enumerate}
We call the edge $h=h_S$ of a strong single its \emph{unused edge}. Say the single is \emph{closed} if $h$ closes an ordinary book and \emph{regular} if it admits an ordinary choice on $h$. All singles other than strong singles and fans will be called \emph{weak}.

\begin{lemma}\label{grow}
An unused edge has no full contact and no reserve. A short edge of a fan has no further full contact and no reserve. Neither a medium nor a symmetric single is regular.
\end{lemma}
\begin{proof}
At a reserve strong single, suppose a full contact or a reserve exists on $h$. Choose a marked reserve on $g$ of a different class and a basic witness on $f$ avoiding both tips. This gives a forbidden transversal with at most one base. Indeed if the contact on $h$ is a reserve on an input, the transversal uses no base, so it is still forbidden. This also shows that the designation of $g$ is unambiguous.

For the other strong singles, a reserve at an unused edge has tip absent from the basic lists. Choose two basic witnesses of different tips on the demands. These three contacts yield a forbidden transversal, even if the block edge is an input. The same proof works for a base contact with marked red edge. For a short fan edge any further full contact or reserve has tip different from its basic tip. Use the old contact at the other short edge and a basic tip on the long edge avoiding both tips, again a forbidden transversal.

Now let $W$ be a full contact on an unused edge with exterior red edge. It must be on a released base, say at tip $t$. If both basic lengths are at least two, deleting $t$ from each still permits two distinct choices. Failure would require both lists to be the same pair containing $t$, impossible since $t$ cannot be on all three lists. The resulting transversal with $W$ has only one base.

Suppose instead the lengths on $f,g$ are $m,1$ with basic tip $d$ at $g$. If $t\ne d$ the basic list at $f$ must be exactly $\{d,t\}$, or we can again complete a transversal. If $t=d$ then $t$ is absent from $f$. In the ordinary strong case use a marked reserve on $g$ and a basic witness on $f$ avoiding $t$. The three red classes are distinct, impossible. In the medium case use, in turn, each of the base contacts on $g$. For $t=d$ choose a basic tip on $f$ avoiding the base contact's tip and $t$. For $t\ne d$ choose $d$ on $f$, since no contact on $g$ other than its basic witness has tip $d$, and none has tip $t$. These transversals force every such base on $g$ to be paired with the source of $W$, impossible.

Finally a basic spoke contact on $f$ at a medium single would contradict Lemma~\ref{two-book} with one of the base contacts on $g$. Hence all its basic witnesses on $f$ have single partners. If there is an ordinary choice, use Lemma~\ref{baserigid} on each base contact on $g$, choosing one of the basic witnesses on $f$ with a different tip. The choice fixes both the source and its base, allowing at most one such contact on $g$, a contradiction.

At a symmetric single $xyz$ with ordinary choice $xyt$, apply Lemma~\ref{baserigid} to a base contact on each demand, choosing a basic contact of different class on the other demand. This would make $t$ both a tip and a base endpoint of the book of $yt$.
\end{proof}

Here is the accounting used in several exchanges. Remove some singles and choose disjoint witnesses on their demands. The following count is for witnesses whose partners are outside the removed singles and whose loose edges can be freed at no cost. If a witness uses a single partner not removed and that partner occurs just once, attach the witness to it for one point. If $j\ge2$ witnesses use that partner, remove the partner and insert the witnesses as singles, gaining $3j-3>j$. Insert each witness on a book spoke as a single. The book loses one point for a single used spoke or two on the same page. With two used spokes on different pages, one can attach the page of one of them to the witness on that spoke, for a loss of three points from the book. With at least three uses discard the book. Thus witnesses alone on a book gain strictly more than one per witness. If a further triangle uses one spoke of that book, budget one point to free it and two per witness for the remaining loss. This always suffices. In the two-use case choose the auxiliary page at the witness, keeping the further triangle free of attachments. These prescriptions work simultaneously because a retained page avoids every used edge except for the one by which it is attached.
\section{Triangles containing unused or latent edges}\label{sec:inactive}
The first cover will omit certain single edges simultaneously.
The point of this section is that we can check the exposed
triangles one omitted edge at a time. The only new triangles
requiring a choice of edges will have one omitted edge and two
ordinary spokes. We return to this conclusion in
Section~\ref{sec:end}.

In this section call an unused edge of a strong single or a chosen latent edge of a fan an \emph{omitted edge}. Choose at most one latent edge per fan. For either kind of omission, the \emph{demands} are the other two edges of its single, and the \emph{extra} is the vertex of that single off the omitted edge. In a fan the demands are the remaining short edge, with one basic witness, and the long edge, with at least three. We keep the basic tip on this short demand fixed. By the condition on the paired partner and Lemma~\ref{grow}, a latent edge cannot form a triangle with an ordinary spoke and a loose edge.

\begin{lemma}\label{inact}
None of the following triangles exists.
\begin{enumerate}
\item Three omitted edges.
\item Two omitted edges and an ordinary spoke or a block edge.
\item One omitted edge, one block edge and either an ordinary spoke or a second block edge.
\end{enumerate}
\end{lemma}

We give details on choosing and using witnesses before proving the lemma. For an ordinary strong single use basic witnesses on each demand, with one marked reserve added on a demand of basic length one. For a medium single use basic witnesses, with the full base contacts added on the demand of basic length one. For a reserve strong single use the two chosen marked reserves on its empty demand and basic witnesses on the other. In these cases call the demand of basic length one or zero the \emph{short demand} and the other the \emph{long demand}. We state explicitly when more options are needed. In particular, for a medium single with two basic tips on the long demand, one shared with the short one, there are at least two marked reserves on the long demand. Indeed there are at least three base contacts on the short one, so by Lemma~\ref{two-book} the long demand has no base contacts. Its full list has size at least four.

\subsection{Using a base contact}
In each exchange below at most one witness in total uses a released base. Write $B_1$ for its source and $P$ for its target. Its input misses the source contact's single in vertices. By Lemma~\ref{structured}, a block target misses that single altogether. In particular, a block containing the mark of the base contact cannot be $P$.

Normally we remove the singles of the omitted edges in a triangle $T$, insert $T$ and use witnesses. A witness on a spoke or a released base is inserted as a single unless indicated otherwise. Allow two points per such witness for losses at books, and one additional point to free a spoke in $T$ if there is one. Thus each witness returns at least one point. The usual accounting applies at the other partners. We first assume the input does not coincide with a requested edge, that each used block has at most one request apart from a possible input, and that a request in a block target is adjacent to the input.
\begin{itemize}
\item If a spoke of $B_1$ is also used, attach its page avoiding that spoke to the base witness, losing three points at $B_1$. With two or more used spokes discard $B_1$. There is equality against the allowances only for a single used spoke belonging to $T$. No target adjustment is needed in these cases.
\item Otherwise rotate $B_1$ onto its input. A block target retains a face avoiding its requests. An ordinary target untouched by the insertions retains its other page. Either costs just one point. If there is one further use of an ordinary target, keep the page avoiding both requested spokes if possible. If the spokes are on different pages, attach the page of the further spoke to the triangle using it, losing three points. With two or more such uses discard the target. Equality is possible only for one further spoke, in $T$.
\end{itemize}
In either equality case involving a base contact, the relevant book, its witness and $T$ use one fewer group in total than separate insertions of the witness and $T$ with the book retained. Consequently, when $T$ has two omitted edges and a spoke, equality in the exchange with four witnesses and no other insertions decreases the number of groups. Without a base contact the same conclusion holds by the usual witness accounting. Indeed all witnesses in an equality case attach to distinct single partners except possibly for one taking the page of the book on the spoke of $T$, and that book then disappears as a separate group.

There is one relaxation when $T$ has three omitted edges and we use six witnesses on the demands. The input may coincide with a witness spoke of $P$. If $B_1$ is itself used on a spoke, the first rule above still works. Otherwise attach an original page of $B_1$ to the base witness instead of rotating, costing three points. The witnesses on spokes of $P$ save at least one point against their allowances, making up the difference. In equality $P$ and its witnesses are replaced by at most two groups, either one witness and a retained page, or two witnesses with a page attached to one of them. Thus the books and witnesses together add at most one group. Replacing three singles by $T$ still decreases the group count.

\subsection{Six demands in a cycle}
Suppose $T$ consists of three omitted edges. Call its vertices terminals. The terminal opposite an extra is the vertex of $T$ outside the omitted edge of that extra's single. The three corresponding extras are distinct and outside $T$, since the singles are disjoint. Call a loose edge between extras a \emph{chord}. A pair consisting of an extra and the opposite terminal cannot be loose. It would give contacts at the two omitted edges incident to that terminal. Neither could be unused by Lemma~\ref{grow}, and for two latent edges those contacts would have the same paired red, impossible. No block therefore contains a terminal and an extra, or two terminals.

First suppose there are no chords. Every witness has its tip outside the six vertices, as the only pairs among them available for its loose edge would be chords. Call such a tip \emph{external}. The demands form a six-cycle, with the two demands of each single consecutive. To make the witnesses disjoint, it suffices that consecutive tips differ. Indeed, nonconsecutive demands are vertex-disjoint and the tips are external. Besides this condition we require at most one base witness, at most one mark in any block and no mark opposite the input required by a base witness. A block cannot contain two extras in this case. Thus marks on different singles can lie in a common block only on consecutive demands at a shared terminal, with both marks through that terminal. On a fixed short demand at most one base contact has input opposite any specified mark. The input cannot equal the mark since marks are noninputs.

We use the following elementary rule repeatedly. A gap consists of the consecutive demands between two successive fixed choices. If all available lists have size at least two and one has size at least three, choose from both ends towards the larger list and finish there. This also works with just one fixed tip on a cycle. Adjacent fixed short demands of fans have different tips by uniqueness of the paired reds.

\paragraph{At least one reserve strong single.}
Number the six demands cyclically from $0$ to $5$, starting with the long and short demands of a reserve strong single. We first choose witnesses at positions $2,3,4,5$. At each of the two corresponding singles treat one demand as short and the other as long, designating either one as short when both have basic length at least two. A short demand always has a basic option or the two reserved marks in inputless blocks. Its long companion has at least two basic tips, at least three for fans and reserve strong singles.

For two adjacent demands from different singles, a prescribed witness at one excludes at most one of the two reserved marks at a reserve strong neighbor, counting both equal tips and common blocks. Indeed a common block requires both marks through the shared terminal. If the prescribed mark is through this terminal, an equal tip would use that very mark. The reserved marks cannot conflict with an input since their blocks are inputless.
\begin{itemize}
\item If $3,4$ are both short, choose different basic tips there when possible. For equal forced basic tips one side is not a fan, so we may change that tip to a mark or a base contact on that side. If either short demand is reserve strong, make its choice second using the preceding observation, choosing a basic witness on the other if possible. Extend to $2,5$ on the long lists.
\item If only one of $3,4$ is short, say $3$, use a basic tip there or one of the two reserved marks. Choose a different tip at $2$ and at $4$. When $5$ is the short demand of a fan choose at $4$ also avoiding the prescribed tip at $5$, possible since then $4$ has at least three tips. Otherwise $5$ has at least two options, using a base if necessary. Neither a mark nor an input there can conflict with the possible inputless mark at $3$.
\item If $3,4$ are long, every fan among these two singles may avoid its fixed short tip with at least two choices left on its long demand. At one medium single, if present, fix its basic short tip and avoid that tip on its long demand. This leaves at most one of $3,4$ reduced to a singleton, so choose distinct tips there. Each still unassigned short demand has at least two options. They can conflict only by an input opposite a mark. This would require a medium base at one end, but then both singles here are medium and the other uses its fixed basic tip.
\end{itemize}
Choose at $1$ avoiding the tip and possible block of $2$, then at $0$ avoiding the tips of $1,5$. This solves the cycle. We may now assume there is no reserve strong single.

\paragraph{No medium single.}
With no fan, all lists have size at least two. Assume for now there is no possible conflict of marks. Alternate two tips when all lists coincide. Otherwise start with a tip absent from a neighboring list, go around in the other direction, and finish at that neighbor. With fans, prescribe their short tips and apply the gap rule whenever there is no conflict of marks. Every gap containing a long demand of a fan admits this rule. We discuss the two qualifications to these prescriptions.

First, a potential conflict of marks involves two ordinary strong singles with consecutive short demands. There is at most one such pair. Fix the marked option at one and the basic option at the other. Their tips differ since the edge from the common terminal to the marked tip lies in a block, so cannot occur in a basic witness. The marked tip is also absent from the basic list on its own companion demand. With no fan, proceed around the cycle from the fixed basic tip, finishing at that companion. With a fan, take the basic option on the side of the pair facing the long demand of the fan. The gap on this side contains that long demand. The other gap is just the companion of the marked demand and it needs to avoid only the fixed tip of the fan.

Second, a nonempty gap lacking a fan's long demand can only be the two demands of an ordinary strong single bracketed by the short demands of two fans. Label the three singles $abx,acy,bcz$, with $acy$ ordinary strong and fan apices $a,c$ respectively. Let $u,v$ be the prescribed boundary tips. Then $au,cv$ are exterior and $u\ne v$, since $ac$ is a single edge. The gap rule applies if either list has size at least three, using a reserve if available on either of two basic lists of size two. With two basic lists of size two and no marked reserve, at least one of the two lists has a full base contact. Add one such contact, giving a list of length three. Its tip is external since its loose edge cannot be a chord. The two fans use only basic witnesses, so this contact cannot cause a mark conflict. The six-witness accounting above permits even an input coinciding with another witness spoke. This leaves only the case of a basic length one increased to two with a marked reserve. Failure of the gap rule would then require lists
\[
                    ay:\ \{u,w\},\qquad cy:\ \{v,w\}.
\]
The witnesses of tips $u,v$ indicated here must both be basic since $au,cv$ are exterior. But the common tip $w$ would have to use the same loose edge $yw$ in a basic witness and a marked reserve, impossible.

\paragraph{At least one medium single and at least one fan.}
For one medium single and two fans, prescribe the two short tips of the fans. A nonempty gap without a fan's long demand contains both demands of the medium, whose short demand has at least three options. There is no other mark to consider.

For one medium single and one fan, prescribe the short tip of the fan. If the remaining ordinary strong single has a marked option under consideration, remove from the medium short list any base contact with input opposite this mark. At least two options remain there, and the long demand of the fan still has size at least three. Thus the gap rule applies unless the two other short demands are adjacent with a possible common block for their marks. For this case number the positions $0,\ldots,5$ cyclically, with the medium short and long demands at $0,1$, the fan at $2,3$, and the ordinary strong single with its short demand at $5$. If the fan's short demand is at $2$, fix also the basic tip at $5$. No mark is needed there and the two gaps contain respectively the full list at $0$ and the fan's long list at $3$. If the fan's short demand is at $3$, take the mark at $5$ and the basic tip at $0$. They differ since the mark is through the common terminal. Position $4$ automatically avoids the marked tip, and the gap $1,2$ contains the fan's long list.

For two medium singles and a fan, fix the fan's short tip. Proceeding through its long demand, fix the basic short tip of the first medium encountered. One gap contains the fan's long demand and the other contains the second medium's full short list. Thus at most one base is used.

\paragraph{Medium singles without fans.}
For one medium single, first fix a basic tip on an ordinary strong single. Prefer a short demand if present, giving priority to one consecutive to the medium short demand. There is now at most one ordinary marked option left, away from the medium short demand. Discard any base contact with input opposite that mark. Every remaining list has size at least two. Either the medium long list has size at least three, or the short list of the medium still has at least three options, so we can finish by the gap rule.

For two medium singles, if the ordinary strong single has two basic lists of size at least two, fix one medium's basic short tip and use the gap rule with the other medium's short list. Suppose instead that the ordinary strong single has a short demand.
\begin{itemize}
\item If at least one medium single has a basic long list of size two, allow base contacts only at such a medium. When both have size two, choose the one whose short demand is not adjacent to the ordinary short demand. Fix the basic short tip of the other medium. After discarding any base contact with input opposite the ordinary marked option, at least three choices remain on the permitted short list, sufficient by the gap rule. The sole additional issue is a possible common block of the marks. In that case the fixed medium has a long list of size at least three. Use the preceding argument for one medium single and one fan, with the fixed medium taking the fan's place. That argument only used the fixed short tip and the length of its companion list.
\item Suppose both medium singles have basic long lists of size at least three. If the gap from the ordinary short demand to a neighboring medium short demand contains the long demand of that medium, fix the two bounding basic short tips. That gap admits the rule, and the other gap contains the remaining medium short list. Otherwise both medium long demands lie between the medium short demands, on the arc avoiding the ordinary strong single. Number the demands so that the medium short demands are $0,3$ and the ordinary short demand is $5$. If the basic tips at $0,5$ differ, fix them and complete the other gap with the enlarged list at $3$. If they coincide, take the marked tip at $5$ and both medium short tips basic. The mark has a different tip from the one at $0$, and its tip is absent from $4$. The gap $1,2$ has two long lists.
\end{itemize}

Finally suppose there are three medium singles. Fix the basic short tips of two, leaving base contacts available on the third. The gap containing this third short demand is always solvable by the gap rule. Choose the first two to bound a gap containing a basic long list of size at least three, if one exists. If a long list lacks the basic short tip of its own single, we may likewise choose the gap containing that list. The list then needs to avoid only its other neighbor's tip and we can finish there.

It remains that every basic long list has size two and contains its companion's basic tip. Each therefore has at least two marked reserves, as shown above. The three gaps between successive short demands have total length three and each has length at most two. Choose a gap of length one. Fix both its bounding basic tips and take a marked reserve in the gap, avoiding both tips. This is possible since its own companion tip is absent from every marked option. In the other gap the third medium's short demand is not consecutive to this mark. Delete any base contact with input opposite it. At least three options remain there, as required.

This finishes the selection without chords. The six witnesses together with $T$ give at least nine points, with a decrease in the number of groups at equality. Thus no such $T$ is possible.

\subsection{Three omissions with chords}
Write $T=abc$ and the singles as $abx,acy,bcz$. A chord $xy$ gives the \emph{internal witness} $axy$ on the two demands at $a$, which can be inserted as a single for three points. It cannot use the short demand of a fan, since any loose edge of its witness must be the paired red through the terminal. Any nonexternal tip of a witness must use a chord, since the other possible pairs among these six vertices are not loose.

Suppose first that $xy$ is the only chord. Take $axy$, leaving the path of demands $bx,bz,cz,cy$. Each end has an external option, since the only possible loss is the other extra on its chord, and the short demand of a fan retains its prescribed tip. If both ends have external options without bases, take these and one middle demand with at least two basic options. These middle options are all external, and the chosen middle demand need avoid only one neighboring tip. If $xy$ is in a block use basic options on the ends when possible. A reserve strong short demand at an end has a marked reserve outside this block, necessarily external. Marks on the ends then have distinct blocks, since a common block would have to contain a terminal and an extra, two terminals or both $x,y$.

If an end, say $bx$, needs a base contact for an external option, $xy$ is exterior. Take two witnesses of different tips on $bz,cz$, using basic witnesses except for a marked reserve if $bcz$ is reserve strong. Choose the base witness on $bx$ avoiding the tip at $bz$ and any common block of the marks. At least two base contacts are available, since the sole internal tip on $bx$ is basic. The only possible common block has both marks through $b$, by the single edges $bc,bz$ and the absence of loose edges $xc,xz$. In that case the middle mark is at $bz$ through $b$ and an equal tip at $bx$ would use that very mark. Thus at most one choice is excluded by Lemma~\ref{two-book}. Each marked edge is free to omit, since the possible middle mark is in an inputless block.

We check that the input cannot coincide with a spoke of the two middle witnesses. Write the source base as $pd$ with $p\in\{b,x\}$ and $d$ external. Such an input would be $qt$ with $q\in\{b,c,z\}$ and $t$ external. It avoids $a,b,x$, and $pq$ must be a source spoke. Thus $p=x$, and $bd$ is red in the full coloring. If $q=c$, then $cd$ is a spoke and $bcd$ is a contact on $bc$ with a spoke partner, impossible for either kind of omitted edge. If $q=z$, the witness using $zt$ cannot be $bzt$, since $bt,bd$ would then be loose with $dt$ a spoke. If it is $czt$, the two contacts $bzd,czt$ on $bcz$ use spokes of different books and distinct red edges. If both red edges $bd,ct$ are marked, their blocks are different since $bc$ is a single edge. Replacing $bcz$ by these two triangles while dropping a page in each book would gain $6-3-2>0$. This verifies the check.

In either construction with one chord the return is at least $3+3+3=9$. Equality requires attachments to three distinct single partners, so the group count decreases by one.

With exactly two chords insert both internal witnesses. Their blocks, if any, are different, since a block containing both chords would contain a third. Each remaining demand has an external option, since its extra lies on just one chord. Only one such option is needed. If a chord is in a block, consider the remaining demand at its extra not shared by the chords. No basic tip was lost there, so take a basic witness if available. Otherwise take a marked reserve avoiding this block. Its block cannot contain the other chord, as the terminal of the demand lies in no block with an extra, and a block containing all three extras would give a third chord. If both chords are exterior we may use any external option, since there are no other requests at blocks or ordinary spokes. The gain is strict as $3+6+1>9$.

Three chords must lie in a single block. Otherwise their triangle could be inserted after reorienting at most one edge per block. Use one internal witness and repeat the first construction for a single chord. No basic tip was lost, and a demand lacking a basic witness still has a marked reserve outside the chord block. Thus these choices are external. This completes the case of three omissions.

\subsection{Two omissions}
Let $T=abc$ have omitted edges $ab,ac$ in the singles $abx,acy$, respectively. The demands form the path $bx,ax,ay,cy$. Here an external tip means one outside the five displayed vertices. We again call $xy$ a chord if it is loose. The two pairs $cx,by$ are also relevant. For instance a loose $cx$ would yield a contact using $ac$ and $ax$. This is possible only when $ac$ is latent and $cx$ is exterior. Moreover $bc$ would have to be a spoke, as otherwise $bcx$ has a single edge and two loose edges.

\paragraph{A block edge at $bc$.}
Orient its block to omit $bc$. The pairs $cx,by$ are not loose. If there is no chord, choose a demand with at least two basic tips at each single. On one further demand choose a basic tip if possible, otherwise a marked reserve avoiding the block of $bc$. The three tips are external since the only loose edge among the five vertices is $bc$, which is avoided. Choose from the two basic lists of length at least two in order away from the third choice, so adjacent demands have different tips. This gives at least $3+3=6$ points with a drop in the number of groups at equality.

With a chord use $axy$. If either end has a basic external choice, take it for a strict gain. A possible block on $xy$ differs from the one on $bc$ as $bx$ is in a single. If either end, say $bx$, lacks a basic witness, choose a marked reserve there avoiding the block of $bc$. Its tip is external or $y$, as $bc$ is the only possible loose edge for tip $c$. Remove just $abx$ and attach $T$ to $acy$ at $ac$, without using $axy$. Use this reserve at $bx$ and a basic witness at $ax$ avoiding both $y$ and the reserve tip, possible with its three basic choices. This latter tip is external since $ac$ is a single edge and $cx$ is not loose. The partners are outside both singles, even for tip $y$ on $bx$ since $by$ lies in neither. The return is at least $1+2=3$, with fewer groups at equality.

In the remaining case $xy$ is exterior and the only basic tips at $bx,cy$ are $y,x$ respectively. Neither end is a fan's short demand. In particular $by,cx$ are blue and $ax$ has another basic witness besides $axy$.

Now remove only $abx$ and attach $abc$ to $acy$ at $ac$. Use $bxy$ at $bx$ and a basic witness different from $axy$ at $ax$. Its tip is external since $ac$ is blue and $cx$ is not loose. The witnesses are disjoint, with partners outside both original singles. The return is at least $1+2=3$, and equality requires two attachments to distinct single partners, decreasing the number of groups.

\paragraph{A spoke at $bc$.}
We first record an input restriction when taking a base witness at a medium single $abx$ and only basic witnesses elsewhere. Preselect one of its base contacts so that the input avoids $c$ for a contact at $ax$, or avoids $y$ for a contact at $bx$. There is at most one exclusion by the vertex-disjointness of the inputs. The input already avoids $a,b,x$, so in particular differs from $bc$ and from any spoke used by a witness at $abx$. If the source supplies $bc$ we can use the rule without rotation. Otherwise, the prescribed exclusion suffices to prevent coincidence with any basic witness spoke in the second single's lists, as follows.

Write the source base as $pd$ with $p$ on its demand and $d$ external. If an input equals a used spoke $qt$ on a demand of $acy$, then $q$ is $c$ or $y$ and $pq$ is a source spoke. For a base contact at $bx$ this requires $q=c$, whence $p=x$ since $bc$ is supplied elsewhere. But $bd$ is then red and $cd$ a spoke, giving a contact on two ordinary books. For a base contact at $ax$ we must have $q=y$, whence $p=x$ since $ay$ belongs to a single. Now $ad$ is red and $yd,dt$ are spokes. A basic witness $ayt$ would give two loose edges $at,ad$ on a triangle with the spoke $dt$. A basic witness $cyt$ would let us replace $acy$ by $ayd,cyt$ by freeing one spoke in each of two different books and reorienting the possible block on $ad$, a strict gain. This proves the restriction.

Suppose $cx,by$ are not loose. If there is no chord all tips are external. When a reserve strong single is present, first choose different basic tips on the two demands of the other single, using one reserve if that single is also reserve strong. Choose a marked reserve on the first single avoiding the possible adjacent tip and its block. As on the six-cycle, at most one choice is excluded, since any common block requires both marks through the shared terminal. Complete the path on the remaining demand with its three basic choices. In this construction no base is needed. In the remaining cases choose basic witnesses of different tips on adjacent demands when possible. With two fans, fix both short tips. They differ if adjacent, and any nonempty gap between them contains a long demand with at least three options. With at most one fan, start at a demand with just one basic option, giving priority to a fan if present, and choose outward along the path. If all demands have at least two basic options we may start at either end. At most one other demand needs an extra option. Use a marked reserve if available, and otherwise the preselected base contact. The return is at least $3+4-1=6$, with a decrease in the number of groups at equality.

If $xy$ is a chord take $axy$. Both ends of the path have an external option as in the three-omission case. If we can avoid base contacts, take both end witnesses, preferring basic ones. For a block chord use basic external options or, on a reserve strong short demand, a marked reserve avoiding the chord block. Marks on the two ends are in different blocks since none of $bc,by,cx$ lies in a block and any block on $xy$ is avoided. Thus $3+3+2-1>6$ points are available.

If an end needs a base contact, the chord is exterior and the internal tip lost at that end was basic. Use just one base witness there. Choose its source so that it does not supply $bc$ and its input is not on the page opposite $bc$ in the book supplying that spoke. At most one choice is lost in total. Indeed the inputs are vertex-disjoint, the spokes of one page meet, and the closing of the book on $bc$ meets both spokes of each page. The source rotates at a cost of at most one point at its target, in addition to at most one point for the spoke $bc$. Hence $3+3+3-2>6$.

It remains to treat a loose pair, say $cx$. As seen above, $ac$ is latent and $cx$ exterior. The apex of this fan is $c$, its paired tip is $x$, and $xy$ is blue. The edge $ab$ cannot be latent. Indeed if its fan apex were $a$ the other short edge $ax$ would have a contact $acx$ with red edge off the apex. For fan apex $b$, the same holds at $bx$ via $bcx$. Thus $ab$ is unused and $by$ is not loose.

Both demands $ax,bx$ have basic tip $c$, so the single is not reserve strong. We need witnesses there with distinct tips avoiding $c$. For two basic lists of size at least two, use basic witnesses unless both lists are identical of size two. In that event use a reserve on one demand and the remaining basic tip at the other. The reserve exists since a symmetric single has no basic spoke contact, whereas $bcx$ is one. With a basic singleton at an ordinary strong single, take its marked reserve and a basic choice on the other demand different from $c$. A reserve tip cannot be a basic tip of the same single. With a medium single, the basic spoke contact $bcx$ forces $bx$ to be the short demand by Lemma~\ref{two-book}. Use the preselected base contact at $bx$ and choose a basic tip at $ax$ avoiding $c$ and the base contact's tip. If there are just two basic tips on $ax$, exclude its other tip when preselecting the base contact, possible since there are at least three base choices and at most one input restriction.

Neither of these witnesses can have tip $y$, since $xy$ is blue, $ay$ is in a single and $by$ is not loose. Now use $cyx$ on the fan's singleton demand, with external partner $xy$. On its long demand $ay$ neither $b$ nor $x$ can be a basic tip, since $ab,ax,xy$ are blue and $by$ is not loose. Choose a basic tip different from the tip used at $ax$. All four witnesses are disjoint and avoid $T$, and the input restriction still applies. The return is at least $3+4-1=6$ with fewer groups at equality.

\subsection{One omission and a block edge}
\begin{proof}[Conclusion of the proof of Lemma~\ref{inact}]
Let the omitted edge be $ab$ in $abx$, with $T=abc$ and $ac$ a block edge. With two block edges they belong to different blocks. Reorient both, replace $abx$ by $T$ and use any basic witness, a strict gain.

Suppose $bc$ is an ordinary spoke. If $abx$ is reserve strong, choose its marked reserve outside the block of $ac$, and a basic witness on the other demand of different tip. Neither can have tip $c$, since $cx$ cannot be loose alongside $ac$ on $acx$, and the block edge $ac$ was avoided. Both witnesses are therefore disjoint from $T$, giving a gain of at least $3+2-3-1>0$.

Otherwise both basic lists are nonempty and one has size at least two. Neither has tip $c$. Indeed $ac$ is in a block, and a basic witness $bxc$ would make $cx$ exterior, giving two loose edges on $acx$. Choose basic witnesses with different tips. Their triangles avoid $T$, and the block can omit $ac$ freely. The gain is at least $3+2-3-1>0$ by the witness accounting, also when a witness uses the book of $bc$.
\end{proof}
\section{Ordinary choices at regular singles}\label{sec:guard}
We study the books that supply the spokes of ordinary choices. Throughout the section the singles called regular have an ordinary choice on their unused edge. Each demand has two witnesses of distinct classes, using basic witnesses when possible. For a basic singleton we include one marked reserve and for an empty basic list we include the two chosen marked reserves in different blocks. In either case the other demand has at least two basic witnesses. We allow a reserve as a witness in the exchanges, counting the block of its loose edge as its class. Whenever we use one edge from each of several different blocks, we reorient the corresponding books to omit those edges.

\subsection{Spokes and compatible choices}
Two ordinary choices on different singles are \emph{compatible} if their four spokes are distinct and, in every book touched by both, are on the same page.

\begin{lemma}\label{opposite}
Let $S=xyz$ be regular with unused edge $xy$ and ordinary choice $R=xyt$. A spoke witness here may be basic or a reserve.
\begin{enumerate}
\item Spoke witnesses on different demands have the same class. In particular, if both are basic they have the same tip.
\item Every spoke witness on $xz$ uses a spoke at $x$, either $xt$ or a spoke on the opposite page in the book of $xt$. The analogous statement holds at $yz$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose there are spoke witnesses on different demands in different classes. They have distinct tips and are disjoint. If their books differ, dropping one page in each and replacing $S$ by both witnesses gains $6-3-2=1$. Thus they use the same book $P$.

We claim that $P$ supplies no spoke of $R$. If it has just one vertex of $S$, this must be $z$, proving the claim. If it has two, these are its tips, since all three edges of $S$ are in a single. They cannot be $x,z$ or $y,z$, since a spoke witness on the edge joining the two tips would have both its outside edges in $P$. Thus the tips would be $x,y$. If $P$ supplied either spoke of $R$, it would then supply both. This proves the claim. Now insert $R$ and both witnesses in place of $S$. Drop a page at each book used by $R$. At $P$ the loss is at most three, since for uses on different pages we can attach one of the pages to the witness on its spoke. This gains at least $9-3-2-3=1$, a contradiction.

Fix a spoke witness $A$ and choose a witness $A'$ of a different class on the other demand. Indeed on each demand there are two witnesses of different classes as explained above. By the first assertion $A'$ has a single partner. Suppose the spoke of $A$ differs from both spokes of $R$ and lies on no page opposite a page used by $R$. The three spokes can be freed by dropping at most one page in each of at most three books. Insert $R,A$ in place of $S$ and attach $A'$ to its partner. This gains at least $6+1-3-3=1$.

Finally suppose $A=xzd$ has spoke $zd$ and loose edge $xd$. Its book cannot contain $x$, since then $x,z$ would be its tips and $xd$ a spoke. The preceding paragraph forces it to supply $yt$. Thus its tips are $y,z$ and $yd$ is a spoke. This gives a witness $xyd$ on the unused edge, contrary to Lemma~\ref{grow}. Therefore the spoke of $A$ is at $x$. The book of $yt$ cannot contain $x$, since with tips $x,y$ it would supply both $xt,yt$. The required book and page now follow.
\end{proof}

\begin{lemma}\label{indep}
Two regular singles admitting compatible choices cannot occur together in a full contact.
\end{lemma}
\begin{proof}
Suppose $S=ruv$, $T=rwz$ have compatible choices $R_S,R_T$ and common full contact $W=ruw$ with $uw$ red. The five vertices are distinct. By Lemma~\ref{grow} the two shared edges $ru,rw$ are demands. Write $g_S$ for the other demand of $S$ and $g_T$ for that of $T$. If a basic witness or reserve uses $g_S,g_T$ together, it is $rvz$. Its loose edge $vz$ and the edge $uw$ are in different classes since a block meets $S$ in at most one vertex. In this case the two contacts and both choices replace $S,T$ at a gain of at least $12-6-4=2$, since freeing all four spokes costs at most four.

We will choose disjoint witnesses on $g_S,g_T$ avoiding $W$, with partners outside $S,T$ and no two loose edges needed from the same block. Exclude tip $w$ at $S$ and $u$ at $T$. This suffices to avoid $W$ and the other single. Indeed using the other demand of that single would give the second common witness just excluded, and using its unused edge is impossible by Lemma~\ref{grow}. For $g_S=rv$, tip $w$ was impossible anyway, since $rw$ is a single edge and $vw,uw$ would both be loose on $uvw$. The same holds for $g_T=rz$ and tip $u$.
\begin{itemize}
\item If both demands contain $r$, choose a basic witness on one if available. On the other take a witness with a different tip. If neither demand has a basic witness, each has two available marks in different blocks. Choose one on $rv$. A mark on $rz$ cannot be in its block unless both marks are through $r$, since otherwise a common block would contain a single edge or the loose edge $vz$ of a second common witness. If the first mark is through $r$, equality of tips would use that very mark at $rz$. Thus the tip and block restrictions exclude at most one choice at $rz$. No block used can contain $uw$, since it would meet one of the singles twice.
\item If a demand misses $r$, say $g_S=uv$, take a basic witness avoiding $w$ if possible. Otherwise take a marked reserve avoiding both $w$ and any block containing $uw$. To see this is possible, if the only basic tip is $w$ then $uw$ is exterior, so any reserve works. With two reserves in different blocks at most one can be in a block containing $uw$, and a reserve with tip $w$ must itself use $uw$ as its mark. Use the same rule for $g_T=wz$, if applicable. On $g_T=rz$ any witness works, since its block cannot contain $uw$.

The chosen witnesses are disjoint. For $uv,rz$ neither $u$ nor $v$ can be used at $rz$, since $ru,rv$ are edges of $S$ and the other joining edge would be loose, either $uz$ alongside $uw$ or $vz$ on a witness at the unused edge $rv$. For $uv,wz$ a common edge could only be $vz$. If loose, $rvz$ gives a witness on an unused edge. If a partner edge, $uz,vw$ are loose, giving a witness $ruz$ on the unused edge $rz$. Both alternatives are impossible. A common block of marks would contain one vertex of $\{u,v\}$ and one of $\{r,z\}$ or $\{w,z\}$. The pairs $ur,vr$ are single edges, $uw$ is excluded, $uz,vw$ cannot be loose alongside $uw$, and $vz$ loose gives a witness on the unused edge $rv$. Thus the blocks are distinct.
\end{itemize}

Remove $S,T$ and insert $W,R_S,R_T$. Allow one point to free each choice spoke. We check that the two witnesses still return at least one point each. By Lemma~\ref{opposite} and compatibility a witness cannot use a spoke of the other choice. A witness using a spoke of its own choice can be attached to it, at most once for each choice. Treat single partners by the usual attachment or repeated-partner exchange. Insert each remaining witness as a single, allowing two of its three points towards the loss in its spoke book. A book with two such witnesses, or with one and two choice spokes, can be discarded. With one witness and one choice spoke on different pages, attach the old page of the witness to that witness. The loss of three is covered by the two allowances together. In every other touched book dropping a page suffices. This proves the promised return and gives a gain of at least $9-6-4+2=1$, a contradiction.
\end{proof}

\subsection{A page forced at a neighboring single}
\begin{lemma}\label{dominate}
Let $S=xyz$ be regular with unused edge $xy$ and basic spoke witness $A=xzd$, with $xd$ in the book $P$ and $zd$ exterior. Suppose a regular $T$ has a common full contact $W$ with $S$ at $yz$. Then every ordinary choice of $T$ uses a spoke on the page of $P$ opposite $xd$, with one possible exception for the single $T$ containing $yd$.
\end{lemma}
\begin{proof}
Write $T=ruv$ with $W=rcu$, $\{r,c\}=\{y,z\}$ and $cu$ red. Certainly $x$ is outside $T$. If $d$ is in $T$, then $r=y$ since $zd$ is exterior, so $yd$ belongs to $T$. Exclude this single. Fix an ordinary choice $R$ at $T$. Since $x,d$ are both outside $T$ it cannot use $xd$. Suppose $R$ uses no spoke on the page opposite $xd$ in $P$. The triangles $W,A,R$ are disjoint and freeing their spokes costs at most three, since all uses of $P$ are on one page.

If a second common basic witness or reserve uses $xz$ and the other demand of $T$, it is disjoint from $W$. The two loose edges cannot lie in one block since they meet $T$ in different vertices. Thus the two common contacts and $R$ replace $S,T$ at a gain of at least $9-6-2=1$. Otherwise choose a witness $Z$ on that other demand as follows.
\begin{itemize}
\item On $rv$, tip $c$ would make $vc$ loose, impossible together with $cu$ loose. Tip $x$ would give the excluded second contact or a witness on $xy$. Avoid tip $d$ by taking a basic witness if possible, and a reserve otherwise. Its block cannot contain $cu$ since it already meets $T$ in $r$ or $v$.
\item On $uv$ exclude tip $c$ alone, since $u,v$ are outside both $S$ and $A$. If the sole basic tip is $c$, then $cu$ is exterior and we may use a reserve. With two reserves in different blocks we can avoid the block of $cu$ as well as tip $c$, since a reserve at this tip must itself use $cu$ as its mark.
\end{itemize}
In both cases $Z$ avoids $W,A$ and has its partner outside the removed singles.

Remove $S,T$ and insert $W,A,R$. The witness $Z$ gives at least one further point. If it shares a spoke with $R$, attach it to $R$. Otherwise use the accounting in Lemma~\ref{indep}, allowing one point per spoke of $A,R$ and two for a separate witness spoke. Even a book used by all three can be discarded within this allowance. The gain is at least $9-6-3+1=1$, a contradiction.
\end{proof}

\subsection{Dispensable incidences and book contacts}
\begin{lemma}\label{guard}
If a full contact joins a regular single $S$ to a single $T$, its incidence at $T$ is not dispensable.
\end{lemma}
\begin{proof}
Suppose otherwise. Write $S=uvx$, $T=uwy$ and $W=uvw$ with $vw$ red. The five vertices are distinct. By Lemma~\ref{structured} a certifying transversal at $T$ has two further contacts $Y=uyr$ and $Z=wyb$, on bases $ir,jb$ respectively, with $i\in\{u,y\}$, $j\in\{w,y\}$ and $i\ne j$. The three contacts are in distinct red classes. The inputs of the two sources are opposite edges of a target $P$. The tips $r,b$ are distinct, outside $P,T$ and different from $v$. The four vertices of $P$ avoid $T$ since the inputs both do. In particular $P$ is different from every block on a red edge of $W,Y,Z$.

\smallskip
\noindent\emph{Claim.} The vertices of $P$ also avoid $S$. If $P$ is a block, we may orient its book to make the two opposite inputs spokes. The following arguments then apply to either kind of target. Any common vertex must be $x$ or $v$, a tip of one of the two sources.
\begin{itemize}
\item A source based through $u$ cannot have either tip, by $uv,ux\in S$. A source based through $w$ cannot have tip $v$ since $wv$ is red. If it has tip $x$, then $xw$ is a spoke and $vxw$ is a full spoke contact. By Lemma~\ref{grow}, $vx$ is a demand. Thus $ux$ is unused since $uv$ also has a full contact. An ordinary choice on $ux$ must use $xw$ or the opposite page of its book by Lemma~\ref{opposite}. The former would require $uw$ to be a spoke. The latter cannot happen because $x$ is a tip of that book and $u$ lies outside it.
\item If $i=y$ and the first source has tip $v$, then $yv$ is its spoke. Replace $T$ by $uyr,vwy$. Rotate the first source, retaining only the face at $r$ to avoid $yv$, and keep a page of $P$ avoiding its input. This gains three points at a cost of two. The used red edges $ur,vw$ are in distinct classes. If $j=y$ and the second source has tip $v$, then $vb$ is a spoke but $vw,wb$ are both loose, also impossible.
\item Suppose a source based through $y$ has tip $x$. If $i=y$ and $j=w$, write the two sources as $\bk{yr}{x,c}$ and $\bk{wb}{t,k}$, naming $t$ a base endpoint of $P$. Since $xc,tk$ are opposite spokes, $P$ contains the face $xct$. Replace $S,T$, both sources and $P$ by
\[
       uvw,\quad bwy,\quad cry,\quad ctx,\qquad
              \bk{kt}{b,w},\quad \bk{ux}{r,y}.
\]
If $i=u$ and $j=y$, write the sources as $\bk{ur}{a,c}$ and $\bk{yb}{x,t}$, with $a$ a base endpoint of $P$. Use the following replacements.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Target & Four singles & Two books\\
\midrule
$\bk{ax}{c,t}$ & $acr,bwy,ruy,uvw$ & $\bk{ux}{a,c},\ \bk{tx}{b,y}$\\
$\bk{at}{c,x}$ & $act,aux,bwy,uvw$ & $\bk{tx}{b,y},\ \bk{ru}{c,y}$\\
\bottomrule
\end{tabular}
\end{center}
Here $x\in V(P)$, $v\notin V(P)$ by the preceding cases, and $r,b$ lie outside $P,T$ and differ from $v$. Thus the distinct vertex labels in each replacement represent distinct vertices. The new groups have disjoint supports and use only old edges of the removed groups and red edges from the three distinct classes. The new score is twenty against eighteen.
\end{itemize}
This proves the claim.

Let $g$ be the demand of $S$ other than $uv$. If there is a second common basic contact or reserve on $g$ disjoint from $W$, its loose edge is in a different class from $vw$ since a block meets each single at most once. Then replace $S,T$ by both contacts and an ordinary choice $R$ at $S$. This gains at least $9-6-2=1$. Otherwise we choose a witness $A$ on $g$ and one of $Y,Z$, denoted by $L$, as follows.
\begin{itemize}
\item If $g=ux$, a basic or reserve tip $w$ is impossible. Indeed $uw$ is a single edge, so $xw$ would be loose alongside $vw$ on $vwx$. Tip $y$ would give the second disjoint contact. If the basic list is empty, choose a marked reserve avoiding the block of $Y$, if any, and use $L=Y$. The reserve block cannot contain $vw$ since it meets $S$ in $u$ or $x$. The reserve tip cannot be $r$, since $ur$ would then have to be the very mark of $Y$. When the basic list is nonempty, choose any basic witness and take $L=Y$ unless its tip is $r$. In that case take $L=Z$. Then $uxr$ and $wyb$ are disjoint because $u,r$ both lie outside $Z$.
\item If $g=vx$, choose a basic witness avoiding tip $w$ if possible and take $L=Y$. Neither endpoint of $g$ lies on $Y=uyr$, since $r\ne v$ and $r=x$ would make $ux$ a base or a red edge. If the only basic tip is $w$, then $vw$ is exterior and $xw$ is basic blue. Use the reserve on $g$. Now $b\ne x$, since otherwise $xw$ would be a base or a red edge. Thus both $Y,Z$ miss both endpoints of $g$. Choose one whose red class differs from the block of the reserve, possible since their classes are distinct.

If $vx$ has no basic witness, choose a marked reserve avoiding tip $w$ and the block of $vw$ as in Lemma~\ref{indep}. Use $Y$ unless its red class is the block of the reserve. A common block would contain one of $v,x$ and one of $u,y$. The pairs $uv,ux$ are single edges and $vy$ cannot be loose alongside $vw$. Thus this block contains $xy$. Now $b\ne x$, since otherwise $Z$ would also require $xy$ as its red edge, repeating the class of $Y$. Thus $Z$ misses $v,x$ and we may use it instead.
\end{itemize}
Thus $W,L,A$ are disjoint and any single partner of $A$ is outside $S,T$. The blocks called upon to omit a loose edge are distinct and different from $P$, since $P$ misses both singles. The source $U$ of $L$ meets $S$ in at most one vertex, as its tips lie in $P$ and its base cannot join two vertices of $S$.

Remove $S,T$ and insert $W,L,R$ where $R$ is an ordinary choice at $S$. The spokes of $R$ cannot occur in $W,L$, whose edges are single edges, red edges and a released base. Its unused edge is also disjoint from $W,L$. Rotate $U$, retaining a page or face of $P$ that avoids the input, at cost one. This target contains no edge of the new triangles or $A$, since they all have at least two vertices in $S$ or two in $T$.

Allow one point for each spoke of $R$. The witness $A$ still returns at least one point. Indeed attach it to a single partner or, if it uses a spoke of $R$, to $R$. For a separate witness spoke, Lemma~\ref{opposite} places it on the page opposite a spoke of $R$ in the same book. In a book other than $U$, attach the old page of the witness to it. The loss of three is covered by one point for $R$ and two from $A$. At $U$ itself, a spoke of $R$ is freed by keeping just the rotated face avoiding it. If $A$ also uses a different spoke there, both spokes meet the same vertex of $S$. Since they are on opposite old pages, this vertex is a base endpoint of $U$. The rotated face at the other endpoint avoids both. If $R$ does not touch $U$, neither can a witness spoke be required there. These operations gain at least $9-6-1-2+1=1$, proving the lemma.
\end{proof}

\begin{lemma}\label{bookclass}
At a regular single, two full contacts on different demands with book partners have the same red class.
\end{lemma}
\begin{proof}
Suppose their classes differ. Two spoke contacts are excluded by Lemma~\ref{opposite}, and a mixed pair by Lemma~\ref{two-book}. Thus both use released bases with opposite inputs in a target $P$. The inputs avoid the single $S$ in vertices and span $P$, so $P$ avoids $S$ altogether. Choose a demand with at least two basic witnesses and keep the base contact on the other demand. One of these basic witnesses has a different red class from the retained contact. Its partner must be a single by Lemma~\ref{two-book}. Lemma~\ref{baserigid} now forces $P$ to supply a spoke of an ordinary choice at $S$, contradicting $V(P)\cap V(S)=\varnothing$.
\end{proof}

The \emph{type} $i\in\{0,1,2\}$ of a regular single is the number of its demands with a basic spoke witness. In particular a reserve on a spoke has no effect on the type.

\section{Releasing bases at closed singles}\label{sec:special}

In the heads branch of the cut we shall take certain ordinary bases only when they are noncrossing. For each closed strong single $S$ choose one ordinary book with closing $h_S$. We also allow the following choice at a fan with unique paired red and at least one single paired partner. If a short edge closes an ordinary book, we may choose one such edge and one book with that closing. Call the bases of all the chosen books \emph{special}. The books are distinct since their closings belong to distinct singles. We make at most one choice per fan.

\begin{lemma}\label{special}
Every triangle containing a special base and an exterior edge contains a nonspecial ordinary base.
\end{lemma}
\begin{proof}
Write $T=uvw$ with $uw$ exterior and $uv$ the special base of $P=\bk{uv}{x,y}$. Write $S=xyz$ for the single at which we chose $P$. In this proof call $xz,yz$ its demands, also when $S$ is a fan. In that case they are its other short edge and its long edge. Both $u,v$ lie outside $S$ since each is joined to $x,y$ by spokes, and $w\notin\{x,y\}$ since $uw$ is exterior.

At each demand start with its basic list. At a nonsymmetric ordinary strong single include at most one reserve in total, so that both lists have size at least two and their union has size at least three. At a medium single whose basic lists have union of size two, include one reserve on the longer demand. Indeed both basic tips occur on that demand, so the reserve adds a third tip. At a reserve strong single use the two chosen marked reserves on its empty demand. Here $w\ne z$, since otherwise $xzu,yzu$ are both basic contacts. Use only basic lists at a fan. At a symmetric single keep both basic pairs. Their tips are distinct from $u,v$ since the four basic partners are singles, whereas the edges from $u,v$ to $x,y$ are spokes. In particular $w\ne z$ at such a single since $uw$ is exterior and $xu,yu$ would then give basic spoke contacts. The following assertions hold.
\begin{enumerate}
\item One can choose distinct tips on the two demands, both basic except at a reserve strong single. At least one basic list has size at least two.
\item The union of the lists has size at least three unless the single is symmetric.
\item If $w=z$, one can choose distinct tips even after deleting $u$ from both lists.
\end{enumerate}
For the last assertion, a nonsymmetric ordinary strong single retains two nonempty lists with union of size at least two. At a fan the basic tip on the short demand is neither $u$ nor $v$, since the paired red is incident to the apex, which is $x$ or $y$. The long demand has at least three basic tips. At a medium single $w=z$ is impossible. Otherwise $xzu,yzu$ would both be basic spoke contacts. A released-base contact on the shorter demand has tip different from $u$, so its red class differs from the exterior red edge $zu$ of the spoke contact on the longer demand. This contradicts Lemma~\ref{two-book}.

Remove $S$ and rotate $P$ onto $xy$, freeing $uv$. Inserting $T$ as a single balances the score before further changes. We use the witness accounting of Section~\ref{sec:single}. A reserve needs just one block reorientation, omitting its loose edge. Except where explicitly indicated each selection below uses at most one reserve, and none if $T$ itself uses a block edge. Rotating $P$ preserves its four spokes, so the same accounting applies to witnesses using them, now with the pages of the rotated book. Each resulting page avoids the freed base $uv$.

\medskip
\noindent\emph{An exterior edge, a block edge or a spoke at $vw$.}
If $vw$ is exterior or a block edge, omit the latter in its block if necessary. One witness avoiding $T$ suffices for a strict gain. When $w\ne z$, any basic witness works as $T$ and $S$ have no common vertex. When $w=z$, avoid tips $u,v$. If $vw$ is exterior, use assertion~2. If it belongs to a block, $v$ cannot be a basic tip since $vx,vy$ are spokes and $vz$ is in the block. Thus a basic list of size at least two suffices.

If $vw$ is an ordinary spoke, its book differs from $P$. When $w=z$, the tip $v$ is impossible on either demand since $vx,vy,vz$ are all spokes. Choose witnesses of distinct tips avoiding $T$ by assertion~3, or by assertion~1 when $w\ne z$. They give at least two points while freeing $vw$ costs at most one in addition to the witness charges. This is a strict gain.

\medskip
\noindent\emph{A single edge at $vw$.}
Suppose $vw$ belongs to a single $U=vwt$. By the spokes at $v$, its only possible intersection with $S$ is $z=w$ or $z=t$. In this case no witness on a demand uses $vz$, since $vx,vy$ are spokes. Write $j$ for the vertex of $U$ other than $v,z$. A listed witness with partner $U$ must use $zj$, say it is $xzj$ with $xj$ loose. Remove $U$ as well and insert $xzj$, balancing its score. On $yz$ a listed witness avoiding $T$ remains by assertion~1 or~3, since only $u$ may need to be excluded. Its tip cannot be $j$, since $xj,yj$ cannot both be loose on the triangle $xyj$. Thus it avoids $xzj$ and $U$ and yields a strict gain. The two witnesses come from the lists at $S$ and use at most one reserve in total.

If there is no listed witness with partner $U$, attach $T$ to $U$ in place of inserting it separately. Use two witnesses at $S$ of distinct tips avoiding $T$ as in the spoke case. The gain is at least $-3+1+2=0$. Equality requires the two witnesses to attach to different single partners, so $p$ decreases, a contradiction.

\medskip
\noindent\emph{Two special bases.}
Suppose $vw$ is the special base of $Q=\bk{vw}{a,b}$ chosen at $U=abj$. The four tips $x,y,a,b$ are distinct by the spokes at $v$, and all lie outside $T$. No pair between $\{x,y\}$ and $\{a,b\}$ is loose. Otherwise its two spokes to $v$ could be freed by dropping one page in each of $P,Q$, and a block on the loose edge could omit it, allowing insertion of the triangle for a strict gain.

Remove both singles, rotate both books onto their closings and insert $T$. The deficit is three. Even when one of the singles is a fan, no witness on a demand of one single can use the rotated base belonging to the other. Indeed a witness at $U$ using $xy$ would have to meet $xy$ at $j$ and have a loose edge from the other endpoint to $a$ or $b$, which we just excluded. The reverse argument is the same.

First test for any triangle consisting of a demand at each of $S,U$ and a loose edge. Their common vertex cannot be $z=j$ by the excluded cross pairs. Up to symmetry $z=a$ and the triangle is $xaj$ with $xj$ loose. Insert it, omitting $xj$ in its block if necessary. Take a basic witness on $ya$, or if its basic list is empty take one of its two marked reserves avoiding the block of $xj$. It cannot have tip $j$ since $xj,yj$ cannot both be loose, or $b$ since $yb$ is not loose and $ab$ is a single edge. It avoids $T$ since $y,a$ lie outside $T$. This gives a strict gain.

Assume there is no such triangle. Three disjoint witnesses on distinct demands avoiding $T$ now suffice. They have partners outside the removed singles, and equality would attach all three to different singles, decreasing $p$ by one. At $S$ the only tip lost to $T$ is possibly $u$ when $z=w$. At $U$ it is possibly $w$ when $j=u$. Indeed if $z=w$, the spokes $vx,vy$ and the base $vw$ rule out the tip $v$ at $S$, and likewise at $U$. We arrange to use at most one reserve in all except for an explicit case of two reserves in different blocks.
\begin{itemize}
\item If $z=j$, no tip is lost. Take the two lists at $S$ and a basic list at $U$ of size at least two. If necessary interchange $S,U$ so that $S$ is nonsymmetric whenever at least one is. Unless both singles are symmetric with exactly the same pair of basic tips, their total union has size at least three and at most one list is a singleton. Hall's theorem gives distinct tips. Since the demands have a common endpoint and no witness uses a demand of the opposite single, the witnesses are disjoint.

If both singles are symmetric with exactly the same pair of basic tips, choose a full base contact on $xz$, one basic tip on $yz$ and the other basic tip on $az$. The three tips are distinct. Both basic partners are singles outside $S,U$, by the exclusion of a witness between the demands. The base contact cannot use an edge of the other single, since it uses a released base and a red edge. It avoids $T$ since $x,z$ are both outside $T$. Rotate its source onto its input. This source differs from $P,Q$, whose closings are in singles. The input occurs in none of the insertions, which use single edges, bases, exterior edges and possibly one mark. Its target may keep an avoiding page or face, even if it is one of the rotated books $P,Q$, by taking the rotated face avoiding the incoming spoke. A mark can be freed independently since its block differs from the target. This gives at least $3-1+1+1>3$ points from the three witnesses.
\item If $z=a$, take a listed witness at $bj$ avoiding $T$, possible by assertions~1 and~3 applied at $U$. Choose two distinct tips at $S$, which loses none. Use basic witnesses there if possible. At a reserve strong $S$ take the marked reserve avoiding the possible block of the witness at $bj$, and a basic witness on its companion demand. The tip at $bj$ cannot be $a$, and a tip $x$ or $y$ would require $jx$ or $jy$ loose, producing a triangle on two demands via $aj$. Hence this witness misses $S$ in vertices, while every edge of each of the other two witnesses touches $S$. This also treats the symmetric identifications.
\item If the singles are vertex-disjoint and $S$ is reserve strong, then $z\ne w$. Choose a tip on its basic list of size at least three outside $U$. Indeed $a,b$ cannot both be tips, since this would require both $za,zb$ loose by the excluded cross pairs. Take this basic witness at $S$ and two witnesses at $U$ avoiding $T$ by assertions~1 and~3. These are disjoint since each edge of the latter two witnesses meets $U$. Interchange $S,U$ if necessary.
\item Suppose the singles are vertex-disjoint, neither is reserve strong and one, say $S$, is symmetric. Its two basic tips cannot both belong to $U$ since their joining edge would make a triangle with the two exterior reds through $z$. Choose one of them outside $U$ and take the corresponding witness at $S$. It avoids $T$ since $z\ne w$. Choose two witnesses with distinct tips at $U$ avoiding $T$ as before. These are disjoint from the first because every one of their edges meets $U$.
\item Suppose the singles are vertex-disjoint, neither is symmetric or reserve strong and $z\ne w$. Choose two different basic tips at $S$. At most one of $x,y$ is a possible tip at $U$, since such tips require $xj$ or $yj$ loose. When $j=u$ neither is possible by the spokes at $u$. Thus the union at $U$ of size at least three still gives a tip outside $S$ avoiding $T$. We need exclude only $z$ and at most one of $x,y$ when $j\ne u$, or only $z,w$ when $j=u$. This last witness is disjoint from the first two as before. Reverse the roles if $j\ne u$ and $z=w$.
\item Finally, if $z=w$ and $j=u$, the spokes at $w,u$ preclude tips at the two closing endpoints of the opposite single, and the other possible tip there has already been excluded. Choose two distinct tips at $S$ by assertion~3 and a basic tip at $U$ avoiding $w$ by assertion~1.
\end{itemize}
These contradictions leave only a nonspecial ordinary base at $vw$.
\end{proof}

Consequently a special base can be taken only when noncrossing on heads, provided the other ordinary bases are still compulsory. Indeed a triangle containing such a base either has every edge in $O^+$ or contains a nonspecial ordinary base. Conditional on heads, this saves $1/2$ in expectation per special base. We will check separately the interaction with any further bases made noncompulsory at fans.

\subsection{Further savings in the full cut}
In the all-edges case of the full cut we also take the special
bases only when noncrossing. Their closings are in the core, so none
of these bases has already been released in this cut. All
noncrossing block edges are taken in the all-edges case. Therefore
only triangles with an exterior edge need further attention.

\begin{lemma}\label{fullextra}
No triangle contains a special base, a released base of the full
coloring and an exterior edge.
\end{lemma}
\begin{proof}
Keep the notation $T=uvw$, $P=\bk{uv}{x,y}$, $S=xyz$ of
Lemma~\ref{special}, with $uv$ special and $uw$ exterior.
Suppose $vw$ is the released base of $Q=\bk{vw}{i,j}$
with input $ij$ in a target $R$. The target misses $v,w$, so differs
from $P$. Neither $i$ nor $j$ belongs
to $\{x,y\}$ by the spokes at $v$. Thus $ij$ is not in $T$ or
the rotation of $P$ onto $xy$. It cannot occur in a basic witness or marked reserve
at $S$ either. Otherwise one of $i,j$ is $z$, say $i=z$, and $xj$
or $yj$ is red. The spokes $vx,vy$ of $P$ and $vj$ of $Q$
would give a two-book contact.

Choose two witnesses at $S$ with distinct tips avoiding $T$. If
$w\ne z$, two basic witnesses suffice except at a reserve strong
single. There we use one of its chosen marked reserves, whose
inputless block is certainly different from $R$, and a basic
witness on its other demand. If $w=z$, then $v$ cannot be
a listed tip since $vx,vy$ are spokes and $vz$ a base. Avoid tip
$u$ by assertion~3 in the proof of Lemma~\ref{special}.
If a reserve is needed in this last case, $ij$ misses all of $S$ and does not
occur in the reserve. Still assuming $w=z$, if $R$ is a block, it misses $S$ in
vertices. Indeed it avoids $z=w$, and if it contained, say, $x$,
we could insert $xvi$ by dropping one page in each of $P,Q$ and
orienting the block away from $xi$. Thus the reserve's block can
omit its loose edge independently of the target.

Remove $S$, rotate $P,Q$ onto $xy,ij$ respectively and insert $T$.
Both rotations retain their spokes. We allow one point for $R$ to
avoid $ij$, and two per witness on a book. This suffices even at an
ordinary $R$. With one witness on the opposite page from $ij$ attach
this page to the witness, losing three points. With two witness uses
one may discard $R$. A block target has no other request. The usual
witness accounting therefore gives a gain of at least $-3+3+2-1=1$,
impossible.
\end{proof}

By Lemmas~\ref{special} and~\ref{fullextra}, a triangle with
a special base and an exterior edge must contain an ordinary base
which is neither special nor released in the original full coloring.
Thus the proposed relaxation is valid, subject to the further
relaxation for fans, checked in Section~\ref{sec:fans}. It saves
$1/2$ in expectation at each special base conditional on heads,
the same saving established above with the other bases compulsory. We use the original full coloring and contact lists
in all other arguments.

\section{Contacts at regular singles}\label{sec:selection}
Let $\mathcal V$ be the set of nonclosed regular singles. Form a graph on $\mathcal V$ joining two singles if a full contact uses both. Also form the corresponding graph on their $2|\mathcal V|$ demands, with one edge for each such contact, joining the demands it uses.

Two members of $\mathcal V$ have at most one common full contact. Indeed, two contacts using the same demand $ru$ at one single and different demands $rv,rw$ at the other would give two red edges $uv,uw$ on a triangle with the single edge $vw$, contrary to Lemma~\ref{external}. Otherwise two contacts have no common blue edge, and their red classes differ since no block meets a single in two vertices. They are disjoint. Replacing the two singles by the two contacts and an ordinary choice at one of the singles gains at least $9-6-2=1$, by dropping a page in each book of that choice. As usual, any marks can be omitted independently. In particular, for the degrees $i,j$ of the demands at a single, its number of neighbors is $k=i+j$.
\subsection{The book contacts at a regular single}

\begin{lemma}\label{selmark}
Fix $S=xyz\in\mathcal V$ with $h_S=xy$.
\begin{enumerate}
\item At type 0 there is at most one full book contact, or all
full book contacts use marks in one block through $z$, each
incident to $z$.
\item At type 1 there is exactly one full book contact, the
basic spoke contact. There is exactly one ordinary choice.
\item At type 2 the full book contacts consist of the two basic
spoke contacts $xze,yze$ for one tip $e$, with $ze$ exterior.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an ordinary choice $xyd$. First suppose there is a full base
contact $xzn$. On $yz$ we can take two witnesses of different classes,
using one or two marked reserves as necessary when the basic list has fewer than two entries. One of
these classes differs from that of $xzn$, so the corresponding
witness has a single partner by Lemma~\ref{two-book}.
Lemma~\ref{baserigid} gives the source $\bk{xn}{d,q}$ on $xd$
for some $q$, the red edge $zn$ and the target on $yd$ with base
endpoint $d$. This identifies the unique possible base contact on
$xz$. A base contact on $yz$ would conversely make $d$ a tip in
the book of $yd$, impossible.

By Lemma~\ref{opposite}, a full spoke contact on $xz$ has the form
$xze$ with $xe=xd$ or with $xe$ on the page opposite $xd$ in its book. In the
presence of the base contact this forces $e=d$ or $q$. Likewise
on $yz$ only $e=d$ is possible since $y$ is a tip in its book.
But then $ne$ is a spoke and $zn,ze$ are red, contradicting
Lemma~\ref{external}. Thus a base contact can occur only at type 0
and is then the only book contact.

Without base contacts there is on each demand at most one full
spoke contact with tip different from $d$. For example on $xz$
such a contact requires $x$ to be a base endpoint and its contact
tip and $d$ to be the two tips of that book. If $d$ itself occurs,
both $xzd,yzd$ are contacts. Thus two or more book contacts imply
that both demands have one, and all are in one red class by
Lemma~\ref{bookclass}. Either all use marks through $z$ in one
block, or they are exactly two basic spoke contacts using the same
exterior red edge. This proves the contact assertions.

Finally at type 1 write $xze$ for the basic spoke contact. We
cannot have $e=d$, since this would give $yze$ as well. Hence
$xd$ is the unique spoke through $x$ on the opposite page from
$xe$, determining $d$ uniquely.
\end{proof}

When two marked book contacts occur at one demand, say $xz$, their tips
$d,e$ are the two tips of the ordinary book supplying $xd,xe$, by
the proof of Lemma~\ref{selmark}. Their marks $zd,ze$ lie in the
same block. Thus $de$ is an input at this block and all noncrossing
marks there are taken.

\section{Exchanges for the short lists}\label{sec:epsilon}
We next study contacts between the demands with longer lists
at two weak singles. When both singles wish to omit a payment,
one of them has to give way. The graph below records the
adjacencies used in this part of the argument. Its restrictions
control how many such decisions can meet at one single.
For lengths in decreasing order we use \emph{long} for the first
demand and \emph{short} for the others, breaking ties as indicated
in each case.

\subsection{Priority demands}\label{sec:tiers}
For a weak single with basic lengths $m,0,0$ on $f,g,h$,
where $m\ge1$, an \emph{option} is a base contact with exterior
red. The classes used here will be reduced to the following
forms in Section~\ref{sec:x49}. In $\mathcal B,\mathcal C,\mathcal L$
the demand $h$ has no full contact. There are respectively two,
at least three, or just one option on $g$. In the last case
there are at least two additional base contacts on $g$ with
marked reds and $m\ge3$. In $\mathcal P$ there is just
one contact each on $g,h$, two options with the same exterior red.
The priority demand is $f$ in all cases.

For lengths $m,1,0$ with $m\ge2$ use $f,g,h$ in order.
Since the single is weak, $g$ has no marked reserve. Let $A$
be its basic contact. The only possible additions off $f$ are
bases, and on $h$ these must have exterior red by the proof
of Lemma~\ref{grow}. Class $\mathcal U$ consists of the following
cases with $A$ a spoke contact. Either all additions off $f$
are on $g$ and there are one or two, or the only such addition
is on $h$ and shares the red of $A$. Again $f$ is the priority
demand. At each such member $S$ write $J_S$ for any of its
added base contacts off $f$, $A_S=A$, and $P_S$ for the book
providing the spoke of $A$.
\begin{lemma}\label{giant}
All basic contacts on $f$ at members of $\mathcal U$ have single partners.
\end{lemma}

\begin{proof}
Write $S=abc$, $f=ab$, $g=ac$ and $A_S=acu$, with its spoke in $P$. Suppose $abv$ is a basic spoke contact on $f$ with $v\ne u$. These two contacts are disjoint. They must use opposite pages of $P$, since otherwise we could replace $S$ by both contacts, dropping at most two pages in total for a gain of at least $6-3-2=1$.

Suppose $abv$ uses $bv$ as its spoke. If $A_S$ uses $au$, then $a,b$
are tips of $P$, so $av$ is a spoke, contradicting its exterior color.
If $A_S$ uses $cu$, then $c,b$ are tips, so $cv$ is a spoke. The
triangle $acv$ gives a second basic contact on $g$, also impossible.
Thus $abv$ uses $av$.

In particular every basic spoke contact on $f$ with tip different from $u$ has its spoke through $a$.

If $g$ has an added base contact, any basic spoke contact on $f$ must share its exterior red by Lemma~\ref{two-book}. This requires a red edge through $a$ with tip different from $u$, just excluded. If the only such base contact is $H$ on $h$, that contact has tip $u$ and shares its exterior red $cu$ with $A_S$. This red edge does not touch $f$, again excluding every basic spoke contact there.
\end{proof}

Write $\mathcal U'=\mathcal U$ for this structural class.
It will be convenient to distinguish it from the payment
class $U$ introduced in Section~\ref{sec:overlap-condition}.
Form the graph $\Gamma$ on $\mathcal U'\cup\mathcal B\cup\mathcal C$,
joining two singles when a basic contact $W$ uses their two designated
edges. Each adjacency corresponds to a unique such contact and different
neighbors at a given single have distinct contact tips. We use the notation
\[
 S=ruv,\quad T=rwz,\quad f_S=ru,\quad f_T=rw,\quad W=ruw,
 \qquad uw\text{ exterior}.
\]
These five vertices are distinct since the singles are edge-disjoint.
An edge of $\Gamma$ is \emph{exceptional} if at some endpoint
$S\in\mathcal U'$ the red of $A_S$ is the red of $W$. We say $S$
issues this edge. The red and $f_S$ determine $W$, so each member
issues at most one edge. When both endpoints belong to $\mathcal U'$
and the reds of $A_S,A_T$ are equal, call the edge an
\emph{equal-red edge}, exceptional or otherwise.

\medskip\noindent\emph{Exchanges used in the analysis.}
We record the following details to justify simultaneous adjustments.
Suppose $W$ and two contacts on other edges of $S,T$, respectively,
are edge-disjoint. Replacing $S,T$ by these three singles gains
three points before freeing any book edges. Hence the total cost of
the latter operation cannot be at most two.
\begin{enumerate}
\item For two basic spoke contacts, the cost is at most two unless
the two spokes are on different pages of the same book, by dropping
one page at each book used.
\item For a base contact and a basic spoke contact, the input of
the source must be the requested spoke or be on the opposite page
of its book. Otherwise rotate the source and retain a page or face
avoiding the input at its target. If the spoke belongs to the target,
both requests are on the same page, so retain the other page.
If it belongs to the source, keep a rotated face avoiding it.
In all other cases drop its page separately. This costs at most two.
The possible mark in the base contact is not an input and can be freed
at no cost, since its block is different from the target by the block
exclusion in the proof of Lemma~\ref{structured}.
\item For two base contacts, at least one with exterior red,
assume that if the other has a mark its block is not the target of
the first. Then their inputs must be on different pages of one
ordinary target or opposite edges of one block target. Call these
\emph{conflicting inputs}. Indeed neither input occurs in the three
insertions. Both sources can rotate at a cost of at most two unless
the stated conflict holds. If a target is itself the other source,
retain a rotated face avoiding the incoming spoke, also when this
happens in both directions. The possible mark can be freed independently
as in the preceding case.

Moreover, for two exterior base contacts even conflicting inputs
cannot prevent the exchange if the two bases have a common endpoint
$s$. The inputs are then vertex-disjoint, since otherwise the sources
share a spoke at $s$. Label the sources $\bk{sd}{a,x},\bk{se}{b,y}$
and the target $\bk{ab}{x,y}$, orienting a block target as necessary.
Replace the three books by
\[
                        dax,\quad eby,\quad say,\quad sbx .
\]
These four singles preserve the score of twelve and free both bases,
as in Lemma~\ref{structured}. They use only the three supports and
possibly a target-block edge, avoiding the three insertions.
\end{enumerate}
The inputs conflicting with a fixed input meet one another, since
they are on one page or consist of just one block edge. Thus at
most one option on a given demand can have an input conflicting
with a fixed one, by Lemma~\ref{two-book}.

We also use two observations at $S\in\mathcal U'$. First $P_S$
meets $S$ only in the endpoint of its spoke on $g_S$. Write
$S=xyb$, $g_S=xy$, $A_S=xyd$ with $xd$ the spoke. The book misses
$y$ since $yd$ is exterior and an ordinary closing, if present,
belongs to $O^+$. If the book contains $b$, then $x,b$ are its two
tips by the single edge $xb$. Thus $bd$ is a spoke, giving a basic
spoke contact on $yb$, contrary to the empty list at $h_S$ or
Lemma~\ref{giant} at $f_S$.

Second, the target of $J_S$ cannot be $P_S$. If $J_S$ is on $h_S$,
its base contains the tip of $A_S$, a vertex missed by the target.
If it is on $g_S$, an ordinary target misses both endpoints of $g_S$.
Indeed write the base as $\beta t$ and the red edge as $\alpha t$.
The target misses $\beta,t$. If it contains $\alpha$, this vertex
has a spoke to some endpoint $c$ of the input, which misses $S$.
Then $\alpha tc$ is a two-book contact since $tc$ is a source spoke,
contrary to Lemma~\ref{structured}.

\begin{lemma}\label{merged}
The following restrictions hold in $\Gamma$.
\begin{enumerate}
\item Every nonexceptional adjacency within $\mathcal U'$ is an
equal-red edge. At both ends of such an edge there is a unique $J$,
on $g$.
\item A nonexceptional adjacency meeting $\mathcal B\cup\mathcal C$
has no end in $\mathcal C$. At a member $S$ of $\mathcal B$ it is
of one of two forms.
\begin{itemize}
\item If $g_S=rv$, then $T\in\mathcal B$, $g_T=rz$ and the two
pairs of option tips are identical, both giving exterior reds
through $r$. These adjacencies form a matching.
\item If $g_S=uv$, one option is $uvw$. At $T$ there is the
corresponding option $wzu$ if $T\in\mathcal B$, or a unique
$J_T=wzu$ on $g_T$ if $T\in\mathcal U'$.
\end{itemize}
\item Consider an exceptional edge issued by $S\in\mathcal U'$
having some $J_S$ with exterior red. Unless this is an equal-red
edge, $T$ belongs to $\mathcal B$ with option $wzu$ or to
$\mathcal U'$ with a unique $J_T$ having the red of $W$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Two spoke contacts with different reds.}
Suppose $S,T\in\mathcal U'$ with $A_S,A_T$ having different reds
and the edge nonexceptional. Their spokes coincide or are on opposite
pages of one book $P$, by the exchange with $W,A_S,A_T$.
The exchange with $W,J_S,A_T$ then forces $J_S$ to use the red
of $W$ or $A_T$, since its target is not $P$. The symmetric
assertion holds at $T$. Neither $J$ can therefore be on $h$.

If $g_S=uv$, the tip of $A_S$ misses $T$. It cannot be $r$,
and tip $w$ would use $uw$, contrary to nonexceptionality.
Tip $z$ would make $uz$ or $vz$ exterior, giving a basic contact
on $rz$ with a single partner. This is impossible on either
$g_T$ or $h_T$. Thus the red of $A_S$ misses $T$, so $J_T$ uses
$uw$ and $g_T=wz$. Applying the same argument at $T$ shows that
$J_S$ also uses $uw$. This applies whenever at least one of
$g_S,g_T$ misses $r$.

The alternative $g_S=rv$, $g_T=rz$ is impossible. In that case each
$J$ must use the other $A$ contact's red. Write $A_S=rvt$, $A_T=rze$.
Both tips miss $S,T$ since $ru,rv,rw,rz$ are single edges. Each
red edge meets the opposite $g$, so the reds are $rt,re$ with
$t\ne e$. Now $vt,ze$ are spokes of $P$, whereas $ve,zt$ are
the released bases of $J_S,J_T$. The latter are two distinct pairs
on the four vertices of $P$, neither a spoke of $P$. They must
be its base and closing. An ordinary book whose closing is an
ordinary base cannot itself have its base released.

We are left with $g_S=uv$, $g_T=wz$, $J_S=uvw$, $J_T=wzu$
with bases $vw,uz$. The book $P$ meets $S,T$ respectively in one
vertex of $\{u,v\}$ and one of $\{w,z\}$. It cannot contain $u,w$
as $uw$ is exterior. If it contains $u,z$, these vertices are both
tips or both base endpoints by the released base $uz$. Writing
$A_T=wzd'$ with spoke $zd'$, we obtain a spoke $ud'$ with $uw,wd'$
both exterior, contrary to Lemma~\ref{external}. The case $v,w$
is symmetric. Thus $P$ contains $v,z$. Write $A_S=uvd$ with spoke
$vd$ and exterior $ud$. If $v,z$ are both tips or both base
endpoints then $zd$ is a spoke, giving a forbidden two-book
contact $uzd$. Thus, by symmetry, $v$ is a tip and $z$ a base
endpoint. Replace $S,T$ by
\[
                     \bk{uw}{r,z},\qquad rvz,\qquad uvd .
\]
They use the base $uz$ and the two spokes $vz,vd$ on one page
of $P$. They are disjoint since $d$ misses $T$. Drop this page.
The source on $uz$ is not $P$, which misses $u$, and its target
misses $z$, so also differs from $P$. Rotate the source and adjust
its target for one point. Its input avoids the insertions, whose
only ordinary spokes are in $P$. The gain is at least $10-6-2=2$,
a contradiction.

\medskip\noindent\emph{Nonexceptional equal-red edges.}
Temporarily write the common exterior red as $ab$ and $S=axy$,
$g_S=ax$, $A_S=axb$, with $xb$ a spoke. There are two cases.
\begin{itemize}
\item If $T=azw$ with $g_T=az$ and $A_T=azb$, then $f_S=ay$,
$f_T=aw$ and $W$ has red $yw$. No $J_S$ can use $h_S=xy$
since it would need the red $ab$.
\item If $T=bzw$ with $g_T=bz$ and $A_T=bza$, then $y=w$,
since $xb,az$ are spokes. As the red of $W$ cannot be $ab$
or a spoke, it must be $xz$, with $f_S=xy$, $f_T=zy$.
A $J_S$ on $h_S=ay$ would use the base $by$ in $T$, impossible.
\end{itemize}
In either case each $J_S$ is on $g_S$, and the same holds at $T$.
The contacts $W,J_S,A_T$ are disjoint. Indeed $J_S$ has a red
different from $ab$, cannot use $yw$ in the first case and
cannot have tip $z$ in the second since $az$ is a spoke.
Consequently the input of $J_S$ equals the spoke of $A_T$ or
is on the opposite page in $P_T$. Equality in the second case
is impossible since the input misses $S$ but the spoke is $az$.
For equality in the first case write $J_S=axt$. The source with
input $zb$ would have base $xt$, since a base through $a$ would
force $ab$ to be a spoke. Thus it contains the spoke $xb$ and
so is $P_S$. In particular $z$ belongs to $P_S$. But by symmetry
the target of $J_T$ must be $P_S$, which is impossible since
that target misses $g_T=az$. This leaves only the opposite page
at each end. Since two inputs on any one page intersect,
Lemma~\ref{two-book} forces a unique $J$ at each end.

\medskip\noindent\emph{Two endpoints with options.}
Consider a nonexceptional edge with $S\in\mathcal B\cup\mathcal C$,
and write $g=g_S$. An option on $rv$ has neither tip $w$ nor
$z$, since $rw,rz$ are single edges. On $uv$ exclude tip $w$.
Tip $z$ there is impossible, since either $uz$ or $vz$ is exterior
and gives a basic contact with a single partner on $rz$, impossible
even if $T\in\mathcal U'$. All retained options have tips outside
the five vertices.

When $T\in\mathcal B\cup\mathcal C$ make the same exclusions at
$T$. Two retained options, one at either end, are disjoint from
$W$ and one another, provided we choose different tips when both
option edges contain $r$. Thus any such choice forces conflicting
inputs. In particular $\mathcal C$ cannot occur. Indeed a fixed
choice at the other side excludes at most one option by input
conflict, and at most one more by the tip restrictions.

For $S,T\in\mathcal B$, unless both option edges contain $r$
there must be a lost tip on each side, as two remaining options
on either side suffice. Thus $g_S=uv$, $g_T=wz$ with respective
options $uvw,wzu$. Moreover the two remaining tips are distinct.
Otherwise the corresponding bases would share that tip, allowing
the four-single replacement above even in case of conflicting inputs.

When both option edges contain $r$, the two pairs of tips must be
identical, say $t,e$. Otherwise choose a tip absent from the other
pair and avoid the one possible input conflict. In particular
both choices with distinct tips force conflicting inputs.
We claim that both $rt,re$ are exterior. Suppose $re$ is a
base, using the same source at either end. If $rt$ is also a
base, the common endpoint $r$ again permits the four-single
replacement. If $rt$ is exterior, the two inputs of the sources
on $vt,zt$ would both conflict with the fixed input from $re$.
But the former inputs are vertex-disjoint since their sources
share $t$, a contradiction. This proves the claim. Moreover
for fixed $S$ the input from $zt$ conflicts with the fixed
input from $ve$. There is at most one such $z$ since two
sources sharing $t$ have disjoint inputs. This determines $T$
by $rz$, giving the matching assertion.

\medskip\noindent\emph{One endpoint with options and one with a spoke.}
Suppose $T\in\mathcal U'$, with $A_T$ on $l=g_T$, either $rz$
or $wz$, of tip $t$. This tip is outside $S$. Indeed tip $u$
would use $ru$ or $uw$, contrary to nonexceptionality. Tip $v$
is impossible on $rz$ by the single edge $rv$, and on $wz$ it
would make $wv$ or $zv$ exterior, giving a basic contact on $rv$.
Exclude also tip $t$ from the options of $S$ if both $g$ and $l$
contain $r$. At most one option has been excluded altogether since
then $g=rv$. Each retained option $Y$ avoids $W,A_T$, as its
tip is outside $S,T$ and the two demands either miss one another
in vertices or have different chosen tips at their common vertex.

Write the base of the source of $Y$ as $ib$ with $i$ on $g$,
and the spoke of $A_T$ as $qt$ with $q$ on $l$. The input of
this source cannot be $qt$. Otherwise $iq,it$ are spokes, and
$q\ne r$ since the input avoids $S$.
\begin{itemize}
\item If $q=w$, then $i\ne u$ since $uw$ is exterior. Now $iu$
is a single edge and $iuw$ gives a basic spoke contact at $S$,
impossible on all three edges of $S$.
\item If $q=z$ and $l=rz$, then $rt$ is exterior, $i\ne r$
since $rz$ is a single edge, and $irt$ gives the same contradiction.
\item If $q=z$ and $l=wz$, then $wt$ is exterior. Now $i\ne r$
by the single edge $rz$, and $i\ne u$ since otherwise $ut$ is
a spoke with $uw,wt$ both exterior. Thus $i=v$ and $vz$ is a
spoke in the source. Replace $S,T$ by $W,A_T,rvz$. They are
disjoint since $A_T=wzt$ with $t$ outside $S,T$. The two spokes
$vz,zt$ lie in distinct books, the source and its ordinary target.
Dropping one page in each costs at most two, giving a strict gain.
\end{itemize}
Thus the exchange with $W,Y,A_T$ forces the input of every retained
option to be on the page opposite $qt$. At most one can be there
by vertex-disjointness. This excludes $\mathcal C$, and at
$S\in\mathcal B$ one tip must have been excluded.

Let $Y$ be the retained option. Its target is $P_T$, different
from the target of $J_T$. Thus $W,Y,J_T$ cannot be disjoint by
the two-source exchange. Its mark condition holds since $P_T$
is ordinary. If $g=uv$, then $Y$ misses $T$ in vertices, so
cannot share any edge with $J_T$. Hence $J_T$ uses $uw$.
It cannot lie on $h_T$, by nonexceptionality, so $J_T=wzu$
on $g_T$ and this is the only choice of $J_T$. Note also that
the other option tip $b$ at $S$ is distinct from $t$, since
the target $P_T$ misses $b$ and contains $t$.

Suppose instead $g=rv$. The excluded tip is $t$ with $l=rz$.
The edge $rt$ is exterior since it is exterior or a base in
the option $rvt$ and cannot be a base in $A_T=rzt$. Thus $zt$
is the spoke of $A_T$, and $vt$ is a released base. We have
$J_T$ on $rz$, since on $wz$ it could not share $rt$ with $A_T$.
It therefore avoids $W$. Write $Y=rve$. The forced intersection
of $Y$ with $J_T$ is at $re$, so $J_T=rze$. The edge $re$
is exterior. Otherwise it is the released base used by both
contacts, impossible since they have different targets. Their
bases are consequently $ve,ze$.

Write the input from $ve$ as $ab$, with $a$ a base endpoint
of $P_T$. The input misses $S$ and $e$, and avoids $z,t$ since
the source on $ve$ would otherwise have a spoke $ze$ or $vt$.
Also $w$ does not belong to $P_T$. Thus the nine vertices
$r,u,v,w,z,t,e,a,b$ are distinct. Replace $S,T,P_T$ and
$\bk{ve}{a,b}$ according to the following table.
\[
\begin{array}{c|ccccc}
  P_T &\multicolumn{5}{c}{\text{new groups}}\\ \hline
 \bk{za}{t,b}&ruw&rzt&atv&abz&\bk{ev}{b,r}\\
 \bk{ta}{z,b}&ruw&rzt&abe&erv&\bk{tv}{a,b}
\end{array}
\]
The two cases exhaust the possibilities since the input is on
the page opposite $zt$. In either row the new supports are disjoint,
using only old support edges, the exterior edges $uw,rt,re$ and
the base $vt$. Rotate the source on $vt$ and retain an avoiding
page or face in its target. That target misses $v,t$, hence is
neither removed book, and its input occurs in no new group, since only the three exterior edges
and a released base were added.
The source itself is also distinct from both removed books by
its base. The gain is $16-14-1=1$, excluding this case.

\medskip\noindent\emph{Exceptional edges.}
For the last assertion of the lemma use the labels
\[
 S=abc,\quad f_S=ab,\quad g_S=ac,\quad A_S=acu,
 \quad W=abu,\quad T=buz,\quad f_T=bu,
\]
where $au$ is exterior and $cu$ a spoke. Indeed the shared red
meets both $f_S$ and $g_S$. Choose $J_S$ with exterior red.
It cannot be on $h_S=bc$, since $au$ misses that edge.
Write $J_S=act$. Its tip $t$ is not $u$, and cannot be $z$
as then $az$ or $cz$ would be exterior, giving a basic contact
on $bz$ with a single partner. Thus $J_S$ misses $T$ altogether.

For $T\in\mathcal B\cup\mathcal C$ its options on $bz$ cannot
use tips $a,c$ by the single edges $ba,bc$. On $uz$ discard
tip $a$, while tip $c$ is impossible by the spoke $uc$. Every
retained option avoids $W,J_S$, so its input must conflict with
that of $J_S$. This leaves at most one option, forcing
$T\in\mathcal B$ with option $uza$ on $uz$, as claimed.

For $T\in\mathcal U'$ suppose the red of $A_T$ differs from $au$.
Write $d$ for its tip. Again $d$ cannot be $a,c$ at $bz$.
At $uz$ tip $a$ shares the red $au$, and tip $c$ gives exterior
$zc$ by the spoke $uc$, impossible at $bz$. Hence $d$ misses
$S$, and $W,J_S,A_T$ are disjoint. We claim the input from
$J_S$ is not the spoke $qd$ of $A_T$. Otherwise write the
source base as $it$ with $i\in\{a,c\}$. Then $iq,id,tq$
are spokes and $q\ne b$ since the input misses $S$.
\begin{itemize}
\item If $q=u$, then $i=c$ by the exterior edge $au$. But
$tu$ is then a spoke with $at,au$ exterior.
\item If $q=z$ and $g_T=bz$, then $bd$ is exterior, so $ibd$
is a basic spoke contact on $f_S$ or $h_S$.
\item If $q=z$ and $g_T=uz$, then $ud$ is exterior. For $i=a$
the spoke $ad$ has $au,ud$ exterior. For $i=c$, the disjoint
singles $W,A_T,bcz$ can replace $S,T$ by dropping the two pages
on $cz,zd$ in distinct books, gaining one.
\end{itemize}
All are impossible. Thus the input from $J_S$ lies on the page
opposite $qd$ in $P_T$. Since $J_T$ cannot target $P_T$,
the two-source exchange as above forces $W,J_S,J_T$ to intersect.
As $J_S$ misses $T$, the red of $J_T$ is $au$. Thus $J_T$ is on $g_T$,
as it would share the red of $A_T$ on $h_T$. Two such $J_T$
are impossible by distinctness of the classes on $g_T$. This
completes the proof.
\end{proof}

\subsection{Two additional priority sets}\label{sec:PL}
At $S\in\mathcal P$ call the two exterior base contacts off $f_S$
the options. With $S=ruv$, $f_S=ru$, they are
\[
                  rvd,\quad uvd,\qquad vd\text{ exterior},
\]
with released bases $rd,ud$. The inputs of these sources are
vertex-disjoint by the common endpoint $d$ of the bases.
For $S\in\mathcal L$ we now extend the term option to all base contacts on $g_S$, including those with marks.
At least three are available, exactly one with exterior red edge.
Their inputs are pairwise vertex-disjoint, and their marks are
in distinct blocks, by Lemma~\ref{two-book}. Recall that the third
edge $h_S$ is empty in full in this case. At either class all basic
contacts on $f_S$ have single partners. Indeed for $\mathcal L$
use Lemma~\ref{two-book} with an option in a different class,
and for $\mathcal P$ the common red edge $vd$ misses $f_S$.
These options also suffice for the priority exclusion in
Lemma~\ref{fanbound}. In $\mathcal L$ at most one has the forbidden
tip, and in $\mathcal P$ the common tip cannot be the forbidden one
because both ends of $f_S$ have released bases to it.

We consider a basic contact $W$ joining priority edges, with
$S\in\mathcal P\cup\mathcal L$ and with the notation
\[
   S=ruv,\quad T=rwz,\quad f_S=ru,\quad f_T=rw,\quad
              W=ruw,\qquad uw\text{ exterior}.
\]

As for $\Gamma$, an endpoint $T\in\mathcal U'$ issues this adjacency if $A_T$ and $W$ have the same red edge.
When $T\in\mathcal U'$ issues the adjacency and all its added
base contacts are marked, the later payment rule at $T$ protects
the contact and we omit that adjacency from this argument.
\paragraph{Available options.}
At $\mathcal P$ both options have tip outside the five vertices,
since $rd$ is a released base.
At $\mathcal L$ an option on $rv$ has tip outside the five
vertices as well. On $uv$ exclude tip $w$. Tip $z$ is impossible.
Indeed a loose $uz$ gives two loose edges with the single edge $wz$.
A red $vz$ gives a full contact at $rv=h_S$, a contradiction.
Thus at $\mathcal L$ at least two options remain, and at least
three on $rv$. At $\mathcal B,\mathcal C$ the same exclusions leave
at least one exterior option. Here the exclusion of a tip on the
opposite single uses just emptiness of both opposite basic lists
off the designated edge, as in the proof of Lemma~\ref{merged}.

We will use the two-source exchange preceding Lemma~\ref{merged}
with a fixed exterior option at one end and a choice at the other.
Suppose at least two choices are disjoint from both $W$ and the
fixed option. At most one can have conflicting inputs or require
an incompatible mark at the fixed option's target.
Indeed at an ordinary target only inputs on the opposite page matter.
At a block target only its edge opposite the fixed input matters,
since an adjacent mark can be avoided together with the input by
retaining a face. The opposite edge is either an input, excluding
at most one choice by vertex-disjointness, or a mark, excluding at
most one choice by distinctness of the blocks of marks. The target
of a marked option is never its own mark block. Thus we obtain a
strict gain.

\paragraph{Adjacencies to $\mathcal B,\mathcal C,\mathcal P,\mathcal L$.}
If either end is in $\mathcal L$, put that end at $S$. Choose a
retained exterior option at $T$ if possible. This excludes at most
one further option at $S$, and only if both option edges contain
$r$, when we avoid the chosen tip at $S$. At least two choices
remain, giving the strict gain just proved. Hence the only possible
adjacencies here are between two members of $\mathcal L$, with
each losing its unique exterior option to $W$. These form a matching
since the exterior red of that option and the designated edge
determine $W$.

Suppose instead $S\in\mathcal P$. At
$T\in\mathcal B\cup\mathcal C$ choose an exterior option as above,
also avoiding $d$ if the demand is $rz$. This loses at most one
choice in total. At $T\in\mathcal P$ the common tip cannot be $d$,
since $ud,wd$ would both be released bases, making $uwd$ a contact
on two books. Either way both choices at $S$ remain, impossible.

\paragraph{Adjacencies to $\mathcal U'$.}
First suppose $W$ does not have the red of $A_T$. The proof for
one endpoint with options and one with a spoke in
Lemma~\ref{merged} shows that the tip $t$ of $A_T$ is outside
$S,T$. Its exclusion uses only emptiness of the two basic lists
at $S$ off $f_S$. For $\mathcal L$ discard also tip $t$ if both
demands contain $r$. At least two options remain.
For $\mathcal P$ we have $t\ne d$. On $rz$ this follows since
$rd$ is a released base. On $wz$, an exterior $wd$ is impossible
by Lemma~\ref{external} with $ud,uw$, and a spoke $wd$ is impossible
by Lemma~\ref{structured} on the same triangle. Thus both options
remain in this case too.

For each retained option the input cannot equal the spoke of $A_T$.
Indeed the three cases in the input check for this exchange in
Lemma~\ref{merged} use only the absence of basic spoke contacts
on all three edges of $S$, and apply to each option separately,
including a marked one. Consequently each retained input lies on
the opposite page in the book of $A_T$, impossible by
vertex-disjointness.

Finally suppose $T$ issues this adjacency. Then
$g_T=wz$, $A_T=wzu$ with spoke $uz$. Since we excluded the
all-marked case, choose $J_T$ with exterior red edge. It is on $wz$
since $uw$ misses $rz$. Its tip is neither $u$ nor $v$, the latter
because an exterior $wv$ or $zv$ gives a basic contact at $rv$.
Thus it misses $S$, and the two-source exchange applies with either
of two retained options. This finishes the exclusions.

\subsection{One exterior option and few marks}
Return to basic lengths $m,0,0$ with $m\ge3$, one exterior
option on $g$, and $h$ empty in full. Let $q$ be the number
of further base contacts on $g$, all marked. Let $r$ count the
distinct \emph{inputless} blocks of marked reserves on $g$.
Marks in blocks with inputs need no correction in either branch.
We treated $q\ge2$ as $\mathcal L$, and $r\ge2$ with
$q\le1$ is included among the strong singles as specified in
Section~\ref{sec:single}. Thus suppose $q,r\le1$. We show
the additional saving $1/12$ on tails used below.

Condition on $g$ crossing, specifying both endpoint bits, and
on the exterior option being inactive. This event, summed over
the two possible orientations, has probability $1/4$.
Its specified tip lies outside every block containing an endpoint
of $g$, since its edges to the endpoints are exterior and a
released base. If $r=1$, write $K$ for the inputless block of the
reserves and $a$ for its vertex on $g$. With probability $1/2$
at most one of the other three vertices of $K$ has the bit of $a$.
On this event every active mark through $a$ in $K$ is paid,
since if there is any such mark the split is balanced. If $r=0$
we have this protection with probability one.

There is at most one more contact needing attention, a marked base
contact. If its block is $K$ it is already protected on the indicated
event. Otherwise its tip is outside $K$, since its two incident
edges to $g$ are a released base and a mark of a different block.
Its activation bit is therefore still fair, independently of the
specified event. Even if active, its mark is paid with conditional
probability at least $1/3$ by the independent choice of opposite
edges on unbalanced splits. Thus with conditional probability at least
$(1/2)(1/2+1/6)=1/3$ the payment on $g$ can be omitted. This
gives the claimed tails saving and completes the case.
\subsection{A short spoke}
Let $K_{\rm b}$ consist of the weak singles of basic lengths $m,1,0$ with $m\ge2$, no addition off the long edge and a spoke partner in the sole basic contact off that edge. These will be the original members of $K$ in the discussion on page~\pageref{guide:K}.
At a member of $K_{\rm b}$ let the long demand be $f=ab$, the short demand $ac$, and the unique short contact $A=acu$ with spoke partner. At $f$ count as an obligation any basic spoke contact or any basic contact using the exterior red of $A$.
\begin{lemma}\label{lem:basicpage}
There is at most one obligation at $f$. Every basic contact joining $f$ to the long edge of a fan whose paired spokes belong to distinct ordinary books is such an obligation.
\end{lemma}
\begin{proof}
A contact of tip $u$ on $f$ shares the red of $A$. At any basic spoke contact $abv$ with $v\ne u$ the two spokes must be on opposite pages of one book. Otherwise replace the single by both contacts at a cost of at most two points in books, gaining at least one. If $bv$ is a spoke, then for $au$ a spoke the tips $a,b$ force $av$ to be a spoke. For $cu$ a spoke the tips $c,b$ force $cv$ to be a spoke and $acv$ to be a second basic contact. Both are impossible. So $av$ is the spoke. Now $cu$ cannot be a spoke since the exterior edge $au$ would lie within the four vertices of a book. With $au,av$ on opposite pages, $a$ is a base endpoint and $v$ is unique. In this orientation the red $cu$ misses $f$. This proves the first assertion.

Write the two singles as a fan $S=ruv$ as in the statement with long edge $ru$, and $T=rwz\in K_{\rm b}$ with long edge $rw$. Let $W=ruw$ have exterior red $uw$, different, for a contradiction, from the red of the short contact $A$ at $T$. Then $W,A$ are disjoint in edges. In particular the only possible common edge apart from the single edges would have been their common red.

Writing $y$ for the paired tip of $S$, the edges $ry,uy$ are spokes in different books and $vy$ is exterior. Neither $w$ nor $z$ lies in $\{r,u,v,y\}$ by the single edges and the spoke at $r$. When $A$ uses $wz$ it therefore avoids both paired contacts, and we take one using a different book from $A$. When $A$ uses $rz$, its tip is neither $u$ nor $v$. For tip $y$ its spoke is $ry$, so take $uvy$. For every other possible tip choose the paired contact using a different book. In all cases the three contacts replace two singles for a gain of three at cost at most two.
\end{proof}

\section{Fans}\label{sec:fans}

Let $\Phi=axy$ be a fan with apex $a$, long edge $xy$ and paired
red $au$. Suppose that the paired red is unique among fans.
We may also omit a latent edge whose ordinary choices are already
met. Its paired contact is protected in the deterministic cover
by the single partner. Indeed, the partner edge cannot be unused,
and two omitted short edges in this contact would have the same
paired red. Lemma~\ref{inact} applies to all the omissions
simultaneously.

If a short edge with a single partner closes an ordinary book,
choose that edge at this fan and include its special base in
Lemma~\ref{special}. In the remaining cases no short edge
with a single partner closes an ordinary book.
\subsection{Two spoke partners}

Suppose first that $xu,yu$ are spokes of the same ordinary book.
Since $xy$ is a single edge, the two tips of this book are $x,y$.
Write it as $\bk{uv}{x,y}$. We may replace the two groups as follows.
\begin{equation}\label{fanchange}
       axy,\ \bk{uv}{x,y}\qquad\longrightarrow\qquad
       vxy,\ \bk{au}{x,y}.
\end{equation}
The score is unchanged, and the union of the supports loses only
$uv$ and gains only $au$. We call $uv$ a reconfigured base.
The books used at different fans in this rule are distinct, since
their tip pairs determine the long edges of their fans. None has a
special base. The changes~\eqref{fanchange} are therefore possible
simultaneously on any subset of the indicated fans, by the uniqueness
of their paired reds.

On heads take these bases only when noncrossing.
At the corresponding fan take $au$ whenever noncrossing
and $xy$ whenever crossing.
To verify the rule, consider a triangle $T$ on a reconfigured base
$uv$. If all its edges lie in $O^+$ then one of its noncrossing
edges is taken. If $T$ contains $au$, its last edge $av$ belongs to
$O^+$, since otherwise $axv$ gives a second basic contact on $ax$.
Again every noncrossing edge of $T$ is taken. Use
the same observation at any other reconfigured base of $T$.

Thus suppose $T$ contains an exterior edge $e$, no compulsory base
and none of the paired reds introduced by reconfiguring its own
bases. If it contains two reconfigured bases, make both
changes~\eqref{fanchange}. Now $T$ can be added to the family, a
contradiction. If the remaining edge besides $uv,e$ is a released
base of the original full coloring, make the change at $uv$ and
rotate the source of this release onto its input. The target of
the source is distinct from the reconfigured book since it misses
both endpoints of the source base. The input is absent from $T$
and the changed groups, whose only new edge is exterior. We can
therefore insert $T$ at the cost of at most one point for the
target, impossible.

If the remaining edge besides $uv,e$ is not an ordinary base, make just the change at $uv$.
Every single edge and ordinary spoke at the two changed groups is
still a single edge or ordinary spoke. Thus $T$ can be added or
attached at a single, possibly after orienting a block away from
its edge or dropping one page at an ordinary spoke. This is again
a strict gain.

It remains that $T$ contains the special base of a book $Q$ closing
at a single $S$. Here $S\ne \Phi$ since $\Phi$ has no single paired
partner. Make~\eqref{fanchange}, remove $S$, rotate $Q$ onto
its closing and insert $T$. These operations preserve the score.
Unless $S$ is symmetric, on the two demands at $S$ used in Lemma~\ref{special}, at least three
different tips occur among the basic witnesses and reserves. Indeed
this holds immediately for reserve strong singles, by definition for nonsymmetric ordinary strong singles and by the
long list at a fan. For a medium single the only issue is a basic
list of length two containing the basic singleton tip, in which
case the longer list has a reserve. Choose one witness avoiding
$e,au$ as loose edges. Each of these two exterior edges forbids at
most one tip at $S$. When $S$ is symmetric such a witness is also available. Otherwise $e,au$ must be the two basic red edges through the extra vertex of $S$. Write $T=uvw$. If $uw$ is the special base, $e=vw$ is disjoint from $au$, since $w=a$ would make that base exterior. If $vw$ is the special base, $e=uw$ meets $au$ at $u$. Then $w$ would be a basic tip of $S$, impossible since its edges to the endpoints of the closing are spokes. The witness avoids the other two edges of $T$
since neither base occurs in a basic witness or reserve. Its partner
outside $S$ is still a single edge or ordinary spoke after
\eqref{fanchange} and the rotation of $Q$. A block supplying a
loose edge can omit that edge. An attachment, or insertion after
dropping the affected page, now gives a strict gain. This proves
the asserted compatibility with the special bases.
\begin{lemma}\label{fanbound}
The following statements hold whether or not the paired red edge is unique. At a fan with both paired partners on ordinary spokes, the long edge
has no basic contact with a book partner. Two long edges of such
fans never occur together in a basic contact. When the paired spokes
belong to distinct books, the long edge has no basic contact with a
priority edge of $\mathcal B,\mathcal C,\mathcal U,\mathcal P$ or $\mathcal L$ as defined
in Section~\ref{sec:tiers}.
\end{lemma}
\begin{proof}
A basic spoke contact on $xy$ has tip different from $u$, since $xu,yu$
are blue. If its book differs from the book of either paired spoke,
insert the two corresponding contacts in place of $\Phi$, dropping one
page in each book. This gains at least $6-3-2=1$. If all three
spokes belong to the same book, $x,y$ are its tips, so a spoke from
one to a base endpoint has a companion from the other. There can be
no exterior edge completing that contact.

Suppose $axy,bxz$ are two such fans with a common contact $xyz$ on
their long edges, and $yz$ exterior. Let $u,v$ be the respective
paired tips. The five vertices $a,b,x,y,z$ are distinct. The tip $u$
is outside $bxz$, since $xu$ is a spoke and $yz$ is exterior while
$yu$ is a spoke. Similarly $v$ is outside $axy$. If $u=v$ the
two spokes $yu,zu$ together with $yz$ are impossible. Indeed two
spokes completed by an exterior edge would give a closing, impossible since an ordinary closing is never exterior, or a contact without a single, contrary to Lemma~\ref{structured}. Otherwise choose one
short contact at each fan with different spoke books. Failure would
put all four paired spokes in one book, which would have to have all
of $x,y,z$ among its tips by the two single edges $xy,xz$. The two
short contacts and $xyz$ are disjoint. Replacing both fans by these
three triangles, dropping one page from each of the two books, gains at least $9-6-2=1$.

Now write $P,Q$ for the distinct books at $xu,yu$. Suppose a basic
contact $W=xyz$ with $yz$ exterior has $xz$ a priority edge
at $K=xbz$. The vertices $b,z$ are outside $\{a,x,y,u\}$ because
$xb,xz$ are single edges outside $\Phi$ and $xu$ is a spoke.
We use only the following properties of the priority classes, given
by their definitions in Section~\ref{sec:tiers}.
At $\mathcal B,\mathcal C,\mathcal L$ one of the two other edges of $K$ has
at least two full base contacts. At $\mathcal P$ each of them has a full base contact. At $\mathcal U$ these other two
edges between them have at least one full base contact and a basic
spoke contact.

Let $G$ be such a base contact with tip different from $y$. It
avoids $W$ and both short contacts of $\Phi$. Indeed for $bz$ this
follows since both vertices lie outside the short contacts.
For $xb$ the tip cannot be $a$ or $u$, since $xa$ is a single
edge and $xu$ is a spoke whereas $G$ requires a released base or a
red edge through $x$.

Choose a short contact $U$ whose spoke book is not the target of
the source of $G$. Replace $K,\Phi$ by $W,G,U$. Rotate that source
onto its input and keep a page or face at its target avoiding the
input, at cost one. The only spoke of the insertions is not in the
target. If $G$ uses a mark its block can omit it independently,
since a block target misses $K$ by Lemma~\ref{structured}. Freeing
the spoke costs one further point, even if its book is the source
itself, when we keep a rotated face avoiding that spoke. This gains
at least $9-6-2=1$, impossible.

Thus every such base contact has tip $y$, and can occur only on
$bz$ since $xy$ is a single edge. Only $\mathcal U$ remains. Its
basic spoke contact $A$ at $bz$ or $xb$ cannot have tip $y$, since
$bzy$ is a base contact and $xy$ a single edge. If $A$ is on $bz$,
it avoids both short contacts as before. If on $xb$, it cannot
have tip $a$. For tip $u$ it uses the spoke $xu$ and avoids $ayu$.
For other tips it avoids both short contacts. Hence we can always
take a short contact disjoint from $A$ with its spoke book different
from the one in $A$. Replace $K,\Phi$ by these two contacts and
$W$, dropping one page in each of the two books. The gain is again
$9-6-2=1$.
\end{proof}
\subsection{One or two single partners}

Suppose first that $xu$ is a spoke and $yu$ a single edge. We omit
$ay$ in the deterministic cover. To justify this, suppose $R'=ayt$
is an ordinary choice. Neither $x$ nor $u$ belongs to $R'$. The
book of $xu$ does not contain $a$, since $au$ is exterior. It does
not contain $y$ either, since $x,y$ would be its tips and $yu$
would be a spoke. Thus it supplies no spoke of $R'$. Remove $\Phi$ and
insert $axu,R'$, freeing the three spokes for at most three points. Take a
basic witness on $xy$ with tip different from $u,t$. It avoids the
insertions and gives at least one more point by the witness
accounting, including the option of attaching an old page to this
witness. This gives a strict gain, as required.

It remains to consider two single partners $xu,yu$. Neither is a short edge of another fan by uniqueness of the paired red. If either incidence at these partners is dispensable in the full cut, or if either partner edge is the long edge of a fan with two paired spokes in distinct books, keep the two cut payments for the long edge and the paired red, and omit one latent edge in the deterministic cover at no extra cost, as follows.
\begin{lemma}\label{fanguard}
If the contact $W=axu$ has a dispensable incidence at its
single partner $K=xub$, then $ay$ admits no ordinary choice.
\end{lemma}
\begin{proof}
Suppose there is an ordinary choice $R'=ayt$. Neither $x$ nor $u$
belongs to $R'$. A basic witness on $xy$ cannot have tip $u$ since
$xu,yu$ are single edges, or tip $t$ since then $xt$ is exterior
and $axt$ would be a second basic contact on $ax$.

Apply the first part of the proof of Lemma~\ref{guard} to
$S=\Phi$ and $T=K$, substituting $(x,a,y,u,b)$ for its
$(u,v,x,w,y)$. The certifying transversal has two base
contacts in addition to $W$, one of them $Y=xbr$. The common
target $P$ of their sources misses $\Phi$ and $K$ in vertices.
Indeed the only step of that claim using regularity is the
exclusion of a tip $y$ for a source based through $u$ in our
notation. Here this follows immediately since $yu$ is a single
edge. The exchanges for a source based through $b$ use no
property of $\Phi$ other than its being a single containing
the edge $ax$ of $W$.

A basic witness $xyb$ would permit replacing $\Phi,K$ by $W,xyb,R'$
at gain at least $9-6-2=1$. Choose a basic witness $V$ at $xy$
avoiding $b,r$. It has a partner outside $\Phi,K$ and is disjoint
from $W,Y,R'$. Remove $\Phi,K$ and insert $W,Y,R'$. Rotate the
source $U$ of $Y$ onto its input, retaining a page or face at $P$
avoiding that input, at cost one. No edge of $P$ occurs in
$W,Y,R',V$ since each triangle uses two vertices of $\Phi$ or
of $K$. Any block containing the red edge of $Y$ is distinct
from $P$ and can avoid that edge.

The source $U$ contains neither $a$ nor $y$. Its tips lie in $P$,
and its base is $xr$ or $br$, with $r\notin\{a,y\}$ since $xr$ is a
base or a red edge. Thus it supplies no spoke of $R'$. Allow one
point for each spoke of $R'$. The witness $V$ gives at least one
additional point by the usual accounting. If it uses a spoke of
$U$, keep only the rotated face avoiding that spoke, at an extra
cost of one covered by $V$. Hence we gain at least
$9-6-1-2+1=1$, a contradiction.
\end{proof}

Lemma~\ref{fanguard} deals with the first of the two cases.
Next suppose that $xu$ is the long edge of a fan $K=xub$ with
paired tip $d$ and spokes $xd,ud$ from distinct books. Let
$R'=ayt$ be an ordinary choice. Again $x,u$ lie outside $R'$,
and $d$ lies outside $\Phi$ by the spoke $xd$. We show that $R'$ uses
a spoke on the page opposite $xd$ in its book and a spoke on the page opposite $ud$ in its book. If this fails,
let $A$ be the corresponding short contact of $K$. Remove $\Phi,K$
and insert $W=axu,A,R'$. They are disjoint and freeing the spokes
costs at most three. Take a basic witness at $xy$ avoiding tips
$b,d$. It cannot have tip $u$ since $xu,yu$ are blue. Nor can its
tip be $t$, since that would make $xt$ exterior and give a second
contact on $ax$ via the spoke $at$. Thus this witness avoids the
three insertions and has a partner outside $\Phi,K$. Its additional
point gives a strict gain, proving the assertion. But then $at$
belongs to a book containing $x$ or $u$. This is impossible since
$ax$ is a single edge that closes no book and $au$ is exterior.
Hence we may omit $ay$.

\section{The deterministic cover}\label{sec:end}
We can now complete the first cover. Triangles using three
books must be covered even before any single edge is omitted.
Once they are covered, the analysis of Section~\ref{sec:inactive}
reduces the cost of omissions to the ordinary choices of
Section~\ref{sec:guard}.

\begin{theorem}\label{residual-seven}
All triangles on spokes of three different ordinary books can
be met by at most $6d$ edges.
\end{theorem}
\begin{proof}
Let $\mathcal H$ be the set of \emph{all} triangles on spokes of three distinct books in any given subset of the ordinary books. In particular we do not filter out triangles already met by the supplement. We will show that $6d$ edges suffice to cover this family. For $T\in\mathcal H$, a \emph{local cover at $T$} is a set of edges meeting every member of $\mathcal H$ that uses any of the three books used by $T$. Most of the proof concerns the existence of a local cover of size at most six.

Two members of $\mathcal H$ without a common edge but sharing a book have to use opposite pages in at least one common book. Otherwise we can retain one page avoiding all their spokes in each of at most five books, and gain six points by inserting both triangles. For $T\in\mathcal H$ write $F(T)$ for the six spokes on the pages opposite its three used pages. Thus only triangles sharing an edge of $T$ can still need protection among the triangles we wish to cover. Call an edge of $T$ \emph{necessary} if some member of $\mathcal H$ other than $T$ uses it and avoids $F(T)$. We can take $F(T)$ and the necessary edges, including one arbitrary edge of $T$ if none is necessary.

Call a page \emph{double} if both its spokes occur in members of $\mathcal H$. First we analyze a double page $uvx$ of $P=\bk{uv}{x,y}$. Suppose $uxr,vxs$ belong to $\mathcal H$, with $r\ne s$. These last two vertices are outside $P$, since the edges of the triangle must come from different books. Let $Q,R$ supply $ur,xr$ respectively. The triangles share no edge. We claim that
\begin{equation}\label{res-alts}
              Q=\bk{rs}{u,v}\quad\text{or}\quad R=\bk{xt}{r,s}
\end{equation}
for some $t$. Indeed $Q$ cannot contain $x$. If it did, $u,x$ would have to be its tips since $ux$ belongs to $P$, and $xr$ would be another spoke of $Q$. So if $Q$ supplies a spoke of $vxs$ it must supply $vs$. Then $u,v$ must be tips by the edge $uv$, giving the first possibility. If $R$ contains $v$ then $v,x$ are its tips, so it cannot supply either $vs$ or $xs$ without supplying both. Thus $R$ can witness the required opposite pages only at $xs$, yielding the second possibility. In the first possibility $uxs,vxr$ also belong to $\mathcal H$ by the spokes $us,vr$ of $Q$.

Suppose $T=uxr$ has necessary edge $ux$ on this double page. Let $uxs$ witness necessity. Then $xr,xs$ are not on opposite pages of a common book. Some $vxw$ belongs to $\mathcal H$. We can arrange $w\in\{r,s\}$. Otherwise compare $vxw$ with each of $uxr,uxs$. The second alternative of~\eqref{res-alts} cannot hold twice, since the book of $xw$ has only one spoke on its opposite page through the base endpoint $x$. The first alternative therefore supplies a triangle with the desired third vertex. Comparing this triangle with the one of $uxr,uxs$ with a different third vertex now forces $Q=\bk{rs}{u,v}$, since $xr,xs$ do not lie on opposite pages of one book. We have all four triangles with vertices $x$, one of $u,v$ and one of $r,s$.

The page of $Q$ containing $ur$ is double and $ur$ is not necessary. To see this, compare any $urw$ with $w\ne x$ to $usx$ on the same page of $Q$. The first alternative in~\eqref{res-alts}, now at $Q$, would place $sx,rx$ on opposite pages of $\bk{wx}{r,s}$. The second makes $w,x$ the tips of the book supplying $ux$, so $w=y$ and $urw$ meets $uy\in F(T)$. On the other page of $Q$ the same argument comparing $vrw$ to $vsx$ or $vsw$ to $vrx$ shows every triangle on $vr$ or $vs$ has third vertex $x$ or $y$. Thus $vr,vs$ in $F(T)$ can be replaced by $vx$ alone, since $vy$ was already taken.

The assignment $ux\mapsto ur$ just constructed from necessary edges on double pages to nonnecessary edges on double pages is injective. The common vertex $u$ is the tip of the target edge $ur$ in $Q$. Hence that target specifies the other edge of $T$ at $u$, which is its only possible preimage.

\medskip
\noindent\emph{Pages when no small local cover exists.}
Assume that $\mathcal H$ is nonempty and no local cover has size at most six. A page is \emph{hard} if the members of $\mathcal H$ using it cannot be met by at most one edge. Every hard page is double. For each $T$ let $m$ count the double pages used by $T$. Of the $m$ edges on double pages, at most $\lfloor m/2\rfloor$ are necessary by the injection above. Thus at most $3-m+\lfloor m/2\rfloor$ edges of $T$ are necessary. We record two consequences.
\begin{enumerate}
\item For $m=3$, at most one edge is necessary. If any opposite page were not hard, its two spokes in $F(T)$ could be replaced by at most one edge, giving a local cover of size at most six. Moreover, if there is a necessary edge, the replacement of $vr,vs$ by $vx$ established above also gives such a cover. Thus all opposite pages are hard and no edge is necessary.
\item For $m=2$, at most two edges are necessary. We claim that every book of $T$ with a nondouble page has a hard page opposite the one used by $T$. If there is at most one necessary edge, this follows as before. Otherwise one necessary edge is on a double page, so we have the replacement at $Q$ above. Both pages of $Q$ are double. In either other book we can additionally replace the two opposite spokes by at most one edge if that page is not hard. These two changes are compatible even if this latter book is $P$. Indeed every triangle on $vy$ remains covered, as required for the replacement at $Q$. This would give a local cover of size at most six.
\end{enumerate}

No hard page can be opposite a nondouble page. Otherwise every triangle using this hard page must have $m=1$, by the two conclusions just obtained. There are triangles $uxr,vxs$ using the two spokes of the hard page, with $r\ne s$. Indeed if no such choice exists, all triangles on the page contain the same edge from $x$ to a fixed outside vertex. These two triangles share no edge and use opposite pages in some other common book. Both those pages are nondouble since each triangle has $m=1$. Consequently $uxr$ has at least two nondouble opposite pages. At most two of its edges are necessary, since a necessary edge on a double page forces a second double page. Thus a local cover of size at most six exists, a contradiction.

Now every nondouble page used by $T$ has a nonhard opposite page. For $m=2$ this contradicts the second conclusion above. For $m=1$ two nonhard opposite pages and at most two necessary edges suffice, and for $m=0$ three nonhard opposite pages and all three edges of $T$ suffice. Both counts are at most six. Thus every triangle uses three double pages. By the first conclusion every book in use has two hard pages and no edge of any triangle is necessary.

\medskip
\noindent\emph{A directed graph on the pages.}
Discard books not in use. For any page $uvx$ take $uxr,vxs$ as above with $r\ne s$. We claim that the second alternative of~\eqref{res-alts} must hold. Indeed, in the first alternative we have $uxs\in\mathcal H$. As $ux$ is not necessary for $uxr$, the triangle $uxs$ meets $F(uxr)$. Its edge $us$ is on the same page of $Q$ as $ur$, so $xs$ must be on the opposite page from $xr$. This gives the second alternative as well. Every member on $uvx$ has third vertex in $\{r,s\}$. An additional triangle $uxw$ with $w\notin\{r,s\}$ would force $xw$ onto the page opposite $xs$ in the book $\bk{xt}{r,s}$ by comparison with $vxs$, impossible. The argument for $vxw$ is symmetric.

Map the page $uvx$ to the pair $(R,x)$ of the book $R=\bk{xt}{r,s}$ and its base endpoint $x$. This is well-defined by the preceding paragraph. Orient every spoke from its base endpoint to its tip. In any member of $\mathcal H$ the edge entering a tip $x$ is followed by an edge leaving $x$ in the book $R$ specified by the map. Thus each triangle is cyclically oriented. The map is onto the pairs of a book and one of its base endpoints. Indeed each spoke occurs in a triangle, whose preceding edge specifies a preimage. Since there are two pages and two such pairs per book, the map is bijective.

Form a directed graph on the pages. A page mapping to $(R,x)$ has arcs to the two pages of $R$, representing the two spokes of $R$ leaving $x$. Thus the arcs correspond bijectively to the spokes. Each page has two predecessors, the same two as its opposite page. Each member of $\mathcal H$ is represented by a directed three-cycle.

Suppose some spoke occurs twice, and choose $T$ containing it. Let $A_i$, for $i$ modulo three, be the cyclically ordered pages of $T$, with opposite pages $S_i$. The two predecessors of $A_i$ and of $S_i$ are $A_{i-1}$ and some $B_{i-1}$. Write
\[
          p_i=A_{i-1}\to A_i,\qquad r_i=B_{i-1}\to A_i .
\]
Take the spokes of all three arcs $B_{i-1}\to S_i$. For each $i$ take also $p_{i+1}$ if it occurs in a second triangle, and $r_i$ otherwise. This meets $T$ since it contains a repeated spoke, and meets every other triangle sharing a spoke with $T$. Any remaining triangle touching a book of $T$ must visit some $A_i$, since any unpaid arc entering $S_j$ comes from $A_{j-1}$. Avoiding all the $p_j$, its cycle must be
\[
                  B_{i-1}\to A_i\to S_{i+1}\to B_{i-1}.
\]
Since $r_i$ was not taken, $p_{i+1}$ is repeated. A second cycle using it must be $A_i\to A_{i+1}\to S_{i-1}\to A_i$, whence $B_{i-1}=S_{i-1}$. But $S_{i+1}\to S_{i-1}$ is one of the three arcs taken initially, since its tail is not $A_{i+1}$. This contradiction proves that every spoke occurs just once.

\medskip
\noindent\emph{Combining the replacements.}
Start with all ordinary books. Repeatedly choose a triangle having a local cover of size at most six, take those covering edges and delete the three books of the triangle from consideration. If this happens $j$ times, the chosen triangles use disjoint sets of books. In each such triple we can retain one page per book avoiding the chosen triangle and insert that triangle. This replaces three books by four singles of equal total score.

When no further local choice is possible, let $k$ count the books still in use, meaning those occurring in a remaining triangle. If $k>0$, the preceding argument shows that each of their $4k$ spokes occurs exactly once in the remaining triangles. Thus these triangles are edge-disjoint and there are $4k/3$ of them. Replace the $k$ books by these $4k/3$ singles. Again the total score is unchanged. All the replacements use disjoint sets of old supports, so the new family has $p+j+k/3$ groups. Taking a triangle per group gives $j+k/3\le d$. Cover the remaining triangles by taking one edge per triangle. Altogether the cover of the original family $\mathcal H$ has size at most
\[
                    6j+4k/3\le 6d .
\]
\end{proof}
\subsection{Omissions and the resulting bound}
Take the entire core, its supplement of size $D$ and the edges of Theorem~\ref{residual-seven}. Every triangle on the four vertices of a book is covered. Any missed triangle has no exterior edge by Lemmas~\ref{external} and~\ref{structured} applied with the basic coloring. It could not use a block edge and two ordinary spokes, for we could omit the block edge and free the two spokes at cost at most two, inserting the triangle for three points. Spokes from the same book would give an internal face. This leaves only the triangles covered in Theorem~\ref{residual-seven}. The size of this cover is at most $3s+a+D+6d$.

We can simultaneously omit unused edges of nonclosed strong singles
and latent edges of fans, provided all ordinary choices on these edges
are met. Indeed these omitted edges are not closings. A missed triangle
must contain one of them, and so contains no exterior edge by
Lemma~\ref{grow} and the protection of the single partner on
the paired contact of any latent edge. This partner edge cannot
be unused or itself latent, by the uniqueness of the paired red.
By Lemma~\ref{inact} the only remaining possibilities are ordinary
choices. If $b$ counts omissions less extra edges, the resulting
cover has size at most $3s+a+D+6d-b$.

\section{The weighted comparison and regular singles}
\label{sec:overlap-prices}
Keep the normalized optimum and the full coloring of
Sections~\ref{sec:release}--\ref{sec:single}. Let $J_0$ be the
number of released bases, including releases from block inputs,
and $k_0$ the number of inputless blocks. In the full cut choose
tails with probability $q=11/29$, independently of all other
choices. The block rules on the two branches are unchanged.
An inputless block then costs $3-q$ on average. Let $F$
denote the expected saving against the full-cut allowance
of one correction per single, including further base releases.
With $b$ the deterministic net saving at singles, the two rows are
\[
 \begin{split}
 t&\le 3p-2a+D+6d-b,\\
 t&\le 3a+3s/2+s-J_0/2-qk_0-F .
 \end{split}
\]
The first uses the six-edge estimate in the proof of
Theorem~\ref{residual-seven}. Multiply these rows by $44$
and $116$, respectively. Since $D\le J_0+k_0$, this gives
\[
  160t\le392p+264d+30s-44b-116F-14J_0.
\]
Thus our target is
\begin{equation}\label{eq:overlap-target}
              44b+116F+14J_0\ge30s .
\end{equation}
It implies $t\le(49/20)n-(4/5)d$ by $p=n-d$.

The choice of weights makes $116q=44$, canceling the
inputless-block term against its contribution to the supplement.
The part of $116/2$ left after paying $44$ for each original
release is $14$. This is the only amount we may spend
\emph{per released base}, irrespective of its number of uses.

We use these scaled prices throughout. A deterministic omission
earns $44$. An expected correction has multiplier $72$ on heads
and $44$ on tails. Thus a crossing payment in both branches costs
$58$ and a purchase on activation of a single contact costs $29$.
The target per single is a saving of $30$ or, with no other
savings, a correction cost at most $86$. Each released base
has an allowance of $14$, called its ticket. A transfer for
protection is added to the cost at the requester and subtracted
from the cost at the recipient. These transfers cancel. Tickets
are used only in Section~\ref{sec:tickets} and the mixed
calculations specified there.

\subsection{The duality used in choosing omissions}
Inequalities between vectors are understood
componentwise. A superscript $\top$ denotes transposition.
A convex cone is a set closed under addition and multiplication
by nonnegative scalars. We recall the short argument behind the
duality calculation below.

A linear program minimizes or maximizes a linear function subject
to linear inequalities. We need equality of the two optimal values
in the following pair of linear programs
\[
 \min\{a^\top x:Mx\ge b,\ x\ge0\},\qquad
 \max\{b^\top z:M^\top z\le a,\ z\ge0\},
\]
where $M$ is a nonnegative matrix with no zero row and $a,b$
are positive. Call the first problem the primal and the
second its dual. Both have feasible points, by taking all
coordinates large enough in the primal and zero in the dual.
Each optimum is attained. In the primal we may restrict to
points costing at most the cost of a fixed feasible point,
and in the dual each coordinate is bounded by some constraint.
The resulting feasible sets are closed and bounded.
For every feasible pair, $b^\top z\le z^\top Mx\le a^\top x$.
To see that the optima agree, let the first optimum be $C$.
Then for each $\epsilon>0$ the point
$w=(b,C-\epsilon)$ lies outside the closed convex cone
\[
          \{(Mx-v,a^\top x+r):x,v,r\ge0\}.
\]
The cone is closed since bounded last coordinate bounds $x,r$
by positivity of $a$, and then bounded first coordinates bound
$v$, so for any convergent sequence in the cone its
representatives have a convergent subsequence. Take a point
$w_0$ of the cone nearest to $w$. It suffices to minimize
over the compact part within distance $\|w\|$ of $w$, since
the cone contains zero. Put $h=w-w_0$. For any point $y$ in
the cone and $0<\lambda\le1$,
$\|h-\lambda(y-w_0)\|^2\ge\|h\|^2$ by convexity.
Expanding and letting $\lambda$ decrease to zero gives
$h^\top(y-w_0)\le0$. Taking $y=0,2w_0$ yields $h^\top w_0=0$.
Thus $h^\top y\le0$ on the cone and $h^\top w=\|h\|^2>0$.
Write $h=(z,-q)$.
Testing the cone generators gives $z,q\ge0$, $M^\top z\le qa$,
and $b^\top z>q(C-\epsilon)$. We have $q>0$ since every row
of $M$ has a positive entry. Dividing by $q$ and letting
$\epsilon$ decrease to zero proves equality of the optima.

\subsection{The regular singles}
Write $\mathcal V$ for the nonclosed regular singles as in
Section~\ref{sec:selection}. Hereafter a regular neighbor means
a member of $\mathcal V$. Other singles can require protection
at a regular demand on activation of a specified basic contact.
Requests can be on both branches or on heads alone. They must be
fixed before the vertex bits are exposed. They may depend on
the enabled set below and on independent random choices.

An \emph{enabled} single will be allowed to try to omit a
crossing payment. At a disabled single we protect both demands
whenever crossing. Enabling concerns only the cut. We choose
its probabilities using the cost of the deterministic omissions.

\begin{lemma}\label{lem:overlap-regular}
The members of $\mathcal V$ together give the required
saving in~\eqref{eq:overlap-target}, including incoming
transfers of $9$ per request on both branches and $4$
per heads-only request. No payment is required for a request
at a disabled member.
\end{lemma}
\begin{proof}
For $S\in\mathcal V$ let $h_S$ be its unused edge, and let
$e_R,f_R$ be the spokes of an ordinary choice $R$ at $S$.
Delete choices already met by the deterministic supplement.
Below $S$ ranges over $\mathcal V$, $R$ over the remaining
choices and $e$ over their spokes. We use the following
primal and dual linear programs,
with all variables nonnegative.
\[
 \begin{array}{ll}
 \text{minimize }\frac12\sum_S y_S+\sum_e w_e&
        y_S+w_{e_R}+w_{f_R}\ge1 \quad(R\text{ at }S),\\[3pt]
 \text{maximize }\sum_R z_R&
        x_S:=\sum_{R\text{ at }S} z_R\le\frac12,\qquad
        \sum_{R\ni e}z_R\le1\quad(e\text{ a spoke}).
 \end{array}
\]
For optimal solutions choose $\theta$ uniformly in $(0,1/2)$.
Retain $h_S$ if $y_S\ge1-2\theta$, and take $e$ if
$w_e\ge\theta$. This meets every choice. Indeed if $h_S$ is omitted, then $y_S<1-2\theta$,
so at least one of $w_{e_R},w_{f_R}$ exceeds $\theta$ for
each remaining $R$. An unused edge is retained with
probability at most $y_S$, and a spoke is bought with
probability at most $2w_e$. The expected number
of retained unused edges and purchased spokes is at most
$\sum_S y_S+2\sum_e w_e=2\sum_S x_S$, by duality.
Thus the deterministic net saving at these singles is at least
$|\mathcal V|-2\sum_S x_S$ in edges. This uses the omission
argument of Section~\ref{sec:end} and Lemma~\ref{inact}.

Enable each member independently with probability $p_S=2x_S$,
independently of the cut. At disabled singles pay both demands
on every crossing. The deterministic bound just proved gives
$44\sum_S(1-p_S)$ units in total. Credit $44(1-p_S)$ to $S$.
It suffices that this credit plus $p_S$ times the conditional
mean saving in the cut when enabled, including transfers,
be at least $30$. The credit alone suffices when $p_S=0$.

\paragraph{Degree estimates.}
In the full demand graph induced by the enabled singles, let
$i,i'$ be the degrees at a fixed enabled single $S$, and
$k=i+i'$. By uniqueness of a common contact between regular
singles, $\mathbb E k=2\sum_{T\sim S}x_T$, conditionally on
enabling $S$. We shall give values $K$ such that
\[
                         \mathbb E k\le K+2(1-p_S).
\]
In particular, we can always take $K=12$. Fix a surviving
ordinary choice of $S$, that is, one avoiding the supplement.
Such a choice exists since $x_S>0$.
Every choice at a neighbor uses one of the two spokes of
this fixed choice or one of the four spokes on the two
opposite pages by Lemma~\ref{indep}. The dual capacities on
these six spokes suffice. Here and in the pricing arguments
below a spoke opposite a given spoke means either spoke on
the other page of its book. It may share a base endpoint
with the given spoke. When pairing sources we still require
their inputs to be vertex-disjoint opposite edges of one
target. If there
is just one surviving choice at $S$, it uses $x_S$ capacity
on each of its two spokes. Thus we may take $K=10$,
since $2(6-2x_S)=10+2(1-p_S)$.

\begin{enumerate}
\item At type zero with a full base contact we may take
$K=8$. In the notation of Lemma~\ref{selmark}, a surviving
choice $xyd$ and base contact $xzn$ force source
$xn\mid d,q'$ and target on $yd$ with $d$ a base endpoint
and $y,q'$ its two tips. A second choice must use $xq'$
by the same lemma applied to the fixed source.
Then $yq'$ is a spoke which is a closing, hence in the
supplement. Thus only one choice survives. Also one of
the four opposite spokes, namely $dq'$, already belongs
to the supplement. This gives $2(5-2x_S)$ as required.

\item At type zero with a marked spoke contact,
$K=10$ suffices. Fix the contact $xzd$, necessarily with
$xd$ a spoke. By Lemma~\ref{opposite}, two distinct
surviving choices require $xd$ and the other spoke $xe$
at $x$ in the same book, on opposite pages. Thus the
choices are $xyd,xye$. Now $yzd$ too is a marked spoke
contact, so $yd,ye$ are in the same book on opposite
pages. Write these books as $xa\mid d,e$ and $yb\mid d,e$.
A neighbor choice avoiding $xd,xe,yd,ye$ must use
one of $ae,be$ and one of $ad,bd$, by incompatibility
with both choices. This is impossible. In the same
book the two spokes are inadmissible, and in different
books they are vertex-disjoint, as $a\ne b$. Hence the
four remaining capacities give $\mathbb E k\le8$.

\item At type one the surviving choice is unique, and the
demand without a book has degree $i'\le2$. Write
$S=xyz$ with unused $xy$, choice $xyd$, basic spoke
contact $xze$ and exterior $ze$. Then $xd,xe$ lie in
$P=xb\mid d,e$ by Lemma~\ref{selmark}. Write $Q$ for
the book of $yd$. For neighbors through $yz$ set aside
the possible single containing $ye$. Every other neighbor
choice uses $xd$ or $bd$ by Lemma~\ref{dominate}.
In the former case $x$ must be the choice tip, since the
neighbor misses $x$. Its common vertex with $S$ cannot
be on the unused edge since it has a single edge to $x$.
Writing the common contact as $yzu$, this forces $xu$ a
spoke. Then $yu$ full red gives a contact on unused $xy$,
and $zu$ full red gives a second book contact on $xz$,
since $u=e$ was set aside. Both are impossible.

Thus the choice uses $bd$, on the same page as $xd$.
Its other spoke must be $yd$ or a spoke opposite $yd$
in $Q$ by Lemma~\ref{indep}. With $yd$ the unused edge is
$by$. For an opposite spoke, if $b$ belongs to $Q$ then
$b,d$ are its tips since $bd$ is in $P$. A spoke $bt$
opposite $yd$ gives an edge $dt$ which is a spoke too,
so $dt$ cannot be unused at a single. Otherwise an
opposite spoke meeting $bd$ has to meet it at $d$,
requiring $Q=dh\mid y,t$ and unused edge $bt$.
The two possibilities $by,bt$ cannot coexist. Indeed
$b\ne z$ since $xb$ is a base, and $t\ne z$ since
otherwise $bze$ is a basic contact on unused $bz$.
The second neighbor cannot meet $S$ at $y$ since that
would repeat $by$. At $z$ a contact on $yz$ would require
$yb$ or $yt$ full red. One is single and the other the
closing of an ordinary book, impossible.

\item At type two we may take $K=4$. Write $S=xyz$ with
unused $xy$ and basic contacts $xzd,yzd$ with exterior red
$zd$. The spokes $xd,yd$ lie in distinct books $P,Q$,
since $xy$ is not a closing. Consider neighbors through
$yz$. Their choices must use a spoke on the page opposite
$xd$ in $P$ by Lemma~\ref{dominate}, since $yd$ is a spoke.
Name $pt$ the unique such spoke disjoint from $xd$.

For clarity, write a neighbor as $V=ruv$ with contact
$yzu$, where $r\in\{y,z\}$. Both $x,d$ are outside
$V$ by the two single edges from $x$, the spoke $yd$ and
the exterior edge $zd$. The other spoke opposite $xd$
meets $xd$ at $x$ or $d$. A choice using that spoke would
have this common endpoint as its tip. If the tip is $x$,
then $r$ is the extra vertex of $V$ since $rx$ is single.
Consequently $xu$ is a spoke. For $r=z$ this gives a full
contact $xyu$ on unused $xy$, and for $r=y$ it gives a
further book contact $xzu$ on $xz$, both impossible.

If the tip is $d$, name the endpoints of $pt$ so that
$P=dp\mid x,t$. If $r$ is extra then $du$ is a spoke.
For $r=z$ the triangle $ydu$ would have a full red edge
with two spokes, and for $r=y$ the triangle $zdu$ would
have two loose edges with a spoke. Both are impossible by
Lemmas~\ref{structured} and~\ref{external}. Thus $r$
belongs to the unused edge and $r=y$ since $zd$ is exterior.
The unused edge must therefore be $yt$, with $v=t$.
There is at most one neighbor of this form, say $T$.

In its absence the dual capacity of $pt$ gives expected
degree at most two through $yz$. In its presence, consider
any different enabled neighbor $V$ through $yz$, with a
choice using $pt$. As $p,t$ are outside $S$ by the
spokes $yd,td$ and the exterior edge $zd$, it contains
one of them besides its common vertex with $S$. If this
common vertex is $y$, it cannot contain $t$ since $yt$
is in $T$. Thus it contains $yp$, determining $V$.

Suppose instead the common vertex is $z$. If $p$ is in
$V$, write $V=zpv$, with choice tip $t$. The unused edge
cannot be $zp$, since $zt$ would be a spoke, contrary to
$zd$ exterior and $td$ a spoke. Hence it is $pv$, with
both $pt,vt$ spokes. A contact at $yz$ would make $yp$
or $yv$ full red, giving a full contact on the unused
edge $yt$ of $T$. If $t$ is in $V$, write $V=ztv$.
Its contact through $yz$ makes $yv$ full red since $yt$
is a single edge. The unused edge must be $zt$ or $tv$,
but $ztd$ and $tvy$ are full contacts on these two
edges respectively. This finishes the contradiction.
Hence even with $T$ there are at most two enabled
neighbors through $yz$. Symmetry proves the bound.
\end{enumerate}

\paragraph{Priorities at regular demands.}
Fix the enabled set and the lists of requests. Give
each regular demand an independent uniform priority in $[0,1]$,
independent of the cut and of the priorities used below to
split permissions. At a crossing enabled demand require smaller
priority than every crossing enabled neighbor. Omit the
payment if this test passes and no outstanding book contact
or active request remains. Two enabled regular demands in a common
active contact cannot both omit their payments.

Conditional on crossing and local priority $v$, each
of the $i$ neighbors independently passes the test of
not crossing or having larger priority, with probability
$1-v/2$. Indeed its crossing depends on the fresh bit
at its distinct common-contact tip. Thus the probability
of crossing and passing the test is
\[
                \phi(i)=\frac12\int_0^1(1-v/2)^i\,dv
                       =\frac{1-2^{-i-1}}{i+1}.
\]
Let $m,j$ count requests on both branches and on heads
only. Their tips are distinct from one another and from
the regular neighbor and book tips. Inactivity gives
factors $2^{-m-j}$ and $2^{-m}$, respectively, given
crossing. By Lemma~\ref{selmark} a demand with an exterior
book contact has one book test, giving a further factor
$1/2$ on both branches. Marked book contacts need only
be tested on tails.

With a single marked book contact and $m>0$, the conditional
probability of an unpaid active mark on tails is at most
$(1/2)(2/3)=1/3$ given crossing, the neighboring tests and
the request tests. The mark tip is fresh and even when
active its mark is paid with probability at least $1/3$
under every split. With $m=0$ this bound improves to
$1/4$. Indeed condition on the local priority, success,
crossing and activation of the mark. In an inputless block
the other two block bits remain independent and each has
probability at least $1/2$ of differing from the bit at
the mark. If such a bit is a neighbor test, the other
demand must meet the present one at its endpoint outside
the block. Thus agreement with the mark would require
beating another priority, and disagreement passes
automatically. The conditioning factors over the distinct
independent tips. Hence the probability of a balanced
split is at least $1/4$, giving an unpaid probability
at most $(1/2)(3/4)(2/3)=1/4$ before conditioning on
activation. Two marked book contacts on a demand are
automatically protected since their block contains
an input by Section~\ref{sec:selection}.

Let $a/2,b/2$ be lower bounds on the probabilities that
no book test prevents omission on heads and tails, respectively,
given crossing, success in the priority test and inactivity
of the relevant requests. Multiplying by the respective
weights $72,44$ and adding transfers gives the lower bound
\[
 G_{ab}(i,m,j)=2^{-m}
  \big(36\cdot 2^{-j}a+22b\big)\phi(i)
   +9m+4j .
\]
Use the demand rows
\[
 \begin{array}{c|cc}
   &a&b\\ \hline
 E\quad\text{one exterior book contact}&1&1\\
 N\quad\text{no book contact}&2&2\\
 M_0\quad\text{no exterior book contact}&2&
           3/2\ (m=0),\quad 4/3\ (m>0).
 \end{array}
\]
For all nonnegative integral degrees and request counts
the sum for the two demands is at least $30+\gamma(K-k)$
with the following parameters.
\[
 \begin{array}{c|cccc}
 \text{Type}&\text{rows}&K&\gamma&\text{restriction}\\ \hline
 1&E,N&10&1&i'\le2\\
 2&E,E&4&2&\\
 0\text{ with exterior base}&E,N&8&2&\\
 0\text{ with marked book contact}&M_0,M_0&10&2&\\
 0\text{ without book contact}&N,N&12&2&
 \end{array}
\]
To verify this by hand, minimize $G_{ab}+\gamma i$
separately on each side. For $m\ge2$ increasing $m$ by
one costs $9$ and saves at most $58/8$, since
$\phi(0)=1/2$. For $m+j\ge3$ increasing $j$ by one
costs $4$ and saves at most $18/8$. Thus one need only
consider the nine pairs with $m\le2$ and $m+j\le3$.
For each pair, let $A$ denote the coefficient of $\phi(i)$.
Take the first $i$ with $A(\phi(i)-\phi(i+1))\le\gamma$,
capped at two in the restricted row. This works by convexity
of $\phi$ from its integral formula. Since $A\le116$ and
$\phi(i)-\phi(i+1)<1/((i+1)(i+2))$, this first index is
at most ten. Substitution gives
\[
\begin{array}{c|c|ccc|c}
 &\gamma&m=0&m=1&m=2&
       \text{minimizing }(i,m,j)\\ \hline
 E&1&6371/448&2979/160&1163/48&(6,0,0)\\
 N\ (i\le2)&1&337/12&80/3&683/24&(2,1,1)\\
 E&2&1539/80&515/24&101/4&(4,0,0)\\
 M_0&2&3241/128&955/36&529/18&(5,0,1)\\
 N&2&217/8&2259/80&731/24&(5,0,1)
\end{array}
\]
The two minima sum to at least $30+\gamma K$ in every
case. Applying the degree bounds,
including the deterministic saving upon averaging, gives
\[
 44(1-p_S)+p_S\bigl(30-2\gamma(1-p_S)\bigr)
     =30+(14-2\gamma p_S)(1-p_S)\ge30,
\]
as claimed.
\end{proof}
\section{Interactions between classes}
\label{sec:overlap-condition}

A contact is active when both blue edges cross. We say
an incidence is protected if the contact, whenever active,
is met by a specified purchase. This includes the purchase
of the contact red even if the demand itself is omitted.
A designation names a basic incidence with a single partner.
Permission to omit a payment at a designation requires
protection at its opposite incidence. To take heads or
tails means to take permission on that branch. A heads
designation seeks permission on heads alone. An ordinary
designation (at $P$, $O$ or a short contact of $M$ below)
may seek it on either or both branches.
Requesting protection
on a branch means that the recipient protects every activation
on that branch. A random subset of heads of probability $p$
means heads together with an independent test passing with
probability $p/(1-q)$, so the unconditional probability is $p$.
Use independent tests at distinct contacts. The two ends of
one contact use the same test so that at least one end protects
each activation.

For a split by priorities, order the demand edges of the singles
uniformly at random, independently of the regular priorities,
the cut, enabling and page choices. Give permission to the
earlier demand and require the other to protect the contact.
Use the same order on both branches. In $j$ comparisons at a
fixed demand against $k\le j$ distinct other demands, the
probability of receiving every permission is
$1/(k+1)\ge1/(j+1)\ge2^{-j}$, since the demand must come
first. The same bound holds for receiving none, by taking it
last. In particular, for two comparisons at one demand each
of these probabilities is at least $1/3$. Conditioning on which
contacts are active leaves the bounds unchanged.

For mutual fair splits among the ordinary designations at
$P,O,M$ one may instead order the two ends independently at
each contact, keeping the order on both branches. Here we use
only the individual half probabilities and, at $P$, the
product bound for two contacts.

Here are the classes and the division of the estimates.
The symbols $f,g,h$ for long and short demands are local
to one single, as are $A$ for a basic contact and $J$
for an added base contact. An exterior option is a full
contact on a released base with an exterior red.
\begin{itemize}
\item The strong singles and the fans are treated here,
except for the requests of the two-single-partner fans
$Z$, which are priced with the short requesters $D'$
in Section~\ref{sec:dprices}. At a member of $D'$ there
is one basic contact $A$ off the long demand, having a
single partner, and at most one other full contact $J$
off it. This $J$ uses a released base and is on the same
demand as $A$ or shares the red of $A$. Write $Y$ for
the two-spoke fans retaining a long omission.
\item At ordinary weak singles we use $I$ for a member
protecting every incidence within the budget $86$.
Class $P$ has two individually designated basic contacts
off a protected long demand, with single partners, on
one unchanged list or in two unchanged singleton lists
of a common tip. There are no other full contacts off the
long demand. Use $O$ for the four-contact patterns and
$M$ for the paired patterns with a spoke specified below.
These classes differ from the calligraphic priority classes
$\mathcal B,\mathcal C,\mathcal L,\mathcal P$ of
Section~\ref{sec:priority49}.
\item For basic lengths $m,1,0$ with $m\ge2$, use $f,g,h$
in that order. With $A$ the basic contact on $g$ there
are no full contacts off $f$ beyond $A$ and the additions
described in Section~\ref{sec:epsilon}. Without additions
or with just one, use $D'$ for a single partner of $A$,
unless the third demand has grown at a different tip.
For a spoke partner of $A$ with no additions or one marked
addition, use $K$. For one exterior addition on $g$ or
one on $h$ sharing the red of $A$, use $U$. The case of
two additions on $g$ with $A$ a spoke contact and $h$
empty in full is $U_2$. Other multiple additions are treated
in Section~\ref{sec:overlap-multiple}, and the remaining
growth on $h$ in Section~\ref{sec:overlap-third}.
\item The priority long demands and the weak singles with
at most one nonempty basic demand are priced in
Sections~\ref{sec:priority49} and~\ref{sec:x49}. The
remaining short lists, including lengths $1,1,0$ and
$1,1,1$, are priced in Section~\ref{sec:late}.
\end{itemize}

\paragraph{Transfers used across these classes.}
The proofs here use the following provisions of the other
estimates. Except for a request opposite an ordinary designation,
our basic designations on heads protect on tails. The prices are
upper bounds, so a free opposite protection always suffices.
\begin{enumerate}
\item The mixed calculation of Section~\ref{sec:tickets}
covers every activation of an exterior option on heads for $6.75$,
called the light price. At the demand of a light option
there is no basic spoke contact. An exterior addition on the
same demand as a basic spoke contact, or sharing its red,
can be covered on activation with the spoke contact inactive
for $5$ on heads or $7.5$ on both branches. If the spoke
contact is active, the local rule is responsible for any such
addition. The reciprocal savings needed by the mixed calculation
are verified below.
\item A request from $D',Z$ or the analogous class $G$ of
Section~\ref{sec:late} facing an ordinary $P,O$ or short
$M$ designation protects it on tails. Facing a heads
designation it protects on a random subset of heads of
unconditional probability at least $9/29$, increased to
$9.75/29$ where stipulated for the multiple-addition
classes. At a long
edge of $K,U,Y$ it can ask for protection on both branches
at the respective prices of at most $14/3,8.5,9$.
At the multiple-addition members requiring incoming
requests, $9.75$ suffices.
\item The priority classes $\mathcal B,\mathcal P,
\mathcal L$ can protect their long demands for at most
$7.5$ upon request. The corresponding price at $\mathcal C$
is at most $12$. At the priority adjacencies with
$\mathcal B$ using the red of one of its options we may
instead share heads permission by the priority split.
A dispensable basic incidence of class $X$ in
Section~\ref{sec:x49} is protected on tails and can
be protected also on heads for at most $10.75$.
\item The individual heads designations of
Section~\ref{sec:late} at ordinary or relaxed prices
split with our heads designations by priorities and give
tails to our ordinary designations. The doubled and large
cases there require up to $12$ for head protection. They
exclude opposite contacts having an exterior base or basic
spoke of a different red on another demand, as proved there.
These are precisely the high prices allowed below.
\end{enumerate}
Whenever a price above is for protection on demand, the
choice of whether to impose the request is made before
the bits. A prepayment is a transfer for such a commitment.
It does not require a purchase when the contact is inactive.
Every rule involving a regular neighbor uses
Lemma~\ref{lem:overlap-regular}. In particular any transfer
there need only be counted on enabling. We occasionally
allow more than the regular price, in particular $5$
as a common upper bound also covering the long prepayment
at $K$.

\subsection{Book contacts controlling the long demands}
\begin{lemma}\label{lem:base-opposite-constraint}
Let $W=ruw$ be a basic contact with exterior $uw$ between the
singles $S=ruv$ and $T=rwz$, where $T$ is regular. Suppose $J$
is an exterior base contact at another edge of $S$, with red
different from $uw$. If $J$ has input $i$ in target $P$, every
ordinary choice $R$ at $T$ avoiding the supplement uses a spoke
on the page of $P$ opposite $i$.

In particular, if $S$ has at least four exterior base contacts
on one demand, no other demand can have a basic contact with
an enabled regular single. With three exterior base contacts
on one demand, such a basic contact on another demand must
share one of their reds.
\end{lemma}
\begin{proof}
Fix $R$ as stated. The triangles $W,J,R$ are disjoint. Indeed, the
only possible common edge of $W,J$ would be their exterior red,
and the two spokes of $R$ are neither bases nor exterior nor
single edges. If $P$ is a block, it can omit $i$ at no
cost. Rotate the source and replace $S,T$ by $W,J,R$ at a
gain of three before at most two losses for choice spokes.
A choice spoke at the source can be freed by keeping a
rotated face avoiding it. Thus $P$ is ordinary. Suppose $R$
uses no spoke opposite $i$ in $P$. We choose a basic witness
or reserve $V$ on the other demand of $T$ avoiding $W,J$
and having no partner in the deleted singles.

If that demand is $rz$, the tip $u$ is impossible since $ru$
is single and $uz$ cannot be loose together with $uw$ on $wz$.
A witness at tip $v$ would be a second common contact on $rv$.
It and $W,R$ could replace $S,T$ at a strict gain after dropping
two pages, freely reorienting a block if necessary. Thus every
available witness avoids $W$ and has an outside partner.
Choose one whose loose edge is not the red of $J$, possible
since there are two different witness tips. No other edge can
coincide with an edge of $J$.

If the other demand is $wz$, choose a witness avoiding tip $u$.
The only possible overlap with $J$ is again through a common
red. Such a red must join $v$ to $w$ or $z$, as $r,u,v$ are
outside $wz$ and a witness tip $r$ is impossible. The edge $vw$
cannot be that red, since the base of $J$ would then be $rw$
or $uw$. The edge $vz$ would force the base $uz$, as $rz$
is a single edge. But then tip $u$ is unavailable at $wz$,
so among two available tips we can avoid $v$ too. This gives $V$.

Any spoke of $V$ equals a spoke of $R$ or is on a page opposite
one by Lemma~\ref{opposite}. It therefore cannot equal $i$,
which was excluded from $R$ and was assumed not opposite a
spoke of $R$. Rotate the source of $J$ to $i$. Allow one point
to free $i$ in $P$ and one point per spoke of $R$. These
allowances suffice simultaneously. If $P$ also supplies a spoke
of $R$, it lies on the same page as $i$. If the source supplies
a spoke of $R$, it is still a spoke after rotation and an
avoiding rotated page suffices.

Remove $S,T$ and insert $W,J,R$, avoiding a block edge of $V$
if necessary. As in Lemma~\ref{dominate}, $V$ contributes an
additional point. A witness on a spoke shared with $R$ can be
attached to $R$. Otherwise a single partner permits an attachment,
and a separate spoke witness can devote two of its three points
to freeing its spoke. If the book already has one use, a loss
of at most three points suffices by attaching a page to the
spoke witness. With two previous uses the book may be discarded.
This also works in the rotated source. The score increases by
at least $9-6-3+1=1$, a contradiction.

For the final assertions, the inputs on a fixed demand are
pairwise vertex-disjoint and the reds are distinct by
Lemma~\ref{two-book}. Each spoke of $R$ can have at most one
of these inputs on its opposite page, since any two spokes on
a page intersect. At most one red can equal that of $W$.
\end{proof}

\paragraph{Two paired spokes.}
Consider a single $axy$ with the same unique basic tip $u$
on $ax,ay$, and two or more basic tips on $xy$. The two
short lists cannot grow in full. Any addition there at a
tip different from $u$ gives a transversal with the opposite
basic contact and one of the long basic tips.

\begin{lemma}\label{lem:overlap-two-spoke}
If the two short partners are spokes in distinct ordinary
books, let a basic contact $W$ join $xy$ to a demand of
another single $T$. Then every basic spoke contact or
exterior base contact on another demand of $T$ has the
red of $W$. In particular, two such long demands cannot
have a common basic contact.
\end{lemma}
\begin{proof}
Write $W=xyz$ with $yz$ exterior, $T=xzb$. Both $z,b$
are outside $\{a,x,y,u\}$ since the singles are disjoint
and $xu$ is a spoke. Let $H$ be a basic spoke or exterior
base contact on $zb$ or $xb$ with red different from
$yz$. A contact on $zb$ avoids both short contacts of
$axy$ in edges. One on $xb$ has tip neither $a$ nor
$y$. If the tip is $u$, then $H$ uses the spoke $xu$ and
we take the short contact $ayu$. Otherwise again both
short contacts are disjoint from $H$. Thus in each case
we can use a short spoke outside the book of the spoke
of $H$ or the target of its base. The three contacts
replace two singles for a gain of three before paying
at most two for the necessary adjustments, as in the
exchanges before Lemma~\ref{merged}.
\end{proof}

\begin{lemma}\label{lem:two-regular}
With the same two paired spokes, at most two regular singles
have a basic contact on $xy$.
\end{lemma}
\begin{proof}
Write $\Phi=axy$ and $P,Q$ for the books of $xu,yu$, respectively. Suppose $W=xyz$ has exterior edge $yz$ and meets $S=xzb$ on $xz$.
The other orientation is symmetric. The vertices $y,a,u$ are
outside $S$ since $x$ is common to the two singles and $xu$ is a
spoke. Write $R$ for an ordinary choice on the unused edge of $S$.
Its tip is not $y$ since the unused edge contains $x$ or $z$ and
the edges $xy,zy$ are unavailable as spokes.

We claim $R$ must use a spoke opposite $yu$ in $Q$, and either
$xu$ or a spoke opposite $xu$ in $P$. Apply the proof of
Lemma~\ref{dominate} to each of $A=ayu,axu$ in turn. Here are
the details. The spoke $yu$ cannot occur in $R$ since $y,u$ lie
outside $S$. In the second case assume $R$ does not already
use $xu$. Then $W,A,R$ are disjoint. If the asserted opposite
spoke is absent, at most three page losses suffice to free their
spokes.

We can use a further basic witness or reserve on the other
demand of $S$. On $zb$ avoid tip $y$, which suffices since $z,b$
are outside $axy$ and $A$. On $xb$ tip $y$ is impossible,
since $xy$ is a single edge and a loose $yb$ would be a second
loose edge on $yzb$. Tip $a$ would give a second common contact
on $xa$, disjoint from $W$. These two contacts and $R$ would
replace $S,axy$ for a strict gain after at most two page losses.
Choose a witness on $xb$ avoiding tip $u$. These choices are
available since a regular single has witnesses of two different
tips on each demand. In both cases the new witness avoids $W,A$
and its partner lies outside the removed singles. A block used
by its reserve is free to avoid the mark. As in
Lemma~\ref{dominate}, the witness gains a further point. If it
shares a spoke with $R$, attach it to $R$. Otherwise the usual
book accounting allows one point per spoke of $A,R$ and two for
any separate witness spoke, and a single partner permits an
attachment. This gains at least $9-6-3+1=1$, proving the claim.

A pair of spokes meeting at the choice tip determines
the unused edge of the regular single and thus determines
the single. We count the possibilities directly.
\begin{itemize}
\item Suppose $P=up\mid x,r$ and $Q=uq\mid y,s$.
The books meet only at $u$, since every other vertex is
joined to $u$ in its support. Thus the possible unused
edges are $xs,rs,ry$. If all three occur at different
neighbors, the one on $rs$ contains $x$ or $y$ and repeats
$xs$ or $ry$, impossible.
\item Suppose $P=xp\mid u,r$ and $Q=yq\mid u,s$.
Each book misses the other single endpoint, since an
intersection there would repeat a single edge or a spoke
to $u$. A neighbor meeting at $x$ must use $qs$ in $Q$
since $y$ is outside it and cannot be the choice tip.
It cannot use $xu$ as well since the tip would then have
to be $u$. Symmetry gives just the three possible pairs
$(xr,qs),(pr,qs),(pr,ys)$. To have all three forces
$r\in\{q,s\}$ and $s\in\{p,r\}$. For $r\ne s$ this
would give $pr=qs$ in different books. For $r=s$ the
unused edges are $xq,pq,py$, excluding three neighbors
as before.
\item Finally, up to symmetry $P=xp\mid u,r$ and
$Q=uq\mid y,s$. For a neighbor meeting at $x$, use of
$us$ forces tip $u$ and thus use of $xu$. For one meeting
at $y$, neither $yu$ nor $us$ can be used since an
opposite spoke of $P$ cannot have tip $u$. Thus apart from
$(xu,us)$ the possible pairs are $(xr,qs),(pr,qs)$.
The intersection of the books is contained in $\{u,r\}$
by their support edges to $u$, so the last two pairs
require $r=q$ or $r=s$. In the first case $(xr,qs)$ gives
the same unused edge $xs$ as $(xu,us)$. In the second
case the two pairs give $xq,pq$. A single on $pq$ cannot
contain $y$ since $yq$ is a spoke. If it contains $x$
it repeats $xq$.
\end{itemize}
\end{proof}

\paragraph{A single short spoke.}
Use $S=xyz$ with basic lengths $m,1,0$ on $yz,xz,xy$,
where $m\ge2$ and $A=xzd$ has a spoke partner. Put
$f=yz$. A long obligation is a basic contact on $f$ with
the red of $A$ or any exterior book contact on $f$.
There is at most one obligation. Indeed every exterior
base on $f$ shares the red of $A$ by Lemma~\ref{two-book}.
A basic spoke contact $yze$ of different red has tip
$e\ne d$ and uses the opposite page of the same book.
Otherwise it and $A$ replace $S$ at gain three before
dropping at most two pages. If $ye$ is a spoke then
with $zd$ a spoke the two tips are $y,z$, making $ze$
a spoke as well. With $xd$ a spoke the two tips would be
$x,y$, so $xe$ is a spoke and $xze$ a second basic contact.
Thus $ze$ is the spoke. Now $xd$ cannot be the first
spoke since the exterior $zd$ would be a pair of the
ordinary book. Hence $zd,ze$ are on opposite pages
of $P=zp\mid d,e$ with $xd$ exterior. In this orientation
the red of $A$ misses $f$, proving uniqueness.

\begin{lemma}\label{lem:overlap-cap}
For the regular neighbors in non-obligation basic contacts on $f$,
the sum of their enabling probabilities is at most six,
and at most four in the presence of an obligation.
\end{lemma}
\begin{proof}
Let $W=rcu$ be such a contact where $\{r,c\}=\{y,z\}$,
and let $T=ruv$ be its regular partner. The vertex $d$ lies
outside $T$. Indeed $r=z$ excludes $d$ by $zd$ a spoke or
exterior. For $r=y$ and $xd$ exterior, a single edge $yd$
would give a basic contact at $xy$. For $r=y$ and $zd$ exterior,
$u=d$ would make $W$ an obligation and $v=d$ would make
$zud$ have two loose edges on a single edge.

Write $P$ for the book of the spoke of $A$. Every ordinary
choice $R$ at $T$ uses that spoke or one of the two spokes on
its opposite page. Indeed the proof of Lemma~\ref{dominate}
applies also to the present $S$. To spell this out, if none of
these spokes is used then $W,A,R$ are disjoint and their spokes
are freed with at most three page losses. Use a witness on the
other demand of $T$. At $rv$ the tips $c,x$ are impossible.
The former requires $vc$ loose alongside $uc$. The latter
would make $vx$ loose and $rxv$ a second common witness, so
$W,rxv,R$ already replace $S,T$ at a strict gain after at most
two page losses, with a free block reorientation if needed.
Avoid tip $d$ at $rv$. At $uv$ avoid tip $c$.
These options exist by regularity. The witness avoids $W,A$
and has an outside partner, since $u,v$ are outside $S,A$
and an occurrence of $S$ through $r$ has been excluded.
A spoke witness sharing a spoke of $R$ can be attached to it.
Otherwise the usual two-point allowance at a witness spoke or
the attachment to a single gives an extra point as in
Lemma~\ref{dominate}. The gain $9-6-3+1$ is impossible.

By duality each of the three indicated spokes accounts
for at most two in the sum of enabling probabilities.
If the spoke of $A$ is $xd$, no choice here can use it
since $x,d$ lie outside $T$. Thus only the two opposite
spokes can contribute, giving the bound of four.

Suppose then that $zd$ is the spoke and an obligation
is present. We have $P=zp\mid d,e$ with $ye$ exterior,
as shown before the lemma. A choice using $pe$ cannot
occur. Indeed the common vertex $r$ cannot be $z$ as
$zp,ze$ belong to $P$. Thus $r=y$, and $u\notin\{p,e\}$
since $zu$ is exterior. The unused edge uses $p$ or $e$.
It cannot be $ue$, since $uze$ would be a basic contact
there. Nor can it be $up$, since pairing $pe$ in that
choice requires the spoke $ue$, impossible with the
spoke $ze$ and exterior $zu$. Thus the unused edge is
$yp$ or $ye$. In either case the other of $yp,ye$ must
be a spoke. This is impossible by $ye$ exterior. Hence
only $zd,ze$ contribute.
\end{proof}
\subsection{Basic contacts opposite dispensable incidences}
\begin{lemma}\label{lem:overlap-guard}
Let $S=ruv$ and $T=rwz$ have basic contact $W=ruw$
with $uw$ exterior. Suppose $W$ is dispensable at $T$.
If $S$ has any basic spoke contact on $rv$ or $uv$, it
has one on these demands whose red is $uw$.
\end{lemma}
\begin{proof}
Let $H=rzp$, $I=wzq$ be the base contacts of the
certifying transversal, with inputs opposite in target
$P$. Suppose no basic spoke contact off $ru$ has red $uw$.
The first claim in the proof of Lemma~\ref{guard} gives
$V(P)\cap V(S)=\varnothing$. To check the hypothesis of
that argument use $(r,u,v,w,z)$ for $(u,v,x,w,y)$ in
that proof. The sole use of regularity in the claim
excludes tip $v$ in a source based through $w$. This
exclusion follows immediately here because then $vw$ would
be a spoke and $uvw$ a basic spoke contact with red $uw$.
The exclusions for a source based through $r$ use single
edges, and those through $z$ use only the two singles,
the three contacts and the two opposite inputs.

Now take any short basic spoke contact $A$ as in the
hypothesis. It and $W$ are disjoint. At most one of
$H,I$ can have the red of $A$, so choose the other one,
say $H$. Then $W,A,H$ are edge-disjoint, since the
only possible overlap between a spoke and base contact
of different singles would be their red edge.
The spoke of $A$ is not in $P$, which misses $S$.
Thus these three contacts can replace $S,T$ at gain three
before paying at most two points for the base rotation and
the spoke. A mark on $H$ is outside the target of its
source. This is impossible.
\end{proof}

In particular a dispensable opposite incidence is impossible
at a long basic contact of a two-spoke fan of $Y$ or of $M$.
At $K$ the contact is an obligation. At $U$ or $U_2$ it
would have to share the short red. If all additions are marked
the long rules protect such a contact unconditionally.
If an addition is exterior, the next argument applies.

\begin{lemma}\label{lem:overlap-base-guard}
In the notation above suppose again that $W$ is
dispensable at $T$. There is no exterior base contact
$J$ at $S$ off $ru$ edge-disjoint from $W,H,I$.
In particular all of the following are impossible.
\begin{enumerate}
\item The demand $uv$ has an exterior base contact avoiding
tips $w,z$.
\item One of $rv,uv$ has at least two exterior base contacts,
and $rv$ has no basic contact when the chosen demand is $uv$.
\item The two demands $ru$ and one other demand have
exterior base contacts of a common red, and the base contact
on that other demand is paired with a further base contact.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion compare the target of $J$ with $P$.
If different choose one of $H,I$ whose mark, if any,
lies outside that target. If equal choose one whose input
can be avoided together with that of $J$ on a single page
or face. This works because the three inputs are distinct
and $H,I$ use opposite inputs. In both cases the two-source
exchange before Lemma~\ref{merged} gives a strict gain.

An exterior base contact on $uv$ with tip outside $T$
is disjoint from $W,H,I$. At $rv$ the tips $w,z$ are
automatically impossible and we need only avoid tip $p$.
If $rv$ has no basic contact, tip $z$ on $uv$ is
impossible since $uz$ cannot be exterior on $uwz$,
and $vz$ exterior would give a basic contact at $rv$.
This proves the first two cases.

For the third case write $J$ for the base contact off
$ru$. Its tip $d$ is outside $T$, since its edges to
both $r,u$ are exterior or released bases. Only the
case $J=rvd$ with red $rd$ remains. To intersect $H$ we
would need $H=rzd$ with base $zd$, and $J$ avoids $I$.
The input of $J$ cannot conflict with that of $I$, since
it would meet that of $H$, impossible for sources with
bases $vd,zd$ having the common endpoint $d$.
Any mark at $I$ in the target of $J$ is not opposite
the input of $J$, since that opposite edge is an input
by the assumed pairing. Hence the exchange with $W,J,I$
succeeds even in this case, which proves the assertion.
\end{proof}

For $U$ or $U_2$ with an exterior addition and the short red
equal to $uw$, the basic short contact lies on $uv$ with
tip $w$. The exterior addition also lies on $uv$, at
another tip. Its tip cannot be $z$ by the empty basic list
on $rv$. Thus the first case of Lemma~\ref{lem:overlap-base-guard}
excludes a dispensable opposite incidence here.

For the classes with multiple additions on $g$ in
Section~\ref{sec:overlap-multiple}, let $x,y$ count the
exterior base additions on $f,g$, respectively. The second case of
Lemma~\ref{lem:overlap-base-guard} excludes a dispensable
opposite at $f$ whenever $y\ge2$. The third case gives
the same conclusion on $g$ when $x\ge1$.
Elsewhere in those classes a dispensable opposite incidence
may be treated as a priority contact costing at most $10.75$ for
heads protection, within the allowance of $12$ available
at each such incidence. The other ordinary designations
at $O,P,M$ facing dispensable incidences take tails only,
using the stipulated protection in the transversal class.

\section{Strong singles, fans and ordinary weak designations}
A nonclosed strong single with no ordinary choice gives $44$
by omitting its unused edge in the deterministic cover.
A closed strong single gives $36$ by releasing its special
base on heads. At either class protect both demands on
every crossing, and use Lemma~\ref{lem:overlap-regular} at
the remaining strong singles.

At fans with repeated paired red buy this red upon activation
of at least one of its uses and protect the long edges
on crossing. For two fans the common payment has mean cost
at most $116(15/32)$, by conditioning on agreement of the
red endpoints and testing at most four other bits. For
three or more fans $58$ suffices for the entire class.
Thus the per-fan mean cost is at most
$58+116(15/64)<86$. The same calculation can include a
paired red shared with another short-request class, as
specified in Section~\ref{sec:late}.

At fans with a unique paired red and a special base use
the special release on heads for $36$ units. With paired
spokes in the same book use the reconfiguration of
Section~\ref{sec:fans}, again obtaining at least $36$
on heads. With one paired partner a spoke and the other
a single use the latent deterministic omission of that
section, worth $44$. For two single partners use the same
latent rule if one opposite incidence is dispensable or
is on the long demand of a two-spoke fan with its spokes
in distinct books. In all of these cases retain the
protected long edge and the paired-red payment when
needed, subject to the special or reconfiguration rule
when applicable. The basic partners required for a latent
omission are retained in the deterministic plan as in
Section~\ref{sec:end}. Any further authorized latent
omissions at fans with two single partners are counted
once only. Call the remaining two-single-partner fans $Z$.
Buying the long edge at $Z$ for $58$ leaves $28$ for
its two short requests in Section~\ref{sec:dprices}.

\paragraph{The long payment at $Y$.}\label{guide:Y}
These are the remaining two-spoke fans with distinct
books. The short paired-red payment costs $43.5$ and
the long demand costs $22$ on tails. On heads use regular
requests at total price at most $2(5)$ by
Lemma~\ref{lem:two-regular}. For $j$ fixed incoming
requests let $Y$ cover the long demand on activation of
at least one, with transfers of $9$ apiece. The
distinct tips give a net price of
$36(1-2^{-j})-9j\le9$, so the total is at most $84.5$. No long book contact occurs, by
Lemmas~\ref{fanbound} and~\ref{two-book}.
No conflict with a long demand of $Y,U,U_2$ or the
calligraphic priority classes is possible by
Lemma~\ref{fanbound}. A contact with a long demand at
$K$ must be an obligation there, and one with a long
demand of $M$ is impossible, by
Lemma~\ref{lem:overlap-two-spoke}. The same exclusion
forces any facing multiple-addition class to have no
off-demand exterior addition of different red. Thus
the higher transfer allowed in those cases applies.
The ordinary designations below take tails here.

\paragraph{Weak patterns.}\label{guide:cases}
List the basic lengths of a weak single in nonincreasing order.
If two are at least two, weakness leaves only $2,2,0$.
The proof of Lemma~\ref{grow} for two lists of length at least
two shows that the empty list stays empty in full, also in the
two exceptions to ordinary strength.

Suppose all three lists are nonempty and the longest has
length $m\ge2$. The lengths are $m,1,1$. If the singleton
tips differ, the absence of a basic transversal forces the
long list to consist of precisely these two tips. In this case
no list grows in full. An addition on the long list would
complete a transversal with the two old singleton contacts.
An addition on a singleton list cannot use the other singleton
tip, since a tip cannot occur on all three lists. Thus it too
would complete a transversal, using the old tip of its own
list on the long edge and the unchanged opposite singleton
contact. Each such transversal has at most one base. If the
singleton tips agree, $m=2$ since fans are separate. Their
common tip is absent from the long list. An addition on either
short list would again complete a forbidden transversal, using
the other short contact and a long tip different from the new
one. These arguments also exclude additions by marks.

For lengths $2,2,0$ with unchanged lists having a common
tip, the two list payments cost at most $116(3/4)$.
When both demands cross and only their shared tip activates,
substitute the common red. The probability is at least
$1/32$ by testing two crossing edges and at most three tips.
Thus this case belongs to $I$. If one list grows in full
the basic pairs are identical and the other list is
unchanged with two single partners, by weakness and
Lemma~\ref{two-book}. This belongs to $P$. With disjoint
unchanged pairs use $O$ below. The other three-list
patterns with a list of length two are the distinct
singleton pattern in $O$, or two singleton lists of
common basic tip. The latter lists cannot grow, and
the member belongs to $P$ or $M$.

In the remaining estimates a contact with a regular
demand obtains permission in both branches for $9$ or
on heads for $5$. Against an unconditionally protected
contact take full permission for free.

\paragraph{Two designated basic contacts at $P$.}
Buy the two-contact list on activation, or the common
red of two short lists on activation of either. The cost
is $43.5$ before cancellations, and the long demand costs
$58$. Give permission as follows. Opposite another $P$
designation use a fair split. Against a regular contact
take full permission at its price. Against a request or
any other designation, or at a demand protecting only
on tails, take tails permission. In the request case have
the requester pay on tails. All other contacts are protected
at the opposite end.

On sole activation cancel the short payment if the contact
has permission, and on joint activation cancel if both have
permission. Each specified sole or joint event has probability
$1/8$, worth $14.5$. Let $p_1,p_2$ be the permission
probabilities, each $1,1/2$ or $q$. Their joint probability
$p_{12}$ is at least $p_1p_2$, improved to $q$ for two
tails permissions. With $l$ paid full permissions the gain
is at least
\[
             14.5(p_1+p_2+p_{12})-9l\ge15.5 .
\]
For instance a tails and a mutual permission give $15.5$,
and a tails and a paid full permission give $16.5$.
The other pairs follow by substitution. The net price
of the short pair is thus at most $28$.

\paragraph{Four-contact patterns at $O$.}
For two disjoint unchanged pairs take each list on activation.
For the pattern on $xz,yz,xy$ with lists
$\{u,v\},\{u\},\{v\}$ take the two common exterior reds
on activation. Either reference costs $87$. Designate one
basic contact with a single partner. In the first pattern,
if all contacts used spokes, every pair across the lists
would have to use one common book by the two-contact exchange.
That book cannot contain four outside tips and a vertex of
the single. In the second, if all contacts used spokes,
$xzu$ and $xyv$ would force $xu,yv$ to be spokes of one
book, with $x,y$ its tips. Then $xv$ would be a spoke
instead of exterior.

Against $P$ take heads permission, against a request take
tails and require the requester to pay on tails. Against
another $O$ or an $M$ designation split permission equally.
Against any remaining heads designation or long payment
possibly omitted on heads, and against dispensable incidences
in a transversal class, take tails. Against regulars use both
branches for $9$. The designated contact is active while
the other contact covered by the same payment is inactive
with probability $1/8$. On this event permission saves
the payment. The resulting mean gain is at least
$\min\{5.5,7.25,14.5-9\}>1$, as required.

\paragraph{Paired short lists at $M$.}
These are singles with two equal basic singleton tips,
a third basic list of length two, and at least one short
spoke partner. The long demand has no exterior base by
Lemma~\ref{two-book}. Buy the common red on activation of
either short contact. Take the long demand on activation
on heads and whenever crossing on tails. The reference
price is $43.5+27+22=92.5$.
With two spoke partners designate both long contacts,
which have single partners by the proof of
Lemma~\ref{fanbound}. With one spoke partner designate
the short contact having a single partner, and one long
contact having a single partner. To verify the latter
exists, write the single as $axy$, with red $au$, spoke
$xu$ and single edge $yu$. A long spoke contact $xyv$
has $v\ne u$, and its spoke must lie on the opposite
page of the book of $xu$. A spoke $yv$ would force
$x,y$ to be tips and $xv$ a spoke too. Thus the spoke
is $xv$, determining $v$ uniquely.

On sole activation use the same permission rule as at
$O$ for the short designation. For each long designation
use heads only. Against $P$ take heads, against a request
require its requester to pay on the stated random subset
of heads, against another heads designation or $O,M$
split by priorities, and against a regular neighbor pay
$5$. An $O$ or short $M$ designation on the opposite
side may take tails as well. Against $K$ use heads
permission when its page rule guarantees protection, with
conditional probability at least $1/2$ even given the
bits. Against $U$ or $U_2$ split by priorities. Against
the two-spoke fans of $Y$ a long designation cannot occur
by Lemma~\ref{lem:overlap-two-spoke}, since the red of
the short spoke at $M$ misses its long demand.

For a possible contact at a calligraphic priority member
write that member as $S=ruv$ and the member of $M$ as
$T=rwz$, with $W=ruw$ of red $uw$. The short paired red
at $T$ has form $zt$. Here $t$ cannot be $u$ by $uw$
exterior. If $t=v$, the edge $rv$ would be single and
$wv$ a spoke, giving a basic contact on $uv$ at $S$,
impossible. Consider a base option of $S$ off $ru$.
At $rv$ both tips $w,z$ are impossible, and so is $t$,
since $rt$ is a spoke or single edge. At $uv$ discard
tip $w$. Tip $z$ gives two loose edges on $uwz$ or a
full contact on $rv$ (a basic one for exterior options),
impossible here by the stated priority lists.
Thus every retained option avoids $W$ and the short spoke
contact at $T$. The input equality exclusion in the proof
of Lemma~\ref{merged} applies because its three cases use only
absence of basic spokes at $S$. The retained inputs must
all be on one opposite page, so at most one is available.
For $\mathcal P$ neither option has tip $w$ by the
released base through $r$, and for $\mathcal C,
\mathcal L$ at least two remain. This leaves only
$\mathcal B$ with an option of red $uw$. Use the
fair split allowed at such an option. Here only the
sharing of the red at $\mathcal B$ is needed.

The short designation saves at least $5.5$ and a long
one at least $\min\{4.5,9-5\}=4$. The two designations
therefore cover $6.5$.

\section{The long payment at a single short spoke}
\paragraph{The class $K$.}\label{guide:K}
Include the members of basic lengths $m,1,0$ with
$m\ge2$ and short spoke contact $A=xzd$ in the notation
of Lemma~\ref{lem:overlap-cap}, whose two shorter lists
are unchanged or have one marked base addition $J$ on
$xz$. In the latter case the long basic partners are
all singles by Lemma~\ref{giant}.

Call a member of $K$ with no addition off $f$ an
\emph{original} member of $K$.

Initially allow one short payment on activation of $A$
and pay the long demand $f$ on every crossing. This costs
$29+58=87$. A marked addition is protected automatically
on heads. On tails buy $xz$ when $A$ is active.
The only extra expense is on activation of $J$ without
$A$, of probability $1/8$, and then only if its mark
is unpaid, of probability at most $2/3$ under any split.
Thus the extra charge is at most $11/3$.
An incoming request can therefore keep the long demand
protected for one unit, or $14/3$ with an addition.
Set aside members receiving such requests.

On the other members make a bipartite graph with one
edge per short contact joining its red to its spoke.
Take a maximum matching and a minimum vertex cover of
the same size by K\H{o}nig's theorem. Here is the argument.
From all unmatched left vertices follow unmatched edges
from left to right and matched edges from right to left.
No unmatched right vertex is reached, since reversing the
matching along a shortest such path would enlarge it.
The unreached left and reached right vertices cover every
edge. Indeed from a reached left vertex every unmatched
edge leads to a reached right vertex, and its matching
edge, if present, was used to reach it. Each matched pair
is reached together or missed together. Hence the cover
consists of one endpoint per matched edge, and is minimum.

Assign each contact to one covering endpoint, grouping
contacts assigned to the same endpoint. Each group has
exactly one matched member. In a group of size $l\ge2$
buy the common red or spoke on activation of any member.
The bits at the ends of the common edge must agree for a
red and differ for a spoke. Given this event of probability
$1/2$, the $l$ distinct third vertices give independent
fair activation tests. The price is therefore $58(1-2^{-l})$.
Per member this is at most $58(1-2^{-2})/2$, since
$(1-2^{-l})/l$ is the mean of $2^{-1},\dots,2^{-l}$.
This saves at least $29/4$ per member on average. A marked
addition here costs at most $11/2$, even if paid on
every activation with unpaid mark irrespective of $A$.
Indeed the two remaining block bits are fresh given
that activation, so the balanced split probability is
$1/4$ and the unpaid probability at most $1/2$.
Thus the discount covers $1+11/2$ and the long demands
of these larger groups remain protected.

Only matched members in singleton groups can omit long
payments. At this point one may still require protection
of any such member for the original transfer of one
or $14/3$. Do this for all priority prepayments using
the matching. All remaining members have distinct short
spokes and distinct short reds. On tails keep the initial
payment. On heads buy the red of $A$ on activation.

Join two remaining members when a basic contact between their
long demands is an obligation at neither. This contact and
the two short spoke contacts are edge-disjoint and give a
gain of three before dropping at most two pages. Thus the
short spokes are on opposite pages of a common book. Select
a uniform page at each book independently of the enabling
and bits. Only a member whose short spoke lies on this page
may omit a long payment on heads. In particular at a long designation
of $M$ facing this member permission is available on at least
half of heads. Always require coverage of active obligations.

An adjacency to $Y$ is an obligation here by
Lemma~\ref{lem:overlap-two-spoke}. For the opposite long
demands of $U,U_2$ and the priority classes any required
prepayment of a non-obligation is made before page selection.
The same convention applies to the multiple-addition
members. Ordinary designations depending on protection
here may use tails.

At a selected member require all enabled regular neighbors
on non-obligation basic contacts on $f$ to protect them on
heads. As the page choices are independent of vertex bits,
these requests are allowed in Lemma~\ref{lem:overlap-regular}.
Omit the long demand on heads unless an obligation is active
and uncovered. By Lemma~\ref{lem:overlap-cap} and the heads
price $4$ of Lemma~\ref{lem:overlap-regular}, with no obligation
the saving net of transfers is at least
\[
                       18-6(4)/2=6.
\]
With an obligation it is at least $9-4(4)/2=1$. If
the obligation shares the red of $A$, it is covered by
that purchase on joint activation, with conditional
probability $1/2$ given the obligation active by the fresh
bit at $x$. The bound then improves to
$13.5-4(4)/2=5.5$. Only the no-obligation and the
shared-red bounds are needed when there is a marked
addition, and both exceed $14/3$.

\paragraph{Exterior additions at short spokes.}
At $U,U_2$, all long basic partners are singles by
Lemma~\ref{giant}. The exchange restrictions for the
class $\mathcal U'$ of Lemma~\ref{merged} apply whenever
there is at least one exterior addition off $f$. We use
the same orientation of the long demand as in that lemma.
\paragraph{Two additions at a short spoke.}
At $U_2$ one has $m=2$, both $J$'s are on $g$, and $h$
is empty. By Lemma~\ref{two-book} a base contact on $f$
would have to share the red class of the spoke contact $A$,
hence its exterior red. Neither $J$ on $g$ has this red,
since its tip differs from that of $A$. Thus the source on
$f$ would have to be paired with both distinct sources on
$g$, which is impossible.
Use the mixed price for each exterior $J$ when active
on heads with $A$ inactive, at cost $5$ per incidence.
In particular the total extra expense is at most $10$.

On tails buy $f$ whenever crossing, and $g$ upon activation of
one of its three contacts, costing $22+77/4$. On heads protect
$g$ on activation of $A$, costing $18$ before the stated prices.
Designate both basic contacts on $f$, taking $f$ only on activation
of an unpermitted contact. Assign permissions by the following rules.
\begin{itemize}
\item Opposite a regular demand require heads protection, and
opposite $K$ preclude long omissions there, at cost at most
$5$ each. In each case take full heads permission.
\item Opposite a request let its requester pay on a random
subset of heads of unconditional probability at least $9/29$,
so at least half the time on heads.
\item Opposite an individual heads designation split heads
permission by priorities. Opposite $P,O$ or a short designation
of $M$ take heads, giving tails. Opposite an always protected demand take
heads.
\end{itemize}
A long demand at a two-spoke fan of $Y$ is excluded by
Lemma~\ref{fanbound}. Opposite $U$ use a priority split
unless the adjacency is protected unconditionally. Opposite
$\mathcal B,\mathcal C,\mathcal L,\mathcal P$ we may do
the same at a shared contact of $\mathcal B$. These are
all the possible cases by Lemma~\ref{merged} and
Section~\ref{sec:PL}, except when $U_2$ issues the
adjacency and both additions are marked, in which case
we require protection at $U_2$ below. In particular a
nonexceptional adjacency to $\mathcal B$ would require
a unique addition at $U_2$.

On heads pay for $f$ only when a contact is active and lacks
permission. The two tip tests are independent given crossing.
Conditional on the active contacts the permission probabilities
are bounded as for independent fair tests from below. If $k$ contacts have paid full permission,
then the saving against $36$ for $f$ on heads, net of permission
expenses, is at least
\[
     36(3/4)^{2-k}-5k \ge 81/4.
\]
For $k=0,1,2$ these values are $20.25,22,26$.
Thus the total cost is at most
$22+77/4+18+10+36-81/4=85$ as required.
The argument protects every book contact at the single itself.

With both $J$'s marked we may require $U_2$ to protect a
specified basic $W$ sharing the red of $A$ on all activations,
even without permission on heads. Indeed pay $A$ by its red.
Given activation of $W$, the chance of activation of $A$ is
$1/2$, by the fresh off-$f$ vertex of $S$. This bit does not
affect the other basic activation on $f$, so this gives the same
bound as a fair permission. There is at most one such $W$.

\subsection{One exterior addition at a short spoke}
At a member of $U$, its sole $J$ is exterior. Write
$P$ for the book of the spoke in $A$ and $Q$ for the target
of the source of $J$. All members of $U$ and $U_2$,
together with the analogous marked members of $K$, may be treated as
members of $\mathcal U'$ in Lemma~\ref{merged}. Its statement
and proof use no upper bound on equal-red class size.

At $S\in U$ call a contact on $f$ shared if its red is the
red of $A$ or of $J$. Each such red determines at most one
contact. If $J$ is on $h$, its red coincides with that of
$A$ and misses $f$. An exterior base on $f$ must have the red
of $A$ and must be paired with the source of $J$, by
Lemma~\ref{two-book}. In particular it is on a different
source from $J$.

\begin{lemma}\label{lem:unshared-long}
Consider an unshared basic contact $W$ between $f$ at $S\in U$
and a long demand at $T$ of type $K$, $M$, $U$ or $U_2$.
In type $K$ consider only contacts which are not obligations
at $T$, and in type $U_2$ exclude adjacencies issued by $T$
with both additions marked. Then one of the following holds.
\begin{enumerate}
\item $T$ is an original $K$ with short red equal to the red
of $J$.
\item The short red at $T$ is the red of $A$. Both short reds
meet the corresponding long demands at the common vertex.
There is at most one such $T$ in all these classes together.
Its short spoke is on the opposite page to the input of $J$
in $Q$.
\end{enumerate}
In particular an unshared $W$ never occurs with $T$ of type
$M$. The second possibility is absent if $S$ has an exterior
base contact on $f$.
\end{lemma}
\begin{proof}
Use $S=ruv$, $f=ru$, $T=rwz$, $W=ruw$ with exterior $uw$.
Choose the basic short contact $A_T$ with a spoke at $T$,
using either such contact in type $M$ if there are two.
Its red is different from $uw$ in type $K$ by assumption,
and in type $M$ because it misses the long demand.
At $U,U_2$, if $T$ issues this adjacency and all its
additional contacts are marked, $T$ already protects the
contact unconditionally as stipulated above, so omit these
adjacencies from the lemma. Otherwise Lemma~\ref{merged}
implies that the red of $A_T$ cannot be $uw$, since
the red of $A$ differs from $uw$ and the sole $J$ at $S$
also has a different red.

Suppose first that the red of $A_T$ differs from that of $A$.
By the exchange with $W,A,A_T$ before Lemma~\ref{merged},
$A_T$ uses a spoke of $P$. Yet $Q\ne P$ by the observation
before the same lemma. Thus $W,J,A_T$ cannot be disjoint.
The red of $A_T$ is therefore the red of $J$. For
$T\in\mathcal U'$ this was excluded by Lemma~\ref{merged},
which requires equal reds of $A,A_T$ on nonexceptional edges.
For $M$ the red at $T$ runs from $z$ to its paired tip.
For $J$ to have this red its tip must be $z$. The red
cannot be $rz$ since $rz$ is single, or $uz$ since
$uw$ is exterior and $wz$ is single. This forces
$J=uvz$ with red $vz$ and base $uz$. The paired contacts at $T$
use $rv$ (single) and $wv$ (spoke), giving a basic
contact $uvw$ on $uv$ with red $uw$. This contradicts
the definition of $S$, since its only off-$f$ basic contact
has a different red. This leaves just the first alternative.

Now let the common red be $ab$. Write $S=axy$, $g=ax$,
$A=axb$ with $xb$ a spoke. In the same orientation
$T=azw$, $A_T=azb$ with $zb$ a spoke. Then $f=ay$ and
$f_T=aw$ since $S,T$ meet only at $a$. In the reverse
orientation $T=bzw$, $A_T=bza$ with $za$ a spoke.
Then $y=w$, since $ab$ is exterior and $xb,za$ are spokes.
As the red of $W$ is neither $ab$ nor a spoke,
it is $xz$, with $f=xy$ and $f_T=zy$.
In the first case $J$ cannot use $h=xy$ since $ab$ misses it.
In the second case $J$ cannot use $h=ay$ since it would need
the base $by$ which is single. Hence $J$ is on $g$ and its
red differs from $ab$. Applying the exchange with $W,J,A_T$
shows that the target $Q$ contains the spoke of $A_T$, either as the
input or on its opposite page. This rules out the reverse
orientation since $Q$ misses $g$, as observed before
Lemma~\ref{merged}. It also rules out an exterior base
on $f$ since such a base has endpoint $b$ and would have
the same target $Q$, missing $b$.

Write $J=axt$. In the first orientation the input cannot
contain $z$. If it did, the base would have to be $xt$,
since $az$ is single. Then $zt$ is a spoke and $at$
exterior, giving a second basic contact on $az$, impossible.
Thus $zb$ lies on the page opposite the input and $z$ is
not an input endpoint. At most one such $z$ exists. Indeed
if $b$ is a base endpoint of $Q$ then $z$ is the opposite
tip, and if $b$ is that opposite tip then $z$ is the unique
base endpoint off the input. The edge $az$ determines $T$.
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:unshared-regular}
At a member of $U$ the number of regular neighbors in
unshared basic contacts on $f$ that can be enabled is at
most three if the red of $A$ misses $f$, and at most two
otherwise. It is at most one when an exterior base occurs
on $f$ or when the second alternative of
Lemma~\ref{lem:unshared-long} occurs.
\end{lemma}
\begin{proof}
Take a choice $R$ avoiding the supplement at such a regular
neighbor. It uses the spoke of $A$ or one of its opposite
spokes in $P$, by the argument of Lemma~\ref{lem:overlap-cap}.
It also uses a spoke on the opposite page of $Q$ to its
input from $J$, by Lemma~\ref{lem:base-opposite-constraint}.
In particular $Q$ is ordinary in the presence of such an $R$.
The two books are different. A pair of spokes determines the
unused edge of $R$ and thus the neighbor. A page of $P$
and a page of $Q$ meet in at most one vertex because the
three edges of a page are in the support.

Use the labels $S=xyz$, $f=yz$, $g=xz$, $A=xzd$.
For the contact $W=rcu$ write $\{r,c\}=\{y,z\}$ and
$T=ruv$ for its regular partner.
The proof of Lemma~\ref{lem:overlap-cap} showed that $d$ lies outside
the neighboring regular single. Suppose first $zd$ exterior.
For $P=xp\mid d,e$ the only possible spoke of $P$ is
$pe$. Indeed a choice using $xe$ has tip $x$ outside
the neighbor $T=ruv$. Since $xr$ is single,
$r$ would be the extra vertex of $T$. Thus $xu$ would
be a spoke, giving $xcu$ on $xy$ or $xz$, impossible
since the only basic contact there is $A$ and $u\ne d$.

For $P=dp\mid x,e$ the possibilities are $de,pe$.
The case $e=y$ is excluded by Lemma~\ref{giant} since
$yd$ would be a spoke. A choice using $de$ has tip $d$,
so $e$ belongs to its unused edge. As $e$ differs from
$y,z$, there is at most one such neighbor for each $r=y,z$.
For $r=y$, if $r$ is extra then $du$ is a spoke, impossible
with $zd,zu$ exterior. Thus $yd$ must be a spoke. For
$r=z$, the edge $zd$ is exterior, so $r$ is extra and $du$
a spoke. Now $yd$ cannot be a spoke since $yu$ is exterior,
by Lemma~\ref{structured} and the exclusion of an exterior
ordinary closing. The two possibilities cannot occur
together, so at most one such neighbor exists.
If $de$ is used then $d$ is the choice tip, and $pe$ cannot
be used at any neighbor as the pages meet in just $d$.
This proves the bound of two. If there is an exterior base on
$f$, the opposite page in $Q$ already has one spoke in the
supplement, leaving at most one available, so the bound is one.
In the second alternative of Lemma~\ref{lem:unshared-long},
the opposite page in $Q$ contains $d$. Thus for $P=dp\mid x,e$
only $de$ can be used. For $P=xp\mid d,e$,
$pe$ cannot meet that page at $p$ since $pd$ is a spoke
in $P$. If it meets it at $e$, a pairing with $ed$ would
give unused edge $pd$ in $P$, impossible. This leaves at
most one possibility again.

Suppose now that the spoke of $A$ is $zd$. A choice using
$zd$ must have tip $d$. If no such choice occurs we have
only pairs of opposite-page spokes. For $P=dp\mid z,e$
a choice using $de$ would require tip $d$ and would exclude
$pe$ by the page intersection. Thus here there are at most
two pairs. For $P=zp\mid d,e$ there are at most two unless
both spokes on both opposite pages meet at their respective
common tip $e$. Then the four possible unused edges are all
pairs between $\{z,p\}$ and the two base endpoints of $Q$.

If instead $zd$ is used with tip $d$, the opposite page in
$Q$ contains $d$. For $P=dp\mid z,e$ this leaves only
$zd,de$ meeting a spoke of $Q$ at $d$, giving at most two
pairs or the four unused edges between $\{z,e\}$ and the
base endpoints of $Q$ as above. For $P=zp\mid d,e$ the
opposite page in $Q$ can contain neither $z$ nor $p$ by
the spokes to $d$. If it also contains $e$, then $de$
cannot be a choice spoke, for paired with $zd,ze$ or $pe$ it
would give an unused edge among $ze,zd,pd$, all spokes
of $P$. Thus at most one spoke through each of $d,e$
in that page is available, giving at most three pairs.
Without $e$ there are again at most two.

Finally in either four-pair case, write the unused edges
as $zq,zr,bq,br$. They have four distinct endpoints since
the corresponding pages can share only their common tip.
The vertex $b$ is outside $S$ by the book exclusion
preceding Lemma~\ref{merged}. If $q$ or $r$ is $y$ then
one unused edge is $f$, impossible. Otherwise $q,r$ both
lie outside $f$. If all four unused edges occur, the
neighbors for $bq,br$ cannot meet $f$ at $z$, by the
edges $zq,zr$ already used. Their third vertices must both
be $y$, repeating $by$ in singles. This proves the bound.
\end{proof}

\paragraph{Payment rule for $U$.}\label{guide:U}
Obtain each $J$ on activation with $A$ inactive
in both branches together for $7.5$ units after tickets.
On activation of $A$ buy a common edge of $A,J$ if both
are active, and otherwise the red of $A$. This costs $29$.
For a reciprocal pair of $U$ members $J_1=abd$, $J_2=dva$
with common base $ad$, reds $bd,av$ and basic contacts
$A_1=abv$, $A_2=dvb$ using the common spoke $bv$, the
following saving may be used in the mixed prices. Suppose
the base also has an unconditional light user on heads, with
third vertex distinct from $b,v$. Given $ad$ crossing, both
$A$ contacts and both $J$ contacts are active when $b$ agrees
with $d$ and $v$ with $a$ in bits. This has probability $1/4$
and the light user is active with independent probability $1/2$.
When that user already pays $ad$, buy $bv$ once instead of
the two short demands, saving $72/16=4.5$ units on heads.
No long test below relies on either short red on joint
activation of $A,J$, so this saving is available in full.
Pay $f$ on every crossing on tails and initially on heads as
well. Thus the total cost of $94.5$ requires savings $8.5$.
When a short request arrives at $f$, use
a transfer of $8.5$ units instead and keep this protection.

Otherwise on heads require all regular neighbors to protect
their contacts at cost at most $5$ each. For $K$ use
only the singleton short-label groups still eligible to omit
after the original grouping. For each such member facing $f$
in a non-obligation contact require protection for one unit,
or $1+11/3$ if it has a marked addition. Count the long
contact as fully permitted in these cases. Opposite a long
designation at $M$, $U$, $U_2$ or $\mathcal B$ split
permission by priorities. Against other individual heads
designations accept prepayment of $8.5$ or use a priority
split at a shared contact as specified below.
Any always protected contact is fully permitted instead.
The other designations at $O,P,M$ take tails only. As before
the two-spoke fans of $Y$ are excluded by Lemma~\ref{fanbound}.
The classes $\mathcal C,\mathcal L,\mathcal P$ have no
such adjacency by Lemma~\ref{merged} and Section~\ref{sec:PL}.
A contact opposite $\mathcal B$ must be shared by
Lemma~\ref{merged}. These uses of the merged lemma include
the case when an all-marked member issues the adjacency.
Its responsibility for payment on such an adjacency is
unconditional, so no split is needed there.

On heads omit the long purchase whenever each basic contact
is inactive or permitted and the possible exterior base on
$f$ is inactive or covered by the short red. If such a base
contact is present it has the red of $A$. Given $f$ crossing
it is active half the time, and conditionally on this, $A$
is active and $J$ inactive with probability $1/4$ by the two
fresh bits at $x$ and the tip of $J$. This gives a factor
$5/8$ in the long saving. In this case a shared basic contact
of red equal to that of $J$ would use its tip, and must be
handled separately below.

Here is the price check. There is an extra charge of at
most one unit for the first alternative of
Lemma~\ref{lem:unshared-long}, since all eligible members
of $K$ have different short reds by matching. Each enabled
regular neighbor on an unshared contact costs $5$.
We call each remaining possible duty on $f$ a slot.
For each such slot we may have either a priority split (factor
$3/4$ in the saving, from a fair tip and fair permission)
or full permission at cost at most $5$. In the absence
of an exterior base the slots are a shared contact of either
red and possibly the second alternative of
Lemma~\ref{lem:unshared-long}. By conditioning on activations given $f$ crossing, these bounds
are valid using independent fair coins in place of the priorities. When the red of $A$
misses $f$ there is just one slot, with at most three
unshared regular neighbors by Lemma~\ref{lem:unshared-regular}.
When that red meets $f$ there
are either two slots and at most two such neighbors or
three slots and at most one. For $i=1,2,3$ slots, with $k$
of them paid, this gives at least
\[
        36(3/4)^{i-k}-5(k+4-i)-1\ge 8.5
                        \qquad(0\le k\le i).
\]
Indeed the minima over $k$ for $i=1,2,3$ are respectively
$11$, $37/4$ and $147/16$. Paid slots include any regular neighbors on the shared
contacts. In the presence of an exterior base there is just
one possible slot and at most one unshared regular neighbor.
For a paid slot $36(5/8)-2(5)-1>8.5$ suffices.
For a priority split, even with dependence, when the base is inactive
the other tip is fresh, so this contributes $3/8$. On the
further $1/8$ event when the base is active and already
covered, the split permits the other contact at least half
the time. Thus $36(7/16)-5-1>8.5$ suffices as well.
This completes the comparison for $U$ subject to the stated
mixed prices.

\section{Two additions at a short single partner}\label{sec:overlap-multiple}
The remaining cases having several additions are called
multiple-addition members. We first treat them when the
third demand remains empty in full. Recall that each exterior
option on a demand with no basic spoke partner has light
price $6.75$ on heads.

Take a weak single $S=abc$ with $f=bc$, $g=ac$, $h=ab$ of
basic lengths $m,1,0$, where $m\ge2$ and $h$ stays empty
in full. Write $A$ for the basic contact on $g$ and suppose
its partner is a single. Suppose there are exactly two
further contacts on $g$, both bases. Then $m=2$ by weakness
and the basic contacts on $f$ have single partners by
Lemma~\ref{two-book}. Let $x,y$ count the exterior base
additions on $f,g$, respectively. Each exterior base addition
on $f$ has a source that can be paired with at most one
of the two sources on $g$. By Lemma~\ref{two-book} it
shares its exterior red with one addition on $g$ and is
paired with the other. Distinct additions on $f$ have
distinct reds, so $0\le x\le y\le2$. Whenever $x\ge1$
write the common contacts as
\[
          F=bcd,\qquad J_1=acd,\qquad cd\text{ exterior}.
\]
Let $J_2$ be the other base contact on $g$, paired with $F$.
The targets of $J_1,J_2$ are distinct. Otherwise their
vertex-disjoint inputs are opposite, and the input of $J_1$
would be that of $F$, impossible since their bases are
$ad$ and $bd$ and only one source is chosen per input. For an ordinary target
the only two disjoint spokes are opposite. The assertion
for a block is immediate.

\paragraph{The case $x=y=2$.}
Write also $F'=bce$, $J_2=ace$ with $ce$ exterior.
In particular $ad,bd,ae,be$ are four released bases.
The sources of $J_1,F'$ form a second pair. Consider
$W=bcu$ joining $f$ to a demand of $T$, a single.
The single $T$ contains none of $a,d,e$. Therefore on
an edge of $T$ other than its demand in $W$, any basic
spoke contact or full base contact must have the red of $W$.

To prove this assertion, let $H$ be a contrary contact.
Neither $J_i$ shares the red of $W$. With each $J_i$ not
meeting $H$ in an edge apply the exchange with $W,J_i,H$.
In the spoke case this forces the target of $J_i$ to supply
the spoke of $H$. In the base case it forces the inputs
to conflict. In fact if $H$ uses a mark in a block targeted
by $J_i$, this mark cannot be opposite its input since the
opposite edge is also an input. Hence it can be omitted
together with the input by retaining a face, within the same
one-point cost. All other marks are free to omit as in the
two-source exchange. In either case $H$ must thus meet
some $J_i$ in an edge since the targets are distinct.

Such an edge must be the common red through $c$, say $cd$.
Thus $T$ contains $c$, and $H$ uses the edge from $d$ to
the vertex of $T$ outside $W$. A spoke there is impossible
since the target of $J_2$ misses $d$, being the target of
the source of $F$. A released base there would have an
input conflicting with that of $J_2$. This input meets
the input of $F$, as both conflict with that of $J_2$.
Their distinct bases have common endpoint $d$, giving
a common spoke, impossible. This proves the assertion,
which applies also with $f,g$ interchanged.

An enabled regular neighbor at $W$ has a choice using
opposite spokes to both inputs of $J_1,J_2$, by
Lemma~\ref{lem:base-opposite-constraint}. In each opposite
page one spoke is already in the supplement as an input.
Hence the two spokes of the choice are uniquely specified,
giving at most one such neighbor on $f$. A fixed neighbor
cannot have two basic contacts on $f$, since their red
edges would be two loose edges on its third single edge.
The same holds on $g$.

For either demand here and for contacts priced using
Lemma~\ref{lem:multiple-high} below, an incoming request
for protection of a specified incidence costs $9.75$ and
protects it on every activation. Count only transfers actually
made. The senders are short requesters at $D',Z,G$,
individual heads designations of the present and following
subsections, and relaxed designations of Section~\ref{sec:late}.
In particular, when $Z$ or $G$ protects the contact on heads
by its own paired-red purchase under Section~\ref{sec:dprices},
there is no transfer and no incoming request for that contact.
On a demand with at least one incoming request,
take the demand on any activation on heads.
On a demand without incoming requests require any enabled
regular neighbor to protect on heads, at most once per
demand, and pay only the two exterior base prices.
Other basic contacts in this latter case are protected
at the opposite end. Indeed a long obligation at $K$
is protected, and no other adjacency at a long edge of
$K$ is possible by the assertion just proved. A long
adjacency at $M$ or $Y$ is impossible by its short spoke,
and at $\mathcal B,\mathcal C,\mathcal L,\mathcal P$
by the off-demand base contacts. At $U$ a short red equal
to the red of $W$ would meet its long demand, so $J$ is
on the basic short demand and has different red, impossible.
At $U_2$ there are already two additions with different
classes. Another member of the present case, a recipient under
Lemma~\ref{lem:multiple-high}, and the doubled and large
prices of Section~\ref{sec:late} are excluded by their
options of at least two distinct reds on another demand.
The same argument excludes the standard price there when
it relies on a different option or spoke red. Ordinary
individual designations take tails only.
A dispensable opposite incidence is impossible since a
certifying transversal would require two base contacts
on other demands of red classes different from that of $W$.

Always pay $f$ on tails, and $g$ on activation there,
for a total of $41.25$ units. On heads a demand without
requests costs at most $2(6.75)+5=18.5$. A demand
with requests costs at most $33.75-9.75=24$ on $f$ and
$31.5-9.75=21.75$ on $g$. The total is at most $86$
unless both demands have requests. In that case, when both
cross, exactly one of $d,e$ activates, and no basic contact
activates, substitute the one shared red for the two
payments. When $f,g$ both cross, the bits at $a,b$ agree,
so each common tip activates simultaneously at both demands.
This event of substitution has probability at least
$(1/4)(1/2)2^{-3}=1/64$ on heads, since all three basic tips
are outside $\{a,b,c,d,e\}$ and any coincident tips
give the same activation test. This saves $72/64$ units,
so $41.25+24+21.75-72/64\le86$ suffices.

\paragraph{Two exterior contacts on $g$ and one on $f$.}
We give the extra exclusions for $x=1,y=2$ needed for
the price rule. Let $W=bcu$ have opposite long demand at
$T$ of class $\mathcal B$ or $U$. Then at $\mathcal B$
the red of $W$ is that of one of its options and the
other option has input conflicting with that of $J_1$.
At $U$ the contact is shared at $T$ in the sense of
Lemma~\ref{lem:unshared-long}.

Indeed $T$ misses $a,d$. If the red of $W$ is that of
$J_2$, then it is $cu$ and $T$ contains $b$, not $c$.
In this case $J_1$ misses $T$ in vertices. Every exterior
option at $\mathcal B$ with red different from $W$ must
therefore have input conflicting with that of $J_1$, so at
most one exists. At $U$, if $W$ is unshared, the short
spoke book and the target of the sole base addition both
have to be the target of $J_1$, impossible.

Now suppose $W$ shares the red of neither $J_i$. At
$\mathcal B$ each option not sharing the red of $W$ must
intersect some $J_i$ in an edge, since the two targets
are distinct. It cannot intersect $J_1$, by the same
argument with $J_2,F$ as above. Thus all such options have
input conflicting with that of $J_1$, again at most one.
At $U$ suppose $W$ is unshared. The short spoke contact
must likewise intersect some $J_i$, and cannot intersect
$J_1$ by the same argument. Its book is consequently the
target of $J_1$. The base addition at $T$ has a different
target, so intersects $J_1$ in an edge, necessarily the
red $cd$ since $T$ misses $a,d$. The common vertex of the
singles is therefore $c$. Writing $T=cuv$, its basic short
contact is $cve$ and its base addition $cvd$, while
$J_2=ace$, with red $ce$. To see this, the short spoke
contact shares a red with $J_2$, whose tip $e$ lies outside
$T$ by $ce$ a base or exterior. Thus the red must be $ce$.
This is exactly the final excluded configuration of the
one-endpoint-with-options case in the proof of
Lemma~\ref{merged}. In its notation substitute
$(r,u,v,w,z,t,e)=(c,b,a,u,v,e,d)$.
That exchange only needs the displayed contacts. In particular
the input of $J_1$ cannot equal the spoke $ve$, since $cv$
is single and $vd$ is a base. Its target supplies that spoke
on the opposite page. The two replacement rows in that proof
therefore apply unchanged, giving a contradiction.

\paragraph{Prices when $x\le1$.}
Keep the tails expenditure of $41.25$. Buy all $x+y$
exterior base contacts on heads at $6.75$ each. Treat the
three basic contacts individually on heads, with the
following rules.
\begin{itemize}
\item A regular neighbor costs $5$ for heads protection.
An eligible member of $K$ costs at most $1+11/3$.
Opposite an ordinary individual designation take heads
permission and give tails. With a heads designation
at $M$ or $U_2$ use the priority split.
Also split by priorities with the other basic designations
of this paragraph.
\item A short requester at $D',Z$ or $G$ protects the contact
on an independent random subset of heads of unconditional
probability $9.75/29$, or on a larger such subset.
For the stated subset this costs the requester at most
$29(9.75/29)=9.75$. This is a direct purchase, with no
transfer for that incidence. It gives permission with
conditional probability at least $9.75/18=13/24$.
A priority split or such a random subset costs at most
nine units per contact, since we pay the corresponding
demand on activation when permission is absent.
\item Opposite a priority long demand of $U,\mathcal B,
\mathcal L,\mathcal P$, force protection at a transfer of
at most $8.5$, with the following exceptions. On $f$ when
$x=1,y=2$ give a priority split to $U$ or $\mathcal B$.
The extra exclusions just proved ensure this is an allowed
shared contact, including the input conflict at
$\mathcal B$. Opposite $Y$ or $\mathcal C$ force protection
for at most $12$. Against the preceding $x=y=2$ class, or the analogous
high classes below, send $9.75$ for protection. For a dispensable opposite incidence at $X$ or on $f$
in the corresponding case of Section~\ref{sec:overlap-third},
send $9.75$ within the allowance of $10.75$. Use priority
splits with individual heads designations of
Section~\ref{sec:late} or the higher transfers up to $12$
permitted there.
\end{itemize}

Except for dispensable opposites, a price exceeding nine
is needed only if all exterior bases on the other demand
have the red of the contact in question. For $x=y=2$ as
opposite member this follows from
its exclusion above. For $Y$ it follows from
Lemma~\ref{lem:overlap-two-spoke}, and for $\mathcal C$ from
the three-option exclusion of Section~\ref{sec:late}.
In particular for $x\ge1$ these prices never occur, since
each of the two demands has a base of the common red $cd$
which is absent from the basic contacts. When $x=0$ and
$y=2$ only $A$ can incur a higher price.
Consequently the remaining heads budget of $44.75$ suffices
for $x+y\le2$. Indeed with $x+y\le1$ use
$6.75+3(12)$, with $x=0,y=2$ use $13.5+12+2(9)$, and
with $x=y=1$ use $13.5+9+2(10.75)$. Here the last
two terms allow for dispensable opposites. By
Lemma~\ref{lem:overlap-base-guard} those are impossible
on $g$ when $x=1$ and on $f$ when $y=2$.

Finally for $x=1,y=2$ the budget after the exterior
prices is $24.5$. At $g$ at most nine suffices. On $f$
each basic contact either has a paid full permission
costing at most $5$, or has a priority split or
random-subset permission. In particular no long-demand
transfer above $5$ is needed on $f$ since $\mathcal L$
and $\mathcal P$ cannot face it. Indeed in $\mathcal L$
choose the exterior $J_1$ at $S$. Its tip $d$ lies outside
$T$. Each opposite option disjoint from $J_1,W$ would
have to conflict with the input of $J_1$ by its input or
mark as in Section~\ref{sec:PL}. Only one such conflict
is possible among the at least three options.
Intersection with $J_1$ would require the common vertex
$c$ and a demand at $T$ through it, while meeting $W$
requires an opposite demand missing that common vertex.
Thus at most one option is lost in all. In $\mathcal P$
neither option meets $W$ and neither meets $J_1$ since
its common tip has released bases to both endpoints of
its long demand, whereas $cd$ is exterior. Again both
inputs cannot conflict.

With a paid full permission, $5+9$ bounds the cost on
$f$. Otherwise pay $f$ only if an active contact lacks
permission. With two priority splits this costs at most
$36(1/4+1/4-1/12)=15$, using the common priorities
also for the joint probability of both denials.
With at least one random subset, conditional on $f$
crossing, one denial with activation has probability at
most $(1/2)(1-13/24)=11/48$, and the other at most $1/4$.
The two events are independent by the distinct tips and
independent subset tests. The bound is therefore
$36(1-(3/4)(1-11/48))=243/16<15.5$.
Thus the total fits in all cases.

\subsection{At least three additions at a short demand}\label{sec:many-bases49}
Retain $S=abc$, $f=bc$, $g=ac$, $h=ab$ with $h$ empty
in full. Suppose $k\ge3$ further contacts on $g$,
necessarily bases since $S$ is weak. Then $m=2$,
$A=acd$ has a basic mate $B=bcd$ of the same exterior
red $cd$, and the full length of $f$ is at most three.
There is no book contact on $f$ by Lemma~\ref{two-book}.
In particular $B$ and the other basic contact on $f$
have single partners. We allow $A$ to have either a
single partner or a spoke partner.
Write $y$ for the number of exterior additions on $g$.

On tails pay $g$ whenever crossing and $f$ on activation.
If $f$ has a third contact, it uses a mark. On its sole
activation, of probability $1/16$, the mark is paid with
probability at least $1/2$. Indeed the other two block
vertices have fresh bits since neither other basic tip can
belong to a block through an endpoint of $f$, as its edge to
that endpoint is exterior or single. Thus a balanced split
has probability $1/4$, and in every other split the mark is
paid with probability at least $1/3$. Thus the
tails price is at most
\[
                 22+19.25-44/32=39.875 ,
\]
leaving $46.125$ units on heads.

First suppose $A$ has a single partner.
For $y\le2$ use the $y$ light prices and the individual
permissions of the preceding case $x=0$ for the three
basic contacts, observing that a transfer can be required
also to a long edge with $y\ge3$ as below. When $y\le1$
the cost is at most $6.75+36$. For $y=2$ it is at most
$13.5+12+18$. Here the higher transfers are justified
as in the preceding case.

For $y\ge3$ use the following additional exclusion, valid
with either partner of $A$.
\begin{lemma}\label{lem:multiple-high}
For $W=ruw$ joining $f=ru$ at $S=ruv$ to a demand of
$T=rwz$, write $uw$ for the exterior red. Every exterior
base contact or basic spoke contact on the other demands
of $T$ has red $uw$. The incidence of $W$ at $T$ is not dispensable.
It cannot be on the long demand of a member of $\mathcal L$. The conclusions hold also at $W=B$ for
$y=2$.
\end{lemma}
\begin{proof}
Let $H$ be such a contact at $T$ having a different red.
If $g=rv$, all exterior additions on $g$ have tips outside
$T$ since $rw,rz$ are single. At most one addition can
meet $H$, by meeting it at an edge through $r$ for a
common tip on $rv,rz$. If $g=uv$, discard tip $w$. Tip
$z$ would give two exterior edges on $uwz$ or a basic
contact $rvz$ on the empty $h$. Thus each retained option
is disjoint from $H$ and $W$. At $W=B$ the case
$g=uv$ holds and the discarded tip $w=d$ belongs to $A$,
not to an addition. In every case at least two
retained options are available. An exterior $H$ cannot
have its input conflicting with both. For a spoke $H$
the input equality exclusion in the proof of
Lemma~\ref{merged} applies to each retained option.
We check also the variant where $A$ is a spoke contact.
Write
$H$'s spoke as $qt$ with $q$ on its demand and suppose
this is the input of a base $ib$ at $S$, $i$ on $g$.
Then $q\ne r$, and $i q,i t$ are spokes. For $q=w$
the contact $iuw$ is forbidden, since $i\ne u$ and $uw$
is exterior. In detail $iuw$ would be a basic spoke contact,
hence $A$, with $ub$ exterior while $wb$ is a source
spoke, impossible with $uw$ exterior.
For $q=z$ and $H$ on $rz$, $irt$ is a basic spoke contact
since $rt$ is exterior and $i\ne r$. It would likewise be
$A$, with $rb,rt$ exterior on the source spoke $bt$.
For $q=z$ and $H$ on $wz$,
$wt$ exterior requires $i\ne u$ by $uw$ exterior, and
$i\ne r$ by $rz$ single. Then $i=v$, and $W,H,rvz$
replace $S,T$ at a gain of three before the two pages
on $vz,zt$ are dropped from the distinct source and target.
Thus in all cases the retained inputs must be on one
opposite page, impossible.

For a dispensability certificate use its two base contacts
$H,I$ off $rw$, with paired sources. Choose a retained
exterior addition at $S$ avoiding both $H,I$ and $W$.
On $rv$ avoid the tip on $rz$, and on $uv$ discard $w$
as before. If the chosen target differs from the common
target of $H,I$, take one of $H,I$ whose mark, if any,
lies outside the chosen target. Otherwise the chosen
input differs from both opposite inputs, so one of them
is compatible on a page or face with it. In either case
the two-source exchange gives a contradiction.
This also follows from Lemma~\ref{lem:overlap-base-guard}.

Finally at $T\in\mathcal L$ the exterior option must have
red $uw$, hence lies on $wz$. There are at least two
marked options on $wz$. Take a retained exterior addition
at $S$ as in the first paragraph, avoiding $W$. It avoids
both marked options since its tip lies outside $T$ and
$wz$ misses $S$. By the two-source exchange of
Section~\ref{sec:PL} at most one of their inputs or marks
can conflict with its input. This is impossible.
\end{proof}

Continue first with a single partner at $A$.
At $y\ge4$ pay $g$ on crossing on heads. At $y=3$ protect
the three exterior additions at their light prices and
treat $A$ by the individual rule at cost at most $12$.
On $f$ require any enabled regular neighbors to protect
on heads. There is at most one if $y=3$, and none if
$y\ge4$, by Lemma~\ref{lem:base-opposite-constraint},
since $B$ cannot share the red of an addition on $g$.
Admit incoming requests at $9.75$ units each and pay $f$
when any of these contacts is active. Such requests include
the short requesters of the preceding classes and the other
individual basic designations here, in the preceding
subsection and in Section~\ref{sec:overlap-third}, as well
as the relaxed designations of Section~\ref{sec:late}.
Those individual designations can
afford $9.75$ because Lemma~\ref{lem:multiple-high} requires
all opposite exterior bases on another demand to share
the red of the contact. This is the same condition as for
a $12$-unit transfer to $\mathcal C$. In particular $A$
at $y=3$ has this allowance, and at $y\ge4$ is protected
already.

The usual designations at $O,P$ and short designations at
$M$ use tails only. All other contacts are protected
oppositely. Indeed Lemma~\ref{lem:multiple-high} excludes
non-obligations at $K$, a long designation at $M,Y$,
and $\mathcal B,\mathcal C,\mathcal P,\mathcal L$.
At $U$ the short red would have to be the contact red,
requiring its base addition on the same short edge with
a different red, impossible. At $U_2$ the same reasoning
excludes the case of any exterior addition, while with
both additions marked the contact is always protected.

The worst net price on $f$ excluding regular transfers
is $8.25$, by
$\max_{0\le j\le2}\{36(1-2^{-j})-9.75j\}=8.25$.
Thus at $y\ge4$ the heads price is at most $36+8.25$,
and at $y=3$ it is at most
$3(6.75)+12+8.25+5=45.5<46.125$.

\paragraph{The case of a spoke partner at $A$.}
With $y\le2$, on heads use conditional prices of $5$
for the exterior additions when $A$ is inactive. When $A$
is active protect $g$ unless no exterior addition is
active, in which case buy $cd$. For $y=0$ take $cd$ upon
activation of $A$ or $B$, and handle the other basic
contact individually at total cost at most $27+12$.
For $y=1$ designate both basic contacts at $f$ individually.
At $B$ the unique exterior addition avoids the contact
tip, and indeed misses the other single in vertices. In the notation of Lemma~\ref{lem:multiple-high} it lies
on $uv$, with tip neither $w$ nor $z$. Thus a dispensable
opposite incidence is excluded, and nine suffices at $B$.
The total $18+5+9+12$ suffices.

With $y=2$, on heads spend
at most nine at the other basic contact on $f$ as before.
At $B$ use Lemma~\ref{lem:multiple-high}, obtaining the
same protections as at a long edge with $y\ge3$. A regular
neighbor costs $5$. An incoming request with transfer
$9.75$ costs at most $18-72/32-9.75=6$. Indeed when $A,B$
are both active and both exterior additions inactive,
the short red already covers the request. This event
has probability $1/32$ since the two extra tips are fresh
given both basic activations. Hence the total is at most
$18+10+9+6=43<46.125$.

With $y\ge3$ protect $g$ on every crossing and use the
same long rule as for a single partner at $y\ge4$.
Indeed now even at $y=3$ there is no enabled regular
neighbor of $f$. For $B$ this follows from
Lemma~\ref{lem:base-opposite-constraint}. For the other
contact the choice at such a neighbor must use a spoke
of the book of $ad$ by Lemma~\ref{lem:overlap-cap},
whose proof uses only the basic lists here. It must also
use spokes opposite the inputs of at least two exterior
additions on $g$. Neither target is the book of $ad$
since it misses $a$ as in the proof before
Lemma~\ref{merged}. Moreover the two required spokes are
distinct by vertex-disjointness of the two inputs. This
would require three spokes in a choice. The heads price
is therefore at most $36+8.25$, as claimed.

\section{Growth on the third demand}\label{sec:overlap-third}
Use $S=abc$ with basic lengths $m,1,0$ on $f=bc$,
$g=ac$, $h=ab$ respectively, $m\ge2$. Let $A=acu$
be the sole basic contact on $g$. There is no marked
reserve on $g$. Every addition on $h$ is an exterior
base contact. Use the same notation as in the preceding
prices. In particular, an individual basic designation
on heads against an ordinary designation uses tails at
the ordinary designation, and against a heads designation
uses a fair priority split. The cost at the individual
designation is at most nine except for transfers of up
to twelve, or $10.75$ to a transversal class. No transfer
above nine other than to a transversal class is needed
when another demand has an exterior base contact of
different red. Indeed the long exclusions apply at
$Y,\mathcal C$, Lemma~\ref{lem:multiple-high}, and the
case $x=y=2$ above.

\paragraph{A different tip on $h$.}
In this case the lists have the form
\[
       A=acu,\quad B=bcu,\quad C=bcv,\quad H=abv,
       \qquad cu,bv\text{ exterior},\quad av\text{ a base}.
\]
Here $v\ne u$, $m=2$, $H$ is the entire full list
on $h$, and at most one further contact $J$ occurs on
$f,g$ together. If present its base is paired with that
of $H$. These facts follow from the one-base transversal
test in Section~\ref{sec:epsilon}. In particular any other
contact on either demand gives a transversal with $H$
and the contact at $u$ on the other demand. The same
base cannot be used on both demands since this would
give two loose edges on $ab$. Both $A$ and $B$ have
single partners by Lemma~\ref{two-book} applied to $H$.

Without $J$, pay $cu$ upon either of its uses, costing
$43.5$. On tails do the same at $bv$ for $16.5$.
On heads buy $H$ at its light price and protect $C$
on activation. The total is $43.5+16.5+6.75+18=84.75$.

If $J$ is on $g$, $C$ also has a single partner by the
two-book lemma with $J$. On tails pay the two common
reds and $J$ on activation at total cost at most $44$.
When $A,J$ activate and $B$ does not, substitute the
single payment of $g$ for $cu$ and $J$. The event has
probability $1/16$, since the tips of $A,J$ differ and
the remaining bit at $b$ is fresh. The charge is thus
at most $41.25$. On heads use the light prices for $H$
and, if exterior, $J$, and designate $A,B,C$ individually.
If $J$ is marked all three can cost up to twelve and
$41.25+6.75+36\le86$. If exterior each has an exterior
base on another demand of different red. At most two
can have a dispensable opposite incidence, since $B$
itself is dispensable by $H,J$, and Lemma~\ref{assign}
applies. Thus the total is at most
$41.25+13.5+2(10.75)+9=85.25$.

If $J$ is on $f$, use the paired designations $A,B$
of class $P$ with budget at most $28$ for the short pair.
This is exactly the individual-designation estimate for
the red $cu$, and it leaves both incident contacts protected
outside the assigned permissions. Pay $H$ at the light
price and $C$ on activation on heads, and the red $bv$
on activation of either contact on tails. Buy $J$ on
activation on tails and at the light price if exterior
on heads. On tails, when $C,J$ activate and $H$ does
not, replace both payments by one purchase of $f$.
This event has probability $1/16$, as before.
The total is at most
\[
          28+6.75+18+16.5+11+6.75-44/16=84.25.
\]
If $C$ is a spoke contact and $J$ is exterior, use
instead the conditional heads price $5$ for $J$ on
activation when $C$ is inactive. Upon activation of $C$
protect $f$ on heads, covering $J$ as well. Thus the
bound still holds and no unconditional light ticket is
used at a demand with a basic spoke contact.

\paragraph{The tip $u$ on $h$.}
Now $H=abu$ with red $au$ and released base $bu$.
If there is no further contact off $f$, this is a
one-addition class already treated. Otherwise there is
just one more, $J=act$, whose source is paired with
that of $H$. Indeed a different class on $g$ requires
a paired source. The red $au$ of $H$ misses $f$, so no spoke contact
on $f$ is possible by Lemma~\ref{two-book}. A base there
would have to use the unique source paired with that of $H$,
namely the source of $J$. This would put two loose edges
alongside the single edge $ab$ at the common tip of these
base contacts. Thus $f$ has no book contact. All contacts
on $f$ except in the class of $J$ are dispensable by the
transversal with $H,J$.
If $J$ is exterior, at most one basic contact on $f$
can have its red. Call this contact $R$ when present.
In this case
\[
           R=bct,\qquad ct\text{ exterior},\qquad
           bt\text{ single},\qquad at\text{ a base}.
\]
In particular the source of $J$ is based on $at$ whenever
$R$ is present.

Always protect $f$ on crossing on tails.
At dispensable basic incidences of $f$, protect on heads
on activation of a request, for incoming transfer $9.75$
per contact. Use exactly the rule for dispensable basic contacts at
$X$ in Section~\ref{sec:x49}. Its opposite-end exclusions
use only a certifying transversal. In particular a standard
designation of Section~\ref{sec:late} may send $9.75$ here
within its $10.75$ allowance for a dispensable opposite.
When only nine is available, the local exclusion of such
an opposite applies. All other basic contacts in this
dispensable set are protected on heads at the opposite end.
With $j$ designated
requests the net heads cost for them is at most
$36(1-2^{-j})-9.75j\le8.25$.

If $J$ is marked use $au$ on activation of either $A,H$,
and protect $J$ on activation on tails. Even without
discounting the mark this gives total cost at most
$22+43.5+11+8.25=84.75$. Thus assume $J$ exterior.

\begin{lemma}\label{lem:shared-R}
Suppose $R$ exists. A heads permission at $R$ is available
at a price at most $5$, by a fair priority split,
or by an independent random subset of heads of conditional
probability at least $1/2$. The priced permission is
unnecessary when $A$ has a spoke partner.
\end{lemma}
\begin{proof}
Write $T=btz$ for the opposite single. It misses $a,c,u$
by the single edges $ba,bc$ and released base $bu$.
The opposite incidence is not dispensable. Otherwise
write $L=bzp,N=tzq$ for the two base contacts certifying
dispensability at $T$. The exterior base contact $H=abu$
is disjoint from $R,N$. Thus it must meet $L$ by
Lemma~\ref{lem:overlap-base-guard}. The only possible
common edge is the base $bu$. Consequently the source
of $N$ is the unique paired source of the one used by
$H$, so $N$ uses the base $at$ of $J$. This forces
$q=a$ and $za$ red, giving another full contact $abz$
on $h$ by the single edge $bz$. This contradicts the
description of $h$.
The addition $H$ lies off the demand of $R$ and has different red.
Thus a long designation at $Y,\mathcal C$, either high
class of Section~\ref{sec:overlap-multiple}, or any
analogous long designation excluding such additions, is
impossible. A short requester can pay on a random subset
as in the preceding cases. The standard or relaxed
individual designations of Section~\ref{sec:late} admit a
priority split. Its doubled and large prices are impossible
by the same different-red witness $H$. Against ordinary designations
take heads, and against heads designations use priorities.

Here are further details for other priority long demands.
The target $Q$ of $H$ is also the target of $J$. Suppose
$T$ has a basic spoke contact $L$ on another demand, with
red different from $ct$. Its red cannot be $au$ since
$T$ misses $a,u$. The exchange with $R,H,L$ forces the
spoke of $L$ to be in $Q$. If $A$ has a spoke partner,
its book contains $u$ so differs from $Q$. The exchange
with $R,A,L$ would then be a strict gain. Thus in this
case every such long adjacency at $K$ is an obligation.
Also no enabled regular neighbor is possible in the spoke
case. Indeed its choice would use a spoke of the book of
$cu$ by Lemma~\ref{lem:overlap-cap} and a spoke of $Q$
by Lemma~\ref{lem:base-opposite-constraint} applied to
$H$. Both books miss $b,t$. For $Q$ this follows from
the two source bases. For the book of $cu$, it misses
$t$ by $ct$ exterior. If it contained $b$, then $b,c$
would be tips by the single edge $bc$, forcing $bu$ to
be a spoke. Thus neither book can supply the necessary
endpoint $b$ or $t$ on the unused edge of the regular
neighbor. In the case of a single partner at $A$ use
the usual prices at $K$ and regular members.

Any exterior base contact off $bt$ in $T$ with red
different from $ct$ either has base $bu$ or has input
conflicting with that of $H$, by the exchange with
$R,H$. The shared red $au$ is impossible. Thus its
target is always $Q$. This excludes any unshared
adjacency with $U$, whose short spoke book and target
would coincide. Shared adjacencies there take a priority
split. It also excludes unshared adjacencies at
$\mathcal B$. Indeed if neither option uses $bu$ their
inputs cannot both conflict with that of $H$. If one
uses $bu$, the other has input disjoint from that of
$H$, and would have to be opposite it. That input is
already the input of $J$, whose base $at$ cannot occur
on the option demand $bz$. In a shared adjacency the
option with red $ct$ uses $tz$, so the remaining option
avoids $bu$ and has input conflicting with that of $H$.
This is an allowed priority split at $\mathcal B$.

At $\mathcal P$ the options cannot both avoid $bu$ by
the same disjoint-input argument. If one uses $bu$, the
other uses $tu$, and this option together with $R,H$
gives the two-base exchange at a common endpoint before
Lemma~\ref{merged}. At $\mathcal L$ at most one option
can intersect $H$ or $R$. Indeed the option using $bu$
requires demand $bz$, while the option sharing $ct$
requires $tz$. The remaining two disjoint choices are
excluded as in Section~\ref{sec:PL}, since at most one
can conflict with the fixed input of $H$ by its mark or
input. This proves the permission assertion.
\end{proof}

If $A$ has a single partner, on tails take $au$ on
activation of either $A,H$ and buy $J$ on activation.
When $A,J$ activate but $H$ does not, substitute $g$
for the two purchases. Its probability is $1/16$,
giving tail cost at most
$22+16.5+11-44/16=46.75$. On heads use two light prices
and designate $A$ at cost up to $12$, leaving $13.75$
for $f$ net of incoming transfers.
If $A$ has a spoke partner, obtain both $H,J$ at the
full conditional price of $7.5$ each when active with
$A$ inactive. On activation of $A$ buy $au$ if $H$ is
active and $g$ if $J$ is active. If neither is active
take one of these edges. The double charge occurs with
probability $1/16$ independently of the branch, since on
activation of $A$ the remaining bits at $b,t$ are fresh.
Thus the budget left for $f$ on heads is
\[
            86-22-2(7.5)-29-116/16=12.75 .
\]

We verify the reciprocal saving in the ticket proof for
this double use. A reciprocal pair sharing the base of
$H$ is impossible because a shared-red addition has its
test on the third vertex of the original single, as
in the general ticket rule. For $J=act$, reciprocity requires that the other use
have third vertex $u$. If the base were $ct$, that use
would have to use $tu$ with $cu$ exterior, impossible
since $cu$ is a spoke. Hence the base is $at$ and the
red of $J$ is $ct$.
The reciprocal contact $atu$ then has red $au$ and
its basic contact is $ctu$ with red $ct$ and spoke $cu$.
This other user cannot itself have a further addition
sharing that red, since its base would have endpoint $c$
and would have to be paired with $at$, which is already
paired with $bu$. In the exceptional ticket configuration
with a further unconditional light user, its third
vertex cannot be $b$ since an exterior contact $abt$ would
give another addition on $h$, since $ab$ is single.
Thus in the saving event of the reciprocal pair rule
we may require also $H$ inactive, by a fresh bit at $b$.
On this event only the two short demands were charged,
so the original saving is halved to $2.25$, as required.

Finally if $R$ is absent the $8.25$ bound on $f$ suffices.
If present and using a paid permission, $8.25+5$
suffices in the single-partner case. Otherwise buy $f$
on activation of a request or of an unpermitted $R$.
For $j$ independent tip tests and a fair permission or
better, the net cost is at most
\[
     36\{1-(3/4)2^{-j}\}-9.75j \le12.75.
\]
Indeed, given that $f$ crosses, the $j$ requested
tips and the tip of $R$ are distinct. The requests are all inactive with
probability $2^{-j}$, independently of the event that $R$
is inactive or permitted, of probability at least $3/4$. The net price increases
from $j=0$ to $j=1$ and then decreases, since the next
increment is $13.5\cdot 2^{-j}-9.75$. All tests of requests
here mean activation on a fixed list of specified contacts.
The uniform priorities and random subsets are independent
of the vertex bits. The tight case with a spoke at $A$
uses $22+15+29+116/16+12.75=86$.

\subsection{Combining the payment rules}\label{sec:combine49}
For clarity we record how to use the prices in this section
with the remaining estimates. All designations, exclusions
and requests to preclude long omissions use the contact
lists before the bits are exposed. After setting aside
recipients of unconditional requests in $K$, make the
matching and grouping there. For the members left eligible
to omit, any further prepayments in the priority estimates
use these matched, distinct labels. No further matching
is needed. Choose the groups and all prepayments
at $K$ independently of enabling. Use page choices,
priorities and independent random subsets as stipulated. All protection requests
to regular demands are then fixed independently of the
vertex bits. Only their enabled recipients require transfers.

In the full cut pay any mandatory purchases of the original
construction, with the indicated further releases. Apply the
rules for the single corrections, taking the union of the
edges bought. A book contact is protected at its single.
On a basic contact with a single partner, every omission
made by permission or request is protected at the opposite
end, and the priority splits use complementary permissions.
A contact between enabled regular singles is handled by
the regular priority rule. A marked contact is protected
automatically on heads. If a dispensable mark incidence is
discarded on tails in the remaining estimates, its opposite
is nondispensable by Lemma~\ref{assign}, and cannot be at a
regular demand by Lemma~\ref{guard}. The individual omissions
on tails specified here apply only to basic contacts. Thus
all required activations are protected. The special and
latent steps use the same disjointness conditions as
Section~\ref{sec:end}.

Consequently the contribution of the classes treated here
to~\eqref{eq:overlap-target} is sufficient after the stated
transfers, subject to the other estimates in
Sections~\ref{sec:tickets}, \ref{sec:dprices},
\ref{sec:priority49}, \ref{sec:x49} and~\ref{sec:late}.
Each transfer is a charge at the requesting class and an
equal credit at the protecting class. Only the joint
calculation for the released bases uses their $14$ units
in~\eqref{eq:overlap-target}.

\section{Paying for several uses of one released base}\label{sec:tickets}
So far several singles may have counted on the same released
base. Buying that base separately for each active use would
lose the advantage of combining the covers. We now estimate
the probability of their union, conditioning on the ends
of the base. The exceptional numerical case in the first
calculation will be resolved by a simultaneous purchase on a
spoke.

Fix a released base $bx$. We use $14$ units per released base
exactly once. These units may help pay for any number of exterior
base contacts with base $bx$. No other step charges to these
units. In this section the word \emph{use} means a contact
to be paid for through this calculation. The same contact is
never assigned two uses. Denote the third vertex by $a$, writing
$ab$ for the single edge and $ax$ for the exterior edge, with
$b,x$ interchanged if necessary. Distinct uses have distinct
third vertices by the unique single edge of a base contact.
Conditioned on $bx$ crossing, activation is the fair test
$a=x$, writing vertices also for their bits.

We state the other available contributions in the scaled units.
\begin{enumerate}
\item A light use pays $6.75$ and requires coverage upon
activation on heads only. Its demand has no basic spoke contact.
\item A conditional use pays $7.5$ for both branches or $5$
for heads alone. The local payment rule covers the base
contact when it and a specified basic contact $A$ both
activate. Thus this calculation pays only for activations
with $A$ inactive. Here
$A$ is a spoke contact on $ab$, or a spoke contact sharing
$ax$ on a different demand. In the latter case the demand
$ab$ has no basic spoke contact.
For the same-demand test the named spoke contact is the only
basic spoke contact there.
\item A use from $D'$ comes with $28$ less its request cost.
These uses will be handled individually or collectively.
\item A use from class $G$ pays $14$. These uses arise in
the $1,1,1$ case of Section~\ref{sec:late} when the additional
contact $C_0$ is present. We specify the exception to the
coverage requirement below.
\end{enumerate}

\paragraph{The conditional tests.}
For the purposes of the following table write $S,P,E$ for
a single edge, an ordinary spoke, and an exterior edge.
Write $*$ for any other pair, including a nonedge.
Given activation of $J=abx$ with base $bx$ and exterior $ax$,
the conditional requirement is that $A$ be inactive.
Its test uses a vertex $y$ distinct from $a,b,x$.
The following table also records the possible types of the
edges from $y$ to $b,x$.
\[
\begin{array}{c|c|cc|c}
 A & \text{partner edge and type} & by & xy
    & \text{required bit} \\ \hline
 aby & by\ (P) & P & *   & y=b\\
 aby & ay\ (P) & E & S\text{ or } * & y=x\\
 axy & xy\ (P) & S & P & y=x
\end{array}
\]
In the first row $ax,ay$ are exterior, so $xy$ is neither
exterior, single nor a spoke. In the second row $xy$ cannot
be exterior or a spoke by the exclusions of two exterior edges
at a released base and of a two-book contact. In the last
row $aby$ is the single containing the two demands.

Reading the table in both orientations of $bx$, a fixed
extra bit always has consistent tests. A third vertex of
another use has one single and one exterior edge to $b,x$.
Thus only the second row can have such a coincidence.

In the possible coincidence, $xy$ is single, $by$ exterior and
$ay$ a spoke. The other use, with third vertex $y$, has a
basic spoke contact $xya$ on $xy$. It cannot be light, from
$D'$ or $G$, or a shared-red conditional use. It is a same-demand
conditional use testing exactly that contact. The two uses are
called reciprocal. Given $bx$ crossing, the bits for their
activations are independent. If both activate then both basic
contacts activate, and if just one activates its basic contact
does not. Thus neither requires coverage with probability $1/2$.
If just one of the uses is considered its nonrequirement
probability is $3/4$. No further use can have either third
vertex as extra, since it would need another basic spoke
contact on the corresponding demand.

For $k$ conditional uses, considering either branch separately,
the probability none requires coverage given $bx$ crossing is
therefore at least
\[
           N(k)=2^{-\lfloor k/2\rfloor}(3/4)^{k\bmod 2}.
\]
Indeed separate reciprocal pairs, each contributing $1/2$.
For a group of $j$ identical tests on a fresh bit,
it is $(1+2^{-j})/2\ge (3/4)^j$. The remaining variables
are independent between groups. With $t$ complete reciprocal
pairs this gives at least $2^{-t}(3/4)^{k-2t}\ge N(k)$,
since $(3/4)^2\ge1/2$. The same proof applies
after excluding uses of $D'$ and $G$ and light uses, whose
third vertices are independent of all these tests.

\paragraph{Basic cost.}
Let $l,m,b_0$ count the two-branch conditional, heads-only
conditional and light uses, respectively. Write
\[
 C=7.5l+5m+6.75b_0,\qquad
 U=36(1-2^{-b_0}N(l+m))+22(1-N(l)).
\]
Taking the base on any of these requirements costs at most $U$.
Write $b=b_0$ locally. For later use,
\[
 U\le 36(1-2^{-b})+(5.5+9\cdot 2^{-b})l+9\cdot 2^{-b}m
      \le 18b+14.5l+9m .
\]
Indeed $N(k)-N(k+1)=2^{-\lfloor k/2\rfloor}/4$, so
$1-N(k)\le k/4$. In particular $U\le4C$.

Suppose first that there is no $G$ or $D'$ use. We need
$U-C\le14$. The increment of $U-C$ in $m$ is
$9\cdot2^{-b-\lfloor(l+m)/2\rfloor}-5$, so a maximum
occurs at $m=\max\{2-l,0\}$ if $b=0$ and at $m=0$
otherwise. Increasing $l$ when $l\ge2$ changes $U-C$
by at most $14.5/2-7.5<0$, and increasing $b$ when
$b\ge2$ changes it by at most $18/4-6.75<0$.
For $l,b=0,1,2$, in that order, the maxima over $m$ are
\[
\begin{array}{c|rrr}
     & b=0 & b=1 & b=2\\ \hline
 l=0 & 8 & 11.25 & 13.5 \\
 l=1 & 11 & 13.75 & 13.75 \\
 l=2 & 14 & 16.25 & 14
\end{array}
\]
At the sole exceptional maximum $(l,m,b)=(2,0,1)$,
increasing one coordinate by one decreases $U-C$ by
$2.5,2.75,2.25$, respectively. Thus this triple is the
only exception.
In that case the deficit $2.25$ disappears
unless the conditional uses are reciprocal. Indeed both
are short-spoke tests, so without reciprocity one can use
$(3/4)^2$ in place of $N(2)$ in both branches.

For the reciprocal case condition on $bx$ crossing, on both
uses active, and on the light use active. Under these conditions
both basic contacts also activate. On heads, buy the common
spoke once for the two basic contacts instead of buying both
short demands, with $bx$ already paid due to the light use.
This saves $72/16=4.5$ units. In the double-use case of
Section~\ref{sec:overlap-third} we may have to halve this
saving, by requiring that the shared-red addition at that user
be inactive. The fresh bit and the impossibility that both
users have this further restriction are checked in the
third-demand argument. The saving is thus at least $2.25$.
It does not affect the other long-demand tests, since no use of the
basic red was assumed on this simultaneous activation. Also
no basic contact participates in this adjustment at two bases,
as each two-branch conditional user has just one same-demand
addition.

\paragraph{Collective and individual uses of $D'$.}
Let $h$ count uses at $D'$. Two members of $D'$ whose requests
are the same basic contact are called paired here, independently
of the terminology for sources. A collective user allows
$14.5$ for a paired request and up to $12$ otherwise. Pay
$bx$ collectively on any activation of the $h$ uses, giving
the following upper bound when all are collective.
\[
        58(1-2^{-h})+2^{-h}U.
\]
This uses independence of their third vertices from all the
other tests. We still assume no use from $G$. For $h\ge3$
the excess over budget is at most
\[
 58(1-2^{-h})-14-13.5h+2^{-h}U-C<0,
\]
since $U\le4C$ and the first three terms have negative
sum at $h=3$ and decrease thereafter. For $h=2$ with
at least one unpaired request, $14+13.5+16=43.5$
suffices together with $C\ge U/4$.

Put $Q=1+U/2-C$. From the preceding estimate on $U$,
\begin{equation}\label{eq:ticket-Q}
 Q\le\begin{cases}
   1-l/4-m/2 & b=0,\\
   3.25-2.5l-2.75m & b=1,\\
   1-3.625l-3.875m & b=2,\\
   -1.25 & b\ge3.
 \end{cases}
\end{equation}
With $h=1$ unpaired the excess is at most $Q-2$.
Only $(l,m,b)=(0,0,1)$ can cause a deficit, at most $1.25$.
There the request allowance drops from $12$ to $10.75$
as explained in Section~\ref{sec:dprices}.

For $h=1,2$ with all requests paired, make all $D'$ uses
at this base individual. This choice precedes the sampling
of random variables and works whatever rule applies at
the opposite end of a paired request.
At a paired contact joining
collective users, the two allowances buy the contact once on
activation. Between an individual and a collective user the
individual buys the common short demand or common red of its
request and its base contact upon activation of either.
This costs $43.5$ of which the collective user supplies $14.5$.
Between two individual users each protects both its contacts
by the same common purchase when its base contact activates.
Pay the request additionally only on activation with neither
base contact active. Given the request active, these two
additional activation tests are independent fair bits.
Indeed with request $ruw$ and singles $ruv,rwz$ a shared-red
addition tests $v$ or $z$, respectively. A same-demand addition
has tip outside the two singles, by the single edges incident
to $r$. A common tip $d$ of two such additions would give either
the exterior triangle $uwd$ or a two-book contact there.
Thus the extra request costs $116/16$, split equally. Each
individual user therefore costs at most $29+116/32=32.625$.

There is one more saving. If a light or conditional use already
pays the base, cancel each individual purchase due to activation
of a $D'$ base contact with its own request inactive. If both
are cancelled the saving counts both purchases, since they were
charged separately. In either branch the expected saving for
each individual use is at least a quarter of the expected price
of this light or conditional payment.

To verify the quarter, fix $bx$ crossing. Write the individual
use as $abx$ and its request as $aby$ or $axy$, with the same
notation as before. The activation test $a=x$ is independent
of the other payment. In the first pattern with $by$ single
and $ay$ exterior, $xy$ cannot be exterior, single or a spoke
by the two exterior edges at $a$. This $y$ is neither a third
vertex nor a conditional extra. In the first pattern with
$by$ exterior and $ay$ single, $xy$ cannot be exterior or a
spoke. It cannot be single either, since $axy$ would be another
basic contact on $ay$ at the paired request. Any conditional
test using $y$ requires $y=x$, which is exactly inactivity
of the request given $a=x$. Hence the union event of other
requirements is at least as likely when the request is inactive
as when it is active. In the second pattern both $by,xy$ are
single edges, belonging to the two paired members of $D'$.
Thus $y$ is neither a third vertex nor a conditional extra
by the table. This proves the quarter bound.

With all $h$ uses individual, the excess is at most
\[
 (1-h/4)U - C -14 +4.625h .
\]
Here the factor $1-h/4$ applies first to the actual expected
price of the light and conditional payments, which is at most
$U$. For $U\le C+14$ this excess is at most $h(1.125-C/4)$,
nonpositive for $C>0$ since then $C\ge5$. For $C=0$
we have $U=0$ and the claim is immediate. At the only
exceptional triple we have $C=21.75$ and $U=38$, giving
a negative excess for both $h=1,2$.

\paragraph{A released base with a $G$ requirement.}
Let $g\ge1$ count the requirements from $G$ on $av$, all at members
with $C_0$ present. For $J=axv$, its third vertex is $x$,
its red is $xv$, and the contacts on $xy$ are $xyv,C_0$.
The requirement is activation of $J$ except when $xyv$ is
active and $C_0=xyw$ inactive. The same notation applies
with the roles of the endpoints of the released base
interchanged at any other such member. Make every one of the $h$ members of $D'$
using this base collective. Each has at least $28-14.5=13.5$
after the allowance for its basic request. In particular an
opposite individual in a mixed pair can still use its usual rule.
Let $l,m$ be the numbers of conditional users on both
branches and on heads only, and $b$ the number of unconditional
heads-only users. Charge $5$ for each heads-only conditional use. Write
\[
 N(k)=2^{-\lfloor k/2\rfloor}(3/4)^{k\bmod 2}.
\]
Using the conditional-user estimate in the ticket calculation,
the cost before the $G$ exceptions, less the budget, is at most
\begin{align*}
 &36\{1-2^{-g-h-b}N(l+m)\}+22\{1-2^{-g-h}N(l)\}\\
 &\qquad -14-14g-13.5h-7.5l-5m-6.75b.
\end{align*}
To justify including $G$ here, the third vertices of all
requirements at a common base are distinct. No extra bit in a
short-spoke test can be the third vertex $x$ of this $G$ ticket.
Such a coincidence would give a reciprocal basic spoke contact at
$ax$, whereas $ax$ has the unique basic contact $axu$ and its
partner is a single. More explicitly, a conditional user on the
same side of $av$ has single edge $at$ and exterior $vt$. Its
basic contact with tip $x$ on the edge $at$ would have $ax$ single, so could
not use a spoke. On the other side, with $vt$ single and $at$
exterior, a basic spoke contact $vtx$ would use $tx$ and give
$atx$ at $ax$. For a shared-red test, coincidence would require
one of $ax,vx$ to be a spoke in the short-spoke case.
Thus each new
third vertex contributes a fresh factor $1/2$.

Let $r=g+h$ and $k=r+l+m+b-1$. The displayed excess equals
\[
 58(1-2^{-r})-14-14g-13.5h + 2^{-r}U-C .
\]
For $r\ge3$ this is negative as before. For $r=2$ it is
at most $2+U/4-C$. By $U\le18b+14.5l+9m$, the excess
can be positive only for $l=m=b=0$, when $k=1$.
For $r=1$ the excess is $Q$ of~\eqref{eq:ticket-Q}.
In every case the excess is at most $7.25\cdot 2^{-k}$.
Indeed with $r=1$ and $b=0$ a positive $Q$ requires
$k\le3$, and at $k=3$ it is at most $1/4$.
For $b=1$ only $k=1,2$ are possible with positive $Q$,
with bounds $3.25,0.75$, respectively. For $b=2$
positive $Q$ requires $k=2$ and then $Q\le1$.

Fix one $G$ user as labelled above. Neither $y$ nor $w$ can be
a third vertex at $av$. For $y$ this follows since $ay$ is
single and $vy$ blue. For $w$, if $vw$ is exterior, the
triangle $vxw$ would have two exterior edges, with the third
a released base or a mark. If $vw$ is single and $aw$ exterior,
the loose edges $xv,xw$ on $vw$ are impossible, so $xw$ would
have to be the released base of $C_0$. Then $aw,yw$ are loose
on $ay$, also impossible.

Condition on the crossing bits at $av$, and write vertex names
also for their bits. Impose $x=v$, $y\ne v$, and the choice of
bit at $w$ making $C_0$ inactive. Then $J$ and $xyv$ are both
active and the latter pays $xv$, covering $J$. Require also
that every other ticket's third bit makes its base contact
inactive. This uses $k=g+h+l+m+b-1$ more independent bits
and requires no hypothesis about any conditional user's
extra bit. Thus the cost upper bound drops by at least
$58\cdot2^{-3-k}=7.25/2^k$. This covers the excess and proves the mixed estimate also
when at least one $G$ requirement occurs.

\section{Requests from the short demands}\label{sec:dprices}

We give the precise rules for $D'$ and $Z$, including the special
case of one unpaired $D'$ use with one light use. Protect
the long demand on every crossing. This leaves $28$ units per
single. Each remaining basic contact is called a request.
At $D'$ it is a single contact $A$ with a single partner,
accompanied by at most one base contact $J$ on the same demand
or with the same exterior red. At $Z$ the two short contacts have
single partners and common red. Apply the preliminary grouping of Section~\ref{sec:late} before making requests. A common contact between two requesting
members of $Z$ or $G$ is impossible by that grouping.

An unpaired request from $D'$ normally costs at most $12$.
Use the following rules also for requests from $Z$ and
$G$, except that whenever a request of such a member faces one
of $D'$, use the paired-red rules below and in
Section~\ref{sec:late}.
\begin{enumerate}
\item An always protected opposite end needs no transfer.
At a regular demand require protection on all activations,
for $9.75$ units if enabled. At a long demand of $K$ preclude
omission for at most $1+11/3$. At $U$ use $8.5$.
For the long demand of $Y$ a transfer of $9$ per request
suffices. Indeed its net saving for $j$ requests is at least
\[
  14.5+36\cdot 2^{-j}+9j-2(5)\ \ge\ 30 ,
\]
by substitution up to $j=2$ and by dropping the exponential
thereafter. A request from $Z$ to $Y$ is already excluded by
the latent omission.
\item At the four priority classes send $7.5$ for
$\mathcal B,\mathcal P$, $0.75$ for $\mathcal L$ and up to
$12$ for $\mathcal C$. At an opposite dispensable incidence
in class $X$ use $9.75$, and
use $9.75$ for the analogous demands in the multiple-addition
rules. These transfers require payment by the recipient
on activation of the specified contact on heads, with protection
on tails as well.
\item At an ordinary designation of $P,O$ or a short one of
$M$ the requester pays on activation on tails for $11$,
and the opposite end protects on heads. At a long designation
of $M$, draw a uniform integer from $1$ to $72$ independently
for each request. On heads an unpaired requester from $D'$
pays on activation for the first $36$ values, and a requester
from $Z$ or $G$ for the first $44$. The corresponding subsets
of heads have unconditional probabilities $9/29$ and $11/29$.
Before any saving for sole activation the costs are therefore
$72(36/72)/4=9$ and $72(44/72)/4=11$. In both cases $M$ takes
permission only on heads for the first $36$ values and protects
otherwise. For $Z,G$ both ends may thus pay on heads for values
$37$ to $44$.
At other individual heads
designations the requester likewise pays on the specified
random subset, spending at most $12$. All random subsets are
independent of vertex bits, enabling and priority choices.
The opposite end protects on the complementary event.
\end{enumerate}

For paired requests at $D'$ use Section~\ref{sec:tickets}.
A member with $J$ absent or marked counts as collective.
Its contribution of at most $14.5$ for the request and an
additional $11$ on tails for a marked $J$ fits. The rules with
a request from $G$ are given in Section~\ref{sec:late} and
cost at most $10.75$ at $D'$.

A member of $Z$ has $28$ units for its two short requests,
which have a common exterior red. The same rule works at a
member of $G$ having $C_0$ in Section~\ref{sec:late},
which has at least $28$ units. After grouping by common
red there is no other such requester on the opposite end
of either contact. If neither contact faces a request
from $D'$, the ordinary prices of at most $12$ each suffice.
If both do, buy the red on activation of either, at price
$43.5$, charging $10$ to each of those two members and
$23.5$ here.

Suppose just one faces a request from $D'$. Buy the red on
its activation, charging $10.75$ to $D'$ and $18.25$ here.
There remain $9.75$ units for the other contact. A regular
neighbor can protect it at that price. At an ordinary
designation of $P,O$ or a short designation of $M$, use
the prescribed tails payment, buying the red only on sole
activation of the second contact, at price $44/8=5.5$.
More generally for a designation receiving permission on a
prescribed subset of heads use the same sole-activation
rule there, at cost at most $12/2=6$.
In every remaining case the opposite protects the contact
on tails without a request. This includes the long demands
at $Y,\mathcal C$, dispensable incidences at $X$ and the
short demand of the large class in Section~\ref{sec:late}.
Make no request there and buy the red on sole activation
of the second contact on heads, at cost $72/8=9$.
Here a specified sole activation has probability $1/8$
because given agreement on the red, the two remaining
bits are independent and fair. Thus the total is at most $28$.

\paragraph{The restricted $D'$ transfer.}
Suppose the mixed payment at $D'$ has just one further use
at its base, an unconditional light use on heads. The request
budget drops to $10.75$. We check all larger prices. Against
a tails designation save $44/8$ by paying the common short edge
or red just once on joint activation of $A,J$ on tails.
The light use makes no claim there. Against an individual
heads designation at price at most $10.5$ no change is needed.
At a long designation of $M$ the rule for $D'$ already
costs only $9$.

For a request costing $12$ at the large class or $\mathcal C$,
let $J=abx$ with $ab$ single, $ax$ exterior and $bx$ the
released base. Denote the third vertex of the light use by
$c$. First suppose that $c$ is different from the extra vertex
$y$ of $A$, where $A=aby$ or $A=axy$. On heads on joint
activation of $A,J$ with the light use inactive, take their
common short demand or common red, in place of the base and
the separate payment for $A$. This saves $72/16=4.5$ by
independence of the fresh bit at $c$. At $\mathcal C$ the
substitution is needed only with one incoming request, so
the whole separate payment is available. At the large class
the sole basic contact on the short demand is being priced
individually, so the same saving applies. The discount also
works if that payment is split on an independent fraction
$12/18$ of heads, yielding at least three units. These savings
more than restore the required $1.25$.

If $c=y$, both edges $by,xy$ would be single in the
shared-red pattern, impossible for the light use.
In the same-demand pattern $by$ single and $ay$ exterior
would force $xy$ exterior, giving the exterior triangle $axy$.
Hence $ab,ay,xy$ are single edges and $ax,by$ are exterior.
Write $K=bxy$ for the light use and $E=axy$ for the second
basic contact on $ay$. This second contact excludes the
large class. At $\mathcal C$ with two or more incoming requests
use $10.75$ per request as in Section~\ref{sec:priority49}.

Suppose now that $A$ is the only incoming request at
$\mathcal C$. The light user at $xy$ is not a regular
single and makes no request for $E$. It must therefore
protect $E$ on heads without relying on the purchase of
$ay$ for $A$. On joint activation of $A,J$ the bits satisfy
$a=x\ne b=y$, so $K,E$ activate as well. Keep the purchase
protecting $E$. If it is $xy$, replace the two purchases
$ay,bx$ for $A$ and the base uses by $ab$ alone. If it is
$ax$, replace them by the edge $by$ alone. If it is $ay$, cancel the
duplicate payment for $A$. In every case all four contacts
remain protected. The saving is $72/8=9$ units.
This adjustment removes charges only from the sole request
at $\mathcal C$ and its own base with two uses. The payment
for $E$ remains available even if it serves several contacts.

These substitutions are simultaneous. In the last rule the
second basic contact is protected by the light user even when
the sole request happens to be active. The only cancelled
purchases at $\mathcal C$ are those made for its unique
request, and the cancelled base purchases protect only the two
specified uses. The payment protecting the second basic contact
is retained. The rules for the other groups of base uses
apply to disjoint sets of charges.

\section{At most one nonempty basic demand}\label{sec:x49}

We now treat the weak singles with at most one nonempty
basic list. Throughout this section a reserve means a
marked reserve.
Ignore a dispensable marked incidence with a single partner.
Its opposite incidence is nondispensable by Lemma~\ref{assign}
and cannot be regular by Lemma~\ref{guard}. Every other
permission to omit a payment on tails concerns a basic contact,
so the opposite incidence remains protected. If no basic
incidence is dispensable, the remaining lists have no
transversal. The two-vertex cover of Section~\ref{sec:release}
then costs at most $44$ on tails.

On heads only the basic contacts and the exterior base
contacts, called options, need protection. We will use that
a source cannot serve two demands of the same single. Its
base would force the same tip on the two demands, hence the
same red edge, impossible with the same base. On any two
demands each having a base contact, all base contacts together
use at most two red classes. Indeed by Lemma~\ref{two-book}
their classes on each demand are distinct, and a fixed base
contact on one demand can pair with at most one source on
the other. Thus if one demand has two classes, the other
has only classes from that pair.

Suppose first that all basic lists are empty. If just one
demand has options, take it when crossing on heads for $36$.
Otherwise at most four options occur, costing at most
$4(6.75)$ on heads.
Indeed two options of different classes on different demands
exclude any third class on the remaining demand, by the
three-base transversal test. If all options on two demands
share one red, a third option can neither repeat that red
nor pair with both sources. Each exterior red occurs on
at most two demands.

Suppose $f$ has the sole nonempty basic list, of length $m$,
and call the other demands $g,h$. First consider a base contact
on each of $g,h$, in two different red classes. Call the single
of type $X$. The contact sources are paired. There is no base
or spoke contact on $f$. A spoke would have to agree with both
classes. A base would either give a three-base transversal or
would have to pair with a source already paired with the other one.
All base contacts on $g,h$ thus belong to these two classes.
Every basic contact on $f$ outside them is dispensable,
and none in them can be dispensable since every certificate
needs both classes off $f$.

Write $b$ for the number of exterior options off $f$ and $u$
for the number of basic contacts on $f$ in the two classes.
Then $u\le2$ and $b+u\le4$, since a given exterior red occurs
on at most two demands. If there is no dispensable basic
incidence, then $m=u\in\{1,2\}$. Use the two-vertex cover
on tails. On heads take $f$ on activation of a basic contact
and use the light prices off $f$. The heads cost is at most
\[
   36(1-2^{-m})+6.75(4-m)\le40.5.
\]

Otherwise fix a dispensable basic contact $W$ on $f$.
No reserve can occur opposite an exterior option, since
it and the option would form a one-base transversal with $W$.

First suppose $b=0$. Take $f$ at every crossing in both
branches. Fix certifying bases of classes $K,L$ on $g,h$.
Any further contact on $g$ must have class $L$, by the
transversal test with $W$ and the base on $h$ and uniqueness
of its paired source. Similarly any further contact on $h$
has class $K$. If both receive further contacts, these are
themselves paired bases by the transversal test with $W$,
so at most four marks occur in all. Pay for each active
unpaid mark on tails at cost at most $5.5$.
Indeed, given activation, the remaining two block bits are
fresh, so the split is balanced with probability $1/4$.
Otherwise a uniformly chosen opposite pair misses the mark
with probability $2/3$. The cost is at most
$44(1/4)(3/4)(2/3)=5.5$. Otherwise take the longer demand (either
in a tie) whenever crossing on tails and the other on active
unpaid occurrences. In all cases $58+22+5.5\le86$ suffices.

Assume $b\ge1$. On tails take $f$ whenever crossing.
On heads take $f$ on activation of any of the $u$ basic
contacts in the two classes, or any of the $j$ additional
basic contacts for which an opposite single requests
protection for $9.75$ units. All remaining basic contacts
are dispensable and their opposite ends are treated below.
The net cost of $f$ is at most
\[
     22+36(1-2^{-u-j})-9.75j
        \le \begin{cases}
                  30.25 &u=0,\\
                  40 &u=1,\\
                  49 &u=2 .
              \end{cases}
\]
The activation tips are all distinct. The expression decreases
from $j=1$ onward, and from $j=0$ when $u>0$.

If both classes are exterior, no reserves occur on $g,h$.
For $b=2$ use two light prices on heads, and pay both off-$f$
options on activation on tails. This costs at most
$49+13.5+22<86$. For $b=4$ both options occur with the same
two reds on both demands. The tail cost is at most $44(5/8)$.
Indeed conditional on the bits of the three vertices of the
single, if both demands cross then both reds can be bought on
activation at conditional mean cost one. If just one crosses,
buy that demand on activation of either tip, with probability
$3/4$. The two crossing patterns have probabilities $1/4$
and $1/2$, giving $1/4+(1/2)(3/4)=5/8$. Thus
$30.25+27+44(5/8)<86$. For $b=3$ there are two exterior options on one demand
and one on the other. One red occurs on both demands.
On tails take the two demands on activation, with reference
cost $44(3/8+1/4)=27.5$. When both cross, the common tip
activates and the other tip does not, buy the common red
in place of the two payments. The probability is $1/16$
by the two crossing tests and two distinct tip bits.
Hence the tail cost outside $f$ is at most $24.75$.
Now $u\le1$, and we need only the three light prices
on heads, since
\[
 40+3(6.75)+24.75=85<86 .
\]

Now suppose just one class is exterior. If $b=2$, then
$u=0$, no reserves occur on $g,h$ and there are at most
two marked bases. The total is at most
$30.25+13.5+22+11<86$. If $b=1$, let $g$ have this option.
Then $u\le1$, and $h$ has no reserve so consists of a single
marked base. On tails take $g$ whenever crossing and pay
the marked base on active unpaid occurrences. The total
is at most $40+6.75+22+5.5<86$.

\paragraph{Protection of the other ends at type $X$.}
By Lemmas~\ref{assign} and~\ref{guard} the opposite incidence
of a dispensable basic contact is neither dispensable nor regular.
Lemma~\ref{lem:overlap-guard} excludes the long demands of $Y,M$
and forces a shared short red at the long demands of $K,U,U_2$.
Then $K$ protects the obligation, as does $U_2$ with all
additions marked. The case of an exterior addition at $U,U_2$
is excluded immediately after Lemma~\ref{lem:overlap-base-guard}.
The exclusions below rule out the priority demands of
$\mathcal B,\mathcal C,\mathcal L,\mathcal P$. The two
multiple-addition cases taking incoming transfers are excluded
by the argument for $x=y=2$ and Lemma~\ref{lem:multiple-high}.
The contact $R$ of Lemma~\ref{lem:shared-R} also has
nondispensable opposite incidence. The doubled and large
cases in Section~\ref{sec:late} exclude a dispensable opposite
at the contacts where they need the reduced prices.

Ordinary designations of $P,O$ and short ones of $M$
receive tails permission and protect on heads.
The remaining opposite ends either protect on heads already
or request protection for $9.75$ under
Sections~\ref{sec:overlap-multiple}--\ref{sec:overlap-third},
\ref{sec:dprices} and~\ref{sec:late}.
In particular the paired-red rule of Section~\ref{sec:dprices}
can protect a second short contact on heads for nine units
after paying on activation of the first.

\paragraph{Reduction to the four priority classes.}
Assume now that the single is not of type $X$. Thus no basic
incidence is dispensable. If neither $g$ nor $h$ has an exterior
option, spend at most $36$ on heads. If each has one then there
are just two, with the same red. No reserve on either can occur,
since this red misses $f$ and a reserve would complete a forbidden
one-base transversal. This gives type $\mathcal P$. If just $g$
has options and there are at least two, there is no full
contact on $h$. A marked base would have to pair with both
sources, and a reserve gives a transversal with any basic
contact on $f$ and an exterior option different from it.
These are types $\mathcal B$ with two and $\mathcal C$ with
at least three. In all three types there is no basic spoke
contact on $f$ by Lemma~\ref{two-book}.

If $g$ alone has options and there is just one, at most two
options can also occur on $f$. For $m\le2$ take $f$ on heads if any basic
contact or exterior option on $f$ is active, and use a light
price for the option on $g$. The cost is at most $36(1-2^{-4})+6.75<42$.
For $m\ge3$ the demand $h$ is empty in full by the
transversal argument. If there are at least two more base
contacts on $g$, this is type $\mathcal L$. Otherwise, since reserve
strong singles have already been treated, we are in the
few-mark case. Take $f$ whenever crossing, use one light
price on $g$ on heads and buy $g$ on tails only if needed.
By the few-mark calculation the cost is at most
$58+6.75+22-44/12<86$.

\subsection{The four classes with options}\label{sec:priority49}
We treat $\mathcal B,\mathcal C,\mathcal L,\mathcal P$.
On tails take $f$ whenever crossing. At $\mathcal B,\mathcal C,
\mathcal L$ take $g$ whenever crossing as well. At $\mathcal P$
buy the common red of the two options on activation of either,
at cost $16.5$.
Thus the heads budget is $42$
except for $\mathcal P$, where it is $47.5$. On heads pay each
exterior option outside $f$ at the light price $6.75$, except
at $\mathcal C$ with four or more options, where we take the
option demand at cost $36$.

\paragraph{Dispensable opposite incidences.}
At $\mathcal B,\mathcal C$ these are excluded by
Lemma~\ref{lem:overlap-base-guard}, whose first case also
applies at $\mathcal P$ to the option at $uv$ with tip $d$
outside $T$. We give the details for $\mathcal L$.
For the exchanges at $\mathcal L$ we use the convention of
Section~\ref{sec:PL}. All base contacts on $g$, including
the marked ones, are options for the exchange. Only the
unique exterior option needs payment on heads.
Write
\[
 S=ruv,\quad f=ru,\quad T=rwz,\quad W=ruw,
 \qquad H=rzp,\quad I=wzq,
\]
where $S\in\mathcal L$, $uw$ is exterior and $H,I$ certify
dispensability at $T$. They have opposite inputs at a common
target $P$. The target of any full base contact is ordinary.
Indeed a block meeting the single is excluded by the
proof of Lemma~\ref{structured}, and any remaining block can
freely omit the input. Rotating the source, attaching the contact
to the single and omitting any mark in a different block would
give a strict gain.

Among the at least three options of $S$ on $g$ retain at least
two disjoint from $W,H,I$. For $g=rv$ discard tip $p$. For
$g=uv$ discard $w$, since tip $z$ would give two loose edges on
$wz$ or a full contact on the empty $rv$. Here $p$ misses $u,v$ by the single edges $ru,rv$.
Every retained option can be used with at least one of $H,I$
as far as the two source rotations are concerned. At a common target its
input is neither of their inputs and lies on one of the
two pages there. If the target differs, both contacts work.
Using such a pair together with $W$ gives a strict gain unless
they have marks in the same block. Marks of the retained
options lie in different blocks, as do those of $H,I$.
Thus if every usable pair has such a conflict, two retained
options must each have target $P$ and share blocks with
different members of $\{H,I\}$.

A shared block avoiding $r$ must contain some edge
of $\{uw,uz,vw,vz\}$. Only $vz$ is possible, since $uw$ is
exterior, and $uz,vw$ cannot be loose by the single edges
$wz,uv$. Thus two shared blocks require one through $r$.
Both marks in this block meet $r$. Retain the face opposite
$r$, losing one point, and an avoiding page in $P$ at cost
one. The corresponding two contacts together with $W$ still
give a strict gain. This proves the exclusion.

\paragraph{The other long demands.}
Return to $S=ruv$ in any of the four priority classes,
with $f=ru$, $T=rwz$, $W=ruw$ and $uw$ exterior.
A common contact $W$ on the long demand of $Y$ is impossible
by the fan exclusion, using at $\mathcal L$ a marked option
if necessary. At the long edges of $K,M,U,U_2$ take a basic
short spoke with different red from $W$ when available. In
$K$ we need only consider non-obligations and at $M$ a short
spoke always has a different red. As in the proof of
Lemma~\ref{merged}, the input of an option disjoint from
the short contact and $W$ cannot be the short spoke itself,
and must be on its opposite page. That input check uses only
that $S$ has no basic spoke contact on any demand and no basic
contact off $f$. The short tip lies outside $S$ by the same
proof. Thus at $\mathcal C,\mathcal L,\mathcal P$ the two
available options in the priority exclusion give a contradiction.
At $\mathcal B$ at least one option is discarded.
On $uv$ the discarded tip $w$ gives red $uw$.
On $rv$ a discarded tip $t$ must be common to the option and
a short spoke contact on $rz$. Then $rt$ is exterior since
it is a base or exterior in the option and a spoke or
exterior in the short contact. The latter never happens at $M$, since the
short red there misses the long edge.

If the only short spoke has the red of $W$, then $K$ always
protects it, as do the members of $U_2$ with all additions
marked. At $U,U_2$ with an exterior addition the corresponding
adjacency is excluded except at $\mathcal B$, where an option
must again have the red of $W$. Indeed use the exceptional
adjacency in Lemma~\ref{merged} and the two other priority
exclusions. At $\mathcal B$ any adjacency to $U,U_2$ requiring
a split uses such an option red also in the nonexceptional
case. A member of $K$ with a marked addition and a
non-obligation cannot be adjacent here. Lemma~\ref{merged}
would require its sole addition to have exterior red.
Thus only an original $K$ costs one unit to require full
protection, and among its still eligible singleton groups
all short reds are distinct.

\paragraph{Regular neighbors.}
Apply Lemma~\ref{lem:base-opposite-constraint} at a basic
contact $W$ with a regular neighbor, always considering
enabled neighbors only. The ordinary choices in question
avoid the supplement. A fixed neighbor gives at most one
such contact on $f$. Otherwise the two exterior edges
at the tip outside that neighbor would make a triangle
with its third single edge. At $\mathcal C$ with four or more
options none is possible, while with three any such $W$
uses an option red. At $\mathcal L$ at most one uses the
exterior option red. All others have to use one of the
two spokes on the page opposite that input. The dual mass
on each spoke is at most one, so the expected number
of these enabled neighbors is at most four, giving at
most five including the shared-red possibility.
At $\mathcal P$ neither option red can be the red of $W$.
A choice uses one of two spokes in each of two fixed pages.
If the targets coincide, the inputs are disjoint, hence
opposite, so this would require two spokes from the same
book. Otherwise each pair of spokes determines an unused
edge, hence at most one neighbor. This gives at most four.

At $\mathcal B$ consider just contacts whose red is neither
option red. The same pair argument gives at most one
such neighbor if both of the prescribed pages already
contain an input, since those inputs are in the supplement.
In all cases there are at most two.
Indeed the two pages share at most one vertex by disjoint
support edges. There are at most two possible pairs unless
this vertex is the tip on each page. Then the possible unused
edges join the two base pairs of the targets, forming a
$K_{2,2}$. Both targets miss both ends of the option demand,
as shown before Lemma~\ref{merged}. Hence at most one end of
$f=ru$ belongs to these two pairs.

If neither belongs, three edges would include a path of length
three. In the corresponding singles the third vertices
alternate $r,u$ by edge-disjointness. Neither endpoint of
the middle edge can have an exterior edge to the other end
of $f$, by the two outer singles. This precludes the contact
to $f$. If one end belongs, write the base pairs as
$\{r,c\}$ and $\{i,j\}$. The unused edges $ri,ci$ cannot
both occur. A single on $ci$ cannot contain $r$, since
$rc$ is a book base. It must therefore contain $u$, but
then neither $rc$ nor $ri$ is exterior to permit the
contact. The same holds with $j$, proving the bound.

\paragraph{Prices at $\mathcal P,\mathcal L,\mathcal C$.}
Fix all incoming requests to these priority demands from the
lists before sampling the enabled set, priorities or vertex bits.
Ordinary individual designations at $O,P$ and short ones at $M$
receive tails permission and protect on heads. The transfers
for basic designations in Sections~\ref{sec:overlap-multiple},
\ref{sec:overlap-third}, \ref{sec:dprices} and~\ref{sec:late}
apply at the stated rates. The two multiple-addition cases
taking incoming transfers on the opposite demand cannot occur
by the argument for $x=y=2$ and Lemma~\ref{lem:multiple-high}.
The contact $R$ of Lemma~\ref{lem:shared-R} allows only the
shared split with $\mathcal B$ among the four priority demands.
All other basic contacts outside the priority comparisons
and regular requests are protected at the opposite end. At
$\mathcal P$ or $\mathcal L$ with an incoming request take
$f$ on every crossing on heads. In fact, without any request
protection expenses, $36+13.5-7.5\le47.5$ and
$36+6.75-0.75=42$ respectively. With no request require all
enabled regular neighbors to protect on heads at $4$
each, by Lemma~\ref{lem:overlap-regular}. At $\mathcal P$ there are no priority adjacencies
left, and $13.5+4(4)<47.5$. At $\mathcal L$ only
one possible matching edge to another $\mathcal L$ remains.
Use a fair priority comparison to select the paying end
and pay there only on activation, averaging at most nine
units per member. This gives $6.75+5(4)+9<42$.
No option on $f$ occurs at either class, by the three
base contacts on $g$ at $\mathcal L$ and the two bases
with red missing $f$ at $\mathcal P$.

At $\mathcal C$ there is no other priority adjacency and
no book contact at $f$. With $j$ incoming requests take
$f$ on heads on activation of any of them. With three
options, require the at most three enabled regular neighbors
to protect on heads. A transfer of $9.75$ from each requester
suffices since
\[
       3(6.75)+3(4)+36(1-2^{-j})-9.75j\le 40.5.
\]
For four or more options there are no enabled regular neighbors.
The net charge on heads with the usual $12$ per request is
\[
            36+36(1-2^{-j})-12j\le42 .
\]
Both expressions decrease from $j=1$ onward. In this last case
$10.75$ suffices per request when $j\ge2$, as the net charge
is $41.5$ at $j=2$ and decreases thereafter. For $j=1$ and a
restricted transfer from $D'$ use the joint payment in
Section~\ref{sec:dprices}.

\paragraph{The two-option class $\mathcal B$.}
For an incoming request use $36+2(6.75)-7.5=42$, prepaying
$f$ and using no other transfers. Otherwise write $x$ for
the number of exterior bases at $f$. Each repeats one
option red and is paired with the source of the other
option. At contacts using option reds there can therefore
be at most $2-x$ other duties. Among these let $y$ count
the duties split by priorities, and require opposite protection
at cost at most $4$ for each remaining duty. Besides
the adjacencies to $U,U_2,M$ or another $\mathcal B$,
this permits the split specified in the multiple-addition
rules, which likewise uses an option red. The remaining
duties include enabled regular neighbors and the possible
unit transfers to singleton groups of $K$.

Among contacts with neither option red, let $z$ count the
matching neighbors of $\mathcal B$ requiring a priority
split. Then $z\le1$ by Lemma~\ref{merged}. If $z=1$,
each of the two option inputs at our single conflicts with
an input from the matching neighbor, by the distinct-tip
choices in that proof. Consequently both prescribed
opposite pages already contain inputs. The number of
regular neighbors with neither red is therefore at most
$2-z$. At most two eligible
singleton groups of $K$ with neither red need one unit
each, by the two possible short reds just proved.

Use $6.75$ for each of the $x$ options at $f$ and buy
$f$ also on activation of any nonpermitted contact among
the $y+z$ splits. Require each enabled regular neighbor
to protect the corresponding contact on heads at cost $4$,
and prepay the eligible groups of $K$ as above. Given a crossing, the tip tests are
independent, and conditional on the active subset the
chance of permission for all is at least the product
of the individual probabilities. Writing $k=y+z\le 3-x$, the net heads charge is at most
\[
   6.75(2+x)+4(4-x-k)+2+36\bigl(1-(3/4)^k\bigr).
\]
For fixed $x$ this increases through $k=3$, since the
increment for $k=0,1,2$ is $9(3/4)^k-4>0$. At $k=3-x$
the bounds for $x=0,1,2$ are $40.3125,42,42$, respectively.
This completes the comparison at the four priority classes.

\section{The remaining short basic lists}
\label{sec:late}
We use scaled weighted prices, so the allowance per single is $86$,
the price multipliers on heads and tails are $72$ and $44$, and
a latent omission earns $44$. The demand rules below keep the
same priorities and activation decisions as the preceding
constructions. A short requester can be required to pay on a
specified subset of heads. An individual designation receives
permission to omit a payment on a specified branch.

For clarity, the following are the prices used here.
A request at a regular demand costs at most $9.75$ in both
branches or $5$ on heads alone. At $K,U$ protection costs
at most $1+11/3,8.5$ respectively. Against $Y,\mathcal C$
we allow $12$ for full protection. Against
$\mathcal B,\mathcal P,\mathcal L$ we use at most $7.5$.
Here $P$ without a calligraphic letter denotes the class with
two individual designations and a protected long demand.
For a dispensable incidence in the transversal class $X$
we allow up to $10.75$ on heads with the stipulated protection on tails.
The two later cases with the smallest prices will exclude that
adjacency. For multiple-addition members use the ordinary priority
splits and incoming request prices of
Section~\ref{sec:overlap-multiple}. We use the mixed prices
$6.75$ per light option, $5$ per heads-only conditional
option with a short spoke, and $14$ per $G$ requirement defined
below.

\paragraph{Three nonempty lists of basic length one.}
A full purchase on activation costs $29$, a full purchase
on crossing costs $58$, and the correction budget is $86$ per
weak single. Write the single as $axy$, with basic tips $u,u,v$
on $ax,ay,xy$ respectively. Such equal tips exist by the absence
of a basic transversal. They cannot all be equal. The two contacts
at $u$ have common red $au$. If neither short list grows in full,
use the class of two designated basic contacts with single partners
when both partners at $u$ are singles. If a partner is a spoke
and neither short list grows, the long list has
no exterior base contact, by the two-book lemma since $au$ misses
$xy$. Protecting the paired red on activation of either short
contact and the long demand on activation on heads, whenever
crossing on tails, costs at most $116(3/8+(1-q)/4+q/2)<86$.
This is class $I$.

Suppose a short list grows. By the transversal test with the
other two basic contacts, every addition there has the class
of $xyv$. Thus the only addition on either short list is, say,
$J=axv$ on the released base $av$, sharing the exterior red
$xv$ with $xyv$. Indeed a tip cannot occur three times.
Each further contact $C_0$ on $xy$ gives a transversal with
$J,ayu$, so is on a base paired with $av$ and there is at most
one such $C_0$. The partner at $ayu$ is a single by the two-book
lemma with $J$. If $C_0$ exists the same holds at $axu$, using
$C_0$. The members with a growing short list form class
$G$, whether or not $C_0$ exists.

Without $C_0$ take $xv$ when either $J$ or $xyv$ is active,
at cost $43.5$. No ticket is needed in this case.
With $C_0=xyw$ protect the long demand on activation at cost
$43.5$. If $C_0$ uses a mark, ignore it on heads, lowering the
bound to $34.5$. On sole activation of $xyv$ on the long demand,
pay $xv$ in place of $xy$. Require payment of $av$ on activation
of $J$ except when $xyv$ is active and $C_0$ is inactive.
The mixed ticket calculation gives price $14$ for this requirement.

\paragraph{Basic short contacts at $G$.}
The remaining budget is $42.5$ without $C_0$, and $28.5$ with
$C_0$, increased to $37.5$ if $C_0$ uses a mark.
Include $G$ together with $Z$ when grouping by the paired red.
If a group has two or more members, buy the red on activation
of any of their paired basic contacts. For two members the mean
cost is at most $116(15/64)<28$ per member, since conditional
on the two bits agreeing at most four other bits are tested
and all can be inactive with probability at least $1/16$.
For more members the bound is $58/3$ per member. Such members
make no requests and protect all their basic incidences.
Retain the rules for ungrouped $Z$. A common short basic
contact between members in this grouping would have the same
paired red, so it cannot occur between two ungrouped members.

At an ungrouped $G$ without $C_0$ pay $au$ when $axu$ is
active, costing $29$. Treat $ayu$ as a request, using the
ordinary rules against long demands, regular demands and
individual designations at cost at most $12$. Opposite a
$D'$ request, buy $au$ also on sole activation of $ayu$,
costing $14.5$ more. Charge $4$ of this to $D'$ and $10.5$
here. This fits the remaining $13.5$, with the opposite
$D'$ an unpaired requester.

At an ungrouped $G$ with $C_0$, both short basic contacts are
requests and the paired-red rule of Section~\ref{sec:dprices}
costs at most $28$, which suffices even when $C_0$ is exterior.

\subsection{Two basic singleton lists and one empty list}
Write $f,g,h$ for the two singleton demands and the empty demand,
respectively. An option means an exterior base contact. A marked contact
is any full contact whose red lies in a block. Prices are in the
scaled units with total allowance $86$, head and tail multipliers
$72$ and $44$, respectively. A light ticket means the price $6.75$
for an option on heads. Every such use below is on an initially
empty demand or a demand whose only basic contact has a
single partner. In particular no added light user can issue
a reciprocal short-spoke test. Every marked incidence discarded
on tails is dispensable. Its opposite is nondispensable by
Lemma~\ref{assign}, cannot be regular by Lemma~\ref{guard}, and
remains protected since permissions on tails concern only basic
contacts.

We use repeatedly that a released base occurs at most once at a
fixed single. Otherwise the two loose edges to its outside
endpoint form a triangle with the remaining edge of the single.
Consequently the unique paired source of a given source can
supply at most one further contact there.

\paragraph{Two exclusions for single partners.}
We first record the geometry that supports the payment rules.
Let $S=ruv$ meet $T=rwz$ in a basic contact $W=ruw$ with
exterior $uw$. Suppose $S$ has at least three options on a
short demand $l=rv$ or $uv$ and no basic contact on the other
short demand. Here we allow the one basic contact on $l$ itself.
Then at $T$ a basic spoke contact or an option $B$ on another
demand must use the red of $W$.

To prove this suppose the red differs, and write $d$ for the
tip of $B$. On $rz$ this tip is outside $S$ by the single edges
$ru,rv$. On $wz$ tip $u$ repeats the red of $W$. Tip $v$ there
requires $vz$ exterior, since $vw$ cannot be exterior beside
$uw$ on $uv$. It then gives a basic contact $rvz$, so it is
possible only when $l=rv$.

At $rv$ the option tips are outside $T$. If $B$ is on $rz$
discard the option of tip $d$, if any. At $uv$ discard tip $w$.
Tip $z$ is unavailable since $uz$ cannot be exterior beside
$uw$ on $wz$ and exterior $vz$ would give a basic contact
$rvz$ on the empty short demand. Thus at most one option is
discarded and all others avoid $W,B$ in edges, including the
case of $B$ on $wz$ with tip $v$ when $l=rv$.

When $B$ uses a base, at most one remaining option can have
an input conflicting with its input. This follows from the
vertex-disjointness of the option inputs on $l$. The same
argument for a spoke $ed$ of $B$ excludes at most one option
on the opposite page of its book, but we must also consider
an option with input $ed$. Let its base endpoint on $l$ be $i$.
Then $ie,id$ are spokes. Neither $d$ nor $e$ lies in $S$.
The following checks show that when an option has this input
we need not discard any option for a common edge.
\begin{itemize}
\item If $e=w$ then $i=v$, by $rw$ single and $uw$ exterior.
The spoke $vw$ gives the basic contact $uvw$, so $l=uv$.
Tip $w$ there cannot give an option, since $vw$ is a spoke.
\item If $e=z$ on $rz$, then $rd$ is exterior
and $i\ne r$. The spoke $id$ gives the basic contact $ird$.
For $i=v$ this forces $l=rv$ and rules out an option at $d$.
For $i=u$ the demand $ru$ would have a basic spoke contact,
which is impossible by the two-book lemma with the three
options on $l$.
\item If $e=z$ on $wz$, then $wd$ is exterior and $i\ne r,u$.
Indeed $rz$ is single, and $ud$ cannot be a spoke beside
$uw,wd$. Thus $i=v$. But $W,B,rvz$ already replace $S,T$ at
a gain after freeing the two spokes $zd,vz$ in target and
source.
\end{itemize}
This leaves a usable option even when its two alternatives
are forbidden by the input itself and the opposite page.
Taking $W,B$ and the usable option gives three new singles for
a loss of the two old ones and at most two further points
on books, a contradiction. For a spoke in a rotating source
keep the avoiding rotated face. For two sources, even if one
is a target its rotated face avoiding the incoming input
suffices.

The second exclusion concerns \emph{doubled options}. Suppose
$S=axy$ has options of common reds $au,av$ on both $ax,ay$,
using bases $xu,xv,yu,yv$. For any basic contact $W$ to a single
$T$, a basic spoke contact or an option $B$ at $T$ on a different
demand must again have the red of $W$. Indeed, $u,v$ cannot
lie in $T$ because each is joined to the shared vertex of
$S,T$ by a base or an exterior edge. Take the two options on
a demand different from that of $W$, say $ax$. The inputs
from $xu,xv$ have distinct targets, since those from $xu,yv$
are opposite, those from $xv,yu$ are opposite, and $xu,xv$
have disjoint inputs. In one target the only edge disjoint
from an input is its opposite. Both targets miss $S,u,v$ because
their vertices are exactly the endpoints of an opposite pair
of inputs, which avoid $S$, and for each source its target
avoids its base endpoints.

Assume $B$ has different red from $W$. Without a shared red
or base with either option, at most one target causes a
conflict. If $B$ uses the base $xu$ its target is different
from that of $xv$, and its red cannot be $av$ since $u$
lies outside $T$. If $B$ uses red $au$, it has tip $u$.
A spoke through $u$ misses the other target altogether.
A base through $u$ has input vertex-disjoint from the input
of $yu$, since the sources share $u$ and have disjoint
spokes. Here the source cannot itself be $yu$, because
$a\in T$ and $y\notin T$. Its input thus cannot conflict
with the input from $xv$, since each conflicting input
meets the input of $yu$. Interchange $u,v$ for the other cases.
Using a remaining option gives the same gain as above.

Neither of the preceding two configurations permits a
dispensable opposite incidence at $W$. For three options
this is Lemma~\ref{lem:overlap-base-guard}, since in our
applications the other short demand is empty in basic.
For doubled options apply its underlying exchange. In the
notation $S=ruv,T=rwz$, choose one of the two options on
a demand other than $ru$. Its tip is outside $T$. On $rv$
avoid the tip of the certifying base contact on $rz$ at $T$.
On $uv$ either option works. The chosen option is disjoint
from $W$ and the two certifying base contacts, a contradiction.

\paragraph{Head payments for basic contacts.}
We specify when to use the following prices at a basic contact
$W$ with a single partner. The endpoint invoking a price always
protects $W$ on tails. Against a request the other end may pay
$W$ on a random subset of heads, with its share of the cost
specified in advance. Such subsets are independent of enabling, page decisions,
priorities and the vertex bits. For ordinary fair splits of
heads between two individual designations use the common
priorities from the multiple-addition rules. The full heads cost
of $W$ on activation is $18$. A direct split into charges $c$ and
$18-c$ means that on activation the first end pays on a fraction
$c/18$ of heads and the second pays on the complementary fraction.
Use this also when one end is a short requester, subject to the
sole-activation savings of Section~\ref{sec:dprices}.
\begin{enumerate}
\item A standard price of $9$ suffices whenever a different
demand at the invoking endpoint has an option or a basic
spoke contact with red different from $W$, subject to the
dispensability price specified below. The two-spoke exclusion rules out $Y$ and the first
exclusion above rules out $\mathcal C$ and the analogous large class
below. Against a regular demand, $K$, a long priority demand
of $\mathcal B,\mathcal P,\mathcal L$, or $U$ use the respective
protection prices at most $5,1+11/3,7.5,8.5$. Against a
request from $D',Z$ or $G$ ask the requester to spend $9$ on
heads. Opposite the individual designations at $P,O$ and short
designations at $M$, receive heads permission and give tails.
Opposite a long designation at $M$ or $U_2$, an individual
multiple-addition designation (including $R$ of
Lemma~\ref{lem:shared-R}), or another standard or relaxed
price, split heads permission by priorities. Both ends protect
on tails. The demands accepting $9.75$ under the $x=y=2$ rule
or by Lemma~\ref{lem:multiple-high} are excluded by their
respective different-red exclusions.
Opposite a dispensable incidence allow up to $10.75$ at $X$,
or $9.75$ on $f$ in Section~\ref{sec:overlap-third}, in place
of $9$. We record the
few cases needing the smaller price below. Already
protected incidences cost nothing.
\item A relaxed price of $12$ permits the same rules even
without the different option on another demand. Here a long
demand at $\mathcal C,Y$ may charge up to $12$. The multiple-addition demands requiring
$9.75$ and a dispensable opposite at $X$ requiring at most
$10.75$ both fit. An opposite doubled price uses $7.5$ there and
$10.5$ here. An opposite large
class from below receives protection on heads, using at most
$12$ here and at most $6$ there.
\item At doubled options the price may drop to $7.5$ per
basic contact. Indeed the second exclusion rules out a partner
with a different option or spoke red on another demand. In
particular the long demands of $M,Y$ and $U$ cannot occur.
At $M,Y$ the short spoke red misses the long demand. At $U$
if the short spoke red is that of $W$, then the exterior
addition lies on the same short demand and has different red.
At $U_2$ the short red must equal the red of $W$ and both
additions must be marked, so use the unconditional protection
in that case. A standard price justified by a different option or spoke,
the large class, and another doubled class are excluded. For the
last statement, at a doubled class the two options on the
other demand cannot both share the red of $W$.
For a request from $D',Z,G$, have the requester pay $10.5$
instead of $9$ on heads. With
another request facing $D'$ at $Z$ or $G$, the paired red
is already bought when that other request is active. Thus
the whole head protection costs at most $9$ more there, by
sole activation. In all cases the requester's budget fits.
At a relaxed price split activation costs $7.5$ here and
$10.5$ there. Against an ordinary multiple-addition designation
use the same split. The latter has the allowance $12$, since
no option of a different red occurs on another demand.
Indeed the smaller individual allowances in the multiple-addition
cases all have such an option. This includes $R$ by the
option $H$, and the contact $B$ in the one-exterior-option
case with a short spoke by the option on $g$.
The same exclusions as for the standard price rule out the
$x=y=2$ and Lemma~\ref{lem:multiple-high} recipients.
We have also excluded dispensable opposite incidences.
The other allowed prices above are at most $7.5$.
\end{enumerate}

\paragraph{The large class.}
Suppose $g$ has its one basic contact $W$ with a single partner,
$f$ has $i\ge3$ exterior options and a single basic contact,
and $h$ stays empty. Protect $f,g$ whenever crossing on tails.
On heads protect $f$ whenever crossing and allow $6$ for $W$.
The total is at most $44+36+6=86$.

At $W$ the first exclusion rules out any option or basic spoke
of different red on another demand of the partner. This excludes
other large, doubled or standard prices, long demands at $M,Y,U$,
and the priority classes with at least two exterior options.
In $\mathcal P$ the common option red misses the long demand,
so it cannot be the red of $W$.
For $K$, regular demands and $\mathcal L$ use their prices
at most $1+11/3,5,0.75$ respectively. The $\mathcal L$
price follows by protecting its long demand always for $36$
on heads, with just $6.75$ for its one exterior option.
As before $U_2$ has both additions marked and already protects
$W$. Opposite $P,O$ or a short designation of $M$ receive
heads permission. Opposite a relaxed price use $6$ here,
$12$ there. Against an ordinary multiple-addition designation
use the same split. Its $12$ allowance is available by the
same reasoning as in the doubled case. As there, a multiple-addition
recipient at $9.75$ is excluded by its different-red condition
or by the exclusion of a dispensable opposite.

For a request from $D'$ use a payment of $12$ on heads,
with the restricted-transfer rule of Section~\ref{sec:dprices}.
Only the distinct-extra-vertex case of that rule is needed,
since there is just one basic contact on $g$.
For $Z$ or $G$, protect the contact on tails as above.
If a request arrives on heads, use the transfer of $12$
or an equivalent split of the heads payment. When the
requester's other short contact faces a $D'$ request,
the paired-red rule in Section~\ref{sec:dprices} protects
this contact on all heads without any transfer.

\paragraph{When the third list stays empty.}
Let $i\ge j$ be the numbers of exterior options on $f,g$,
respectively. Use at most $44$ on tails by buying both demands
whenever crossing.
\begin{itemize}
\item For $i=0$ use $36$ on heads.
\item Suppose $i=1,j=0$. If the basic contact on $g$ has
a single partner, give it the relaxed price and use $27$ on $f$.
Otherwise the spoke contact on $g$ shares the red of the
option on $f$. The basic contact on $f$ has a single partner.
Indeed write $f=xz,g=yz$, the spoke as $yu$, the exterior edge
as $zu$, and the base as $xu$. A different basic spoke contact
on $f$ would need the opposite page in the book of $yu$.
A spoke at $z$ is impossible since $yz$ single would make
$y,z$ the tips and $zu$ a spoke. Likewise a spoke at $x$
would make $x,y$ the tips and $xu$ a spoke.

On heads pay the spoke contact by its red and pay the basic
contact on $f$ on activation, at total cost $36$. The option
on $f$ then needs only the conditional price $5$ with the
spoke contact inactive, exactly the shared-red conditional
test. Its own demand has a basic contact with single partner,
so the third vertex $z$ of this use cannot be the extra vertex
of another short-spoke test.
The extra test bit is at $y$, which has a single edge to $x$
and a spoke to $u$, so is no other third at this base. This
is a heads-only conditional user with no reciprocal pair.
\item For $i\ge2,j=0$ the basic contact on $g$ has a single
partner by the two-book lemma. Use the large rule when $i\ge3$.
For $i=2$ pay $31.5$ on $f$ and use the standard price $9$
on $g$. Lemma~\ref{lem:overlap-base-guard} excludes a
dispensable opposite by the two exterior options and the
empty basic list on $h$.
\item If $i=j=1$ and the options have different classes, at
least one basic contact has a single partner. If both were
spokes, they would share the opposite option reds. The old
spokes would be $xu,yv$ on $f=xz,g=yz$, with new bases $yu,xv$.
The old tips are different, and the spokes must be on opposite
pages of one book, which would make $x,y$ its tips and the
bases $yu,xv$ spokes. If the two option classes coincide,
both basic partners are singles by the two-book lemma.

With two single partners take two light tickets and two
standard prices. Each option on the opposite demand has red
different from the basic contact in question, except possibly
when that basic contact shares the opposite option red.
In that event use the relaxed price there. The total head cost is at most
$2(12)+2(6.75)=37.5$.

With one spoke partner, let $B$ be its basic contact on $g$
and $A$ the other basic contact, on $f$. The option $J$ on
$f$ shares the red of $B$. Let $K_0$ be the option on $g$.
Use the two conditional tickets for $J,K_0$ on heads when $B$
is inactive, at cost $2(5)$. The first is the shared-red
test as above. The second is on the same demand as its unique
basic spoke, so has precisely the ordinary conditional test,
including the possibility of reciprocity with a conditional
user of its base. Both tickets here are heads-only.

Pay $18$ for $B$ on heads and use the standard permission
rules on $A$, since the different spoke red of $B$ excludes $Y$
and the large classes just as a different exterior option does.
No dispensable opposite is possible by
Lemma~\ref{lem:overlap-guard}, since $B$ is the only basic
spoke contact off $f$ and its red differs from the red of $A$.
If $B$ is active, buy the edge on $g$ when $K_0$ is active
and the red of $B$ otherwise. The only possible extra payment
is when $B,J,K_0$ are all active and $f$ is unpaid. Joint
activation of the three requires both demands crossing, the
tip of $B$ at its prescribed bit and then an independent bit
at the tip of $K_0$. Thus its head cost is $72/16=4.5$.
Thus $10+18+9+4.5<42$ suffices.
\item If $i\ge2,j\ge1$, the two-book lemma forces $i=2$
and every option class on $g$ occurs among the two options on $f$.
Both old partners are singles since a spoke on $g$ cannot share
both classes, and a spoke on $f$ would share a class already
present there as an option. For $j=1$ the option on $g$ has
a red absent from the basic contact on $f$, and at least one
of the two options on $f$ differs in red from the basic contact
on $g$. Use three light tickets and two standard prices, costing
at most $2(10.75)+3(6.75)=41.75$. For $j=2$ use four
light tickets and the doubled prices at total cost $42$.
\end{itemize}

\paragraph{When the old tips differ and $h$ grows.}
Every addition on $h$ is a base at an old tip, sharing the
old exterior red, by the transversal test. With two such
bases neither other demand grows. Indeed an exterior class
shared with one would occur three times or repeat a tip on
its own demand, another base would have to pair with both,
and a marked reserve makes a forbidden transversal. Both
old partners are singles. Pay two light tickets on $h$,
one basic activation and one standard price
on heads, and the two shared reds on tails. This costs at
most $2(6.75)+18+10.75+33$.

Suppose the only addition on $h$ shares the basic red of $f$.
The basic contact on $g$ has a single partner. Suppose first
that $f$ does not grow. If its basic partner is a single,
use $D'$ with $g$ as the protected demand, the basic contact
on $f$ as the request $A$ and the addition on $h$ as $J$.
The crossing payment in Section~\ref{sec:dprices} applies
regardless of the length of the protected list.
If the basic partner on $f$ is a spoke,
no base occurs on $g$, since it would have to share the red
of the spoke contact on $f$, which misses $g$. Pay the shared
red on activation at cost $43.5$, and $g$ on activation on
heads and whenever crossing on tails at cost $18+22$.

If $f$ grows, each addition is a base, either sharing the
basic red of $g$, or paired with the base on $h$ by the
transversal test. There is at most one such addition, since
a sharing base too must be paired with the base on $h$.
Call the addition $Q$. No base can occur on $g$, since
the old class on $h$ misses $g$ and its source is already
paired with the source of $Q$. Any further mark at $g$ is
dispensable by the transversal with both bases unless it
has the class of $Q$. If $Q$ is exterior, use one light
ticket on $h$, $27$ on $f$ and the standard price at most $10.75$ on $g$,
whose opposite option on $h$ has a different red. The tail
cost is at most $16.5+11+11$ by the three list lengths.
If $Q$ is marked, the basic contact on $g$ is dispensable,
as it gives a transversal with the two bases. Thus it
cannot face another dispensable incidence and the standard
price there is at most $9$. Pay the whole block class on tails for
$22$, and the shared exterior red on $f,h$ for $43.5$
over both branches. Pay the basic contact on $g$ on
activation on tails, and at standard price on heads.
This costs at most $22+43.5+11+9<86$.

\paragraph{When the old tips agree and $h$ grows.}
Write the basic contacts as $xzu,yzu$, sharing $zu$, with
$h=xy$. If an exterior option occurs on $h$, both basic
partners are singles. Without any growth on $f,g$ use class
$P$ with $h$ protected and the contacts on $f,g$ designated.
Otherwise every addition on $f,g$ is a base, either
sharing the class of that option or paired with its source.
There is at most one of each in all, and if both occur they
lie on the same demand, since otherwise the shared base
would also need to pair with the already paired source.
Thus say $g$ is unchanged and $f$ has at most three full
contacts. Every contact on $h$ outside the class of a fixed
addition on $f$ must be the unique mate of that addition,
by the transversal with the basic contact on $g$.

Let $k$ be the number of exterior options on $h,f$ together.
Use one light ticket per option and two standard prices on
heads. For $k=1$ the total cost is at most
$6.75+2(10.75)+22+19.25+11<86$, using activation of the known
lists on tails. For $k=2$ at least one of the two options
is on $f$, since otherwise each addition on $f$ would be
a marked base paired with two sources. An exterior option
on $f$ permits at most two contacts on $h$, one of its own
class and one on its unique paired source. The resulting
cost $2(6.75)+2(10.75)+16.5+19.25+11$ is below $86$.
For $k=3$ there are no marks on $h,f$, since
multiple exterior options on one demand exclude marks on
the other by the preceding transversal, and one exterior
option on the other demand allows at most its own class and
its unique mate. The two lengths on $h,f$ are at most two
and three in some order, and more precisely the total number
of contacts over all three demands is five. Activation of the
three lists therefore costs at most $19.25+11+11$ or
$16.5+16.5+11$ on tails. Either bound suffices since
$3(6.75)+2(10.75)+44<86$.
For $k=4$ both demands use the same pair of option reds.
Use the doubled price $7.5$ in place of $9$. On tails the
lists have lengths $3,2,1$. Pay for each list on activation
with two substitutions. On joint activation of the basic
pair with both options on $f$ inactive, pay the basic red
instead of the two edges $f,g$. Also when $f,h$ both cross,
the basic contact on $f$ is inactive and exactly one common
option red activates, pay just that red instead of $f,h$.
These disjoint events have probabilities $1/32$ and $1/16$,
respectively. The total cost is at most
\[
      4(6.75)+15+19.25+16.5+11-44(3/32)<86.
\]

If $h$ grows only by marks, consider first an exterior option
on $f$ or $g$. Every contact on $h$ must be the unique paired
base to that option, by using the opposite old contact. Hence
there is just one exterior option in all, and every further
mark on $f,g$ is in the class of that marked base. Both old
partners are singles. On heads pay the paired red on activation
and use a light ticket for the exterior option. On tails pay
for the paired red, the exterior option on activation, and
the single marked class. The bound is
$27+6.75+16.5+11+22<86$.

Finally suppose no exterior option occurs. The heads cost is
$27$. If there is no transversal the tail cost is at most
$44$ by the ordinary Hall rule. Otherwise a transversal must
have bases on $h$ and, say, $f$. Indeed if its bases were on
$f,g$, the contact on $h$ would have to share a class with
one of them, by the transversal test with an old basic
contact. Let the two bases be of classes $K,L$, respectively.
Every other mark on $h$ has class $L$, every other mark on $f$
has class $K$, and every mark on $g$ has class $K$ by using
the opposite old contact and the uniqueness of each mate.
If both classes occur more than twice, there is an additional
mark of class $L$ on $h$. A marked contact on $g$ of class $K$ would
then form a transversal with it and the basic contact on $f$.
This would force these two new marks to be paired bases, but
the base on $g$ would also have to pair with the original one
on $f$. Thus there is no mark on $g$. In this case additional
marks on $h,f$ must themselves be bases by taking a transversal
with the basic contact on $g$. At most one such mark occurs
on each. Consequently some class has at most two marks.
Pay this class by individual unpaid marks on activation, at
most $5.5$ per mark on tails by the balanced-split calculation.
Pay the other class by the ordinary block-class rule.
Including the paired red this costs at most $11+22+16.5$
on tails, as required.

\section{Putting the covers together}\label{sec:finish49}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix the normalized family and the source of each input as in
Section~\ref{sec:release}. All lists refer to this choice
throughout. We check that the estimates just proved apply to
one pair of covers.

First partition the singles into strong singles, fans and
weak singles as in Section~\ref{sec:single}. The regular
estimate of Lemma~\ref{lem:overlap-regular} applies to the
nonclosed regular singles. A remaining strong single is
closed or has no ordinary choice. For the fans first separate
the repeated paired reds. At a unique paired red apply the
special, reconfiguration and latent rules in the order given
in Section~\ref{sec:fans}. The remaining fans are $Y$ or $Z$.
Group $Z$ together with $G$ as in Section~\ref{sec:late}
before assigning the outstanding short requests.

For weak singles with two basic lengths at least two, or
three positive lengths with maximum at least two, the weak
patterns on p.~\pageref{guide:cases} give $I,P,O,M$. For lengths $m,1,0$ with
$m\ge2$, the short nonempty demand has no marked reserve.
If the empty demand grows, Section~\ref{sec:overlap-third}
treats it, referring the sole shared-red addition to $D'$
or $U$. Otherwise count the additions on the short demand.
Zero or one addition leads to $D',K,U$ as in
Section~\ref{sec:overlap-condition}, two additions to $U_2$
or Section~\ref{sec:overlap-multiple}, and three or more to
Section~\ref{sec:many-bases49}. Sections~\ref{sec:x49}
and~\ref{sec:priority49} cover singles with at most one
nonempty basic list.
The remaining lengths $1,1,1$ and $1,1,0$ are exactly those
of Section~\ref{sec:late}. A reference back to an earlier
payment rule uses that rule once for the indicated demands.

For the deterministic cover fix a threshold attaining at
least the mean net saving in the proof of
Lemma~\ref{lem:overlap-regular}. Together with the other
deterministic omissions it is valid by Section~\ref{sec:end}.
For the full cut use the common coin with tails probability
$11/29$. Make the assignments and requests before exposing
the vertex bits, in the order of Section~\ref{sec:combine49}.
The additional releases on heads are compatible by
Sections~\ref{sec:special} and~\ref{sec:fans}.
Every possible uncovered triangle now requires an active
contact of the original full coloring. A book contact is
handled at its single, including the joint purchases in
Section~\ref{sec:tickets}. A contact between singles is
protected by the regular priority rule, by the complementary
assignments at its ends or by an end retaining responsibility
for it. For marked contacts this uses Lemmas~\ref{assign}
and~\ref{guard} as in Section~\ref{sec:combine49}.
Thus the union of the purchases covers every triangle.

Let $H$ be $116$ times the expected cost of corrections in
the full cut and $L$ be $116$ times the expected saving on
further base releases. The allowance for corrections is one
per single, so $116F=116s-H+L$. Sum the preceding estimates.
Each transfer credits its recipient by the amount charged
to its requester, with any larger allowance at the requester
left unused. For each original released base,
Section~\ref{sec:tickets} combines all its uses against a
single allowance of $14$. Consequently
\[
                  H-L-44b\le 86s+14J_0 .
\]
Equivalently $44b+116F+14J_0\ge30s$, as required
in~\eqref{eq:overlap-target}. The comparison of
Section~\ref{sec:overlap-prices} now yields
\[
         160t\le392p+264d=392n-128d.
\]
Since $d=n-p\ge0$, this gives $20t\le49n$.
\end{proof}

\section{Additional savings from the distribution of the cut}
\label{sec:square-root}
The mean cost on heads cannot be too close to $t$.
If every vertex has the same bit, all support edges are bought,
so the excess is large at one particular string. An arbitrary
function of the bits could have a large value there and vanish
everywhere else. Here the count is a sum of local, integral
terms. We show that this forces a saving in the mean. What matters
is the number of bits consulted by one purchase once the other
random choices have been made. We use this observation on heads.

\begin{lemma}\label{lem:local-bills}
The comparison proving~\eqref{eq:overlap-target} can be made
with the following additional property. Conditional on heads
and on all randomness other than the vertex bits, there is an
upper count $U$ of the edges bought, valid at every bit string,
such that
\begin{enumerate}
\item the mean estimates hold after averaging these counts over all the choices,
\item $U$ is a sum of at most $C_1 n$ integer-valued functions,
each depending on at most $D_0$ bits, where $C_1=30$ and $D_0=21$,
and
\item $U\ge3n$ when all bits agree.
\end{enumerate}
\end{lemma}

\begin{proof}
Count the purchases specified by the rules, retaining separate
charges even for the same edge except where the proof explicitly
groups purchases or makes substitutions. Thus no buyer has to
inspect an arbitrary set of other purchases to check whether
an edge has already been paid for. A cancellation can be counted
as minus one on the specified event. Count each purchase
before any splitting of its price between two participants.
The transfers and prices themselves are absent from $U$.

Fix the enabled members, the assignments, the priorities,
the page choices and the coins used for sharing. On heads
all noncrossing block edges are bought. Thus marks need no
activation tests. A fixed purchase, a crossing or noncrossing
test and the activation test of one contact are each functions
of at most three bits. We specify how to handle variable
numbers of these tests. Extra protection will never change
the assignments at the opposite end.

\begin{enumerate}
\item In Lemma~\ref{lem:overlap-regular} take a demand
whenever crossing on both branches if $i+m+j\ge15$.
The omission term in $G_{ab}$ can then be replaced by
zero. Indeed $9m+4j+\gamma i$ alone reaches the minimum
required of the row. For $\gamma=2$ it is at least $30$,
more than $217/8$. For $\gamma=1$ the $E$ minimum is
$6371/448<15$, and in the $N$ row $i\le2$ forces
$m+j\ge13$. Apply this argument before averaging over
enabling. All other tests involve the two demand bits,
at most fourteen neighbor and request tips and at most
two book contacts. The comparison with a
neighbor uses its priority and its crossing status,
independently of whether that neighbor eventually omits
its own payment.
\item For a common red at repeated fans or a group of
$G,Z$, three members suffice to allow the full parity
price $58$ for the group. With two members the rule
tests at most four contacts. At $K$ a common label for
$l\ge3$ members can also be bought whenever it has the
required parity. Its cost per member is at most $58/3$,
less than $29-29/4$. Keep the original charge for the
possible extra mark. A singleton group uses just the
one possible obligation when its long payment may be
omitted. The permission and page tests at this stage
are fixed before the bits are sampled.
\item Outside the regular calculation of item~1, where
activation of one of $j$ incoming requests
on a long demand is tested, use the full crossing
payment on heads for $j\ge3$. In the estimates for
$Y$, the multiple-addition cases, growth on the third
demand, $X$ and $\mathcal C$, this costs at most $36$
against transfers of at least $9j$. At $Y$ use
$36-27=9$, at a demand receiving $9.75$ per request
use $36-3(9.75)=6.75$, and at $X$ add the $22$ for
tails to get $28.75$. At $\mathcal C$ use
$3(6.75)+3(4)+6.75=39$ with three options, and
$72-3(10.75)=39.75$ with four or more. The other
priority demands with a request already take the
crossing payment. The case of a single restricted
transfer needs no modification.
\item For a released base with at least nine uses
in Section~\ref{sec:tickets}, make all its $D'$ uses
collective and take the base whenever crossing on
both branches. This costs $58$. Each of the uses
contributes at least $5$ toward this expense, including
at least $13.5$ for a collective use at $D'$ after
its request allowance. Since $14+9(5)>58$, no cancellation, saving
or test at this base is necessary. The rule between
an individual and a collective user is unchanged.
For $k\le8$ uses the grouped purchase reads the two endpoints
of the base and the $k$ third vertices. Each conditional use
needs at most one further bit. In the mixed case fix the one
$G$ user whose saving we count. It needs the two further bits
at $y,w$ in place of a conditional test. The other $G$ users
need only their base contacts. Thus $2+k+(k+1)\le19$ bits
suffice. In the reciprocal substitution there are three users,
two conditional tests and at most one further bit to check
inactivity of the addition on the shared red. This takes
$2+3+2+1=8$ bits. Count the purchase and the saving of one
together, giving zero increment on the substitution event.

An individual user from $D'$ occupies one of the eight places,
so there are at most seven conditional tests and no $G$ user.
Allowing one more bit to test inactivity of the request gives
$2+8+7+1=18$ bits. Even including all three request vertices
gives at most $21$. Charge the individual ends separately.
The extra purchase when neither base contact activates uses
only the two contacts and the request. The status of each end
as individual or collective is fixed in advance, so no test
at one base requires a cancellation test at another.

For the restricted transfer in Section~\ref{sec:dprices},
when $c=y$ record a saving of one on the joint activation
of $A,J$. This is the same integer saving for all three
possible ways of protecting $E$. One need not determine
from these bits which edge protects $E$, since its charge
is retained in every case.
\end{enumerate}

For clarity we detail the remaining list-size bounds on heads.
The Hall rule uses a pair of choices, each charged on parity,
with block classes already covered. At strong singles outside
the regular calculation and at long demands protected without
restriction the purchase is on crossing. The unchanged short
lists at $P,O,M$ and the paired-red rules at $D',Z,G$ use
only the stated designations, at most four per single.
The split tests at $U,U_2$ involve at most three slots besides
the short contacts, the specified long base and any
prepayments. At two additions the lists receiving individual
treatment have at most four options and three basic contacts.
At three or more additions the other demand has length at
most three, and four or more exterior additions are handled
by a crossing payment. The growth cases on the third demand
use their named contacts and the incoming tests already
bounded above. With at most one nonempty basic list the $X$
estimate tests at most two additional basic contacts, and
the option estimates test the bounded lists at
$\mathcal B,\mathcal P,\mathcal L$ or pay an entire option
demand on crossing at $\mathcal C$ when there are at least
four options. With basic lengths $1,1,1$ or $1,1,0$ the
large lists are paid on crossing or by the two Hall choices.
The other rules use individual contacts on the short lists
and at most four options in the bounded cases.

In item~1 this gives at most $2+14+2=18$ bits, since
each tip adds at most one bit to the demand endpoints.
For a bounded list of up to seven contacts (four options
and three basic contacts) even counting three bits per
contact gives $21$. At $U$ use one count for the short purchases and
one for the long purchase. Without an exterior base the latter
tests at most three unpaid slots. With an exterior base there
is at most one such slot, and we test also the base contact
and the two short contacts $A,J$. Even allowing four endpoint
bits for each of these four tests gives $16$. Parity payments on whole demands are counted separately
when the list is long. Sharing a priority or a coin adds no
vertex bits. Whenever a local set of purchases uses at most
$21$ bits we can count its size as one integer term.

We give the term count explicitly, using $s\le p\le n$.
In the short-request rules count at most four terms for each
$D'$, allowing the long edge, the request, the accompanying
contact and a joint saving. At $G,Z$ with repeated red count
one long purchase per member and one red per group of size at
least two. At other $G,Z$ count at most two per member, grouping
the short purchases. For the other singles in these calculations
separate the purchases used in the substitutions of
Section~\ref{sec:tickets} from those retained afterwards.
On each side allow six terms per single. Indeed the local
count and up to five individual basic designations suffice.
The separate rules at $U$ use two counts and those for
multiple additions at most four. At $U_2$ there are the
basic short contact and two long contacts. The case of
Section~\ref{sec:overlap-third} using the class-$P$ pair $A,B$
also tests $C$. In each of these two cases three tests of at
most four bits fit in one count. For the other growth rules
on the third demand separate the short, long and individual
basic purchases. The classes are disjoint, so each single contributes
at most $6+6=12$ terms, for a total of at most $12s\le12n$.

Allow one further term per single with at most one nonempty
basic demand in Section~\ref{sec:x49}, hence at most $n$.
Allow one per released base and three per paired request
(the two ends and their joint adjustment). If there are $u$
pairs, then $u\le s$ by their distinct first members. Since $J_0\le a$ and $a+s=p\le n$,
we have $J_0+3u\le a+3s=p+2s\le3n$. This brings the count to $16n$.

At $Y$ count the long and paired-red purchases together, and at $K$
the common labels and possible extra marks, at most $2n$
terms together. The special and latent fans and the remaining
early weak rules ($I$ and the ordinary designations) use
one local count each, at most $n$ in all. The simple crossing
rules, grouped fans and reconfigurations use at most two,
three and two terms per member respectively, at most $3n$
in all. The regular singles use at most two demand terms each.
This gives at most $(16+2+1+3+2)n=24n$ correction terms.
The initial purchases require one term per edge of $O^+$
and one per remaining compulsory base. A book contributes
at most six, since a book contributing a sixth edge has no
compulsory base. Thus these terms number at most
$3s+6a\le6n$, giving $30n$ altogether.

One may also fix the auxiliary choices by averaging before
exposing the vertex bits. Choose a joint outcome for which
the conditional mean cost, still averaging over both branches
and the vertex bits, is at most the original mean. This uses
one choice for the two branches and preserves the comparison.

Finally on heads even the additional releases take the
base when noncrossing. When all bits agree every edge of
$O^+$ is bought. In fact the original supports alone have
$3s+5a\ge3p+a\ge3n$ edges, by comparison with a maximum
packing. This proves the lemma.
\end{proof}

A \emph{fair sign} takes the values $+1$ and $-1$ with probability
$1/2$ each. We represent a bit $b$ by the sign $2b-1$.
For a function $g$ of these signs and a real number $r\ge1$ write
$\|g\|_r=(\mathbb E|g|^r)^{1/r}$.

\begin{lemma}\label{lem:sign-test}
Let $f$ be a nonnegative function of $m$ independent fair signs
and let $D_0$ be a positive integer.
Suppose it is a sum of integer-valued functions each depending
on at most $D_0$ signs. Then
\[
             \mathbb E f\ge 3^{-D_0}2^{-D_0/2}
                               \sqrt{f(1,\ldots,1)}.
\]
\end{lemma}
\begin{proof}
We call a polynomial multilinear when no variable has exponent
greater than one in a monomial. Its degree is the largest number
of variables in a monomial with nonzero coefficient. For each subset
$I$ of the $m$ coordinates put $\chi_I(x)=\prod_{i\in I}x_i$,
with $\chi_\varnothing=1$. Since $x_i^2=1$, in $\chi_I\chi_J$
only the coordinates in exactly one of $I,J$ remain. Each has
mean zero and the signs are independent. Thus
$\mathbb E(\chi_I\chi_J)$ is one if $I=J$ and zero otherwise.
These $2^m$ functions form an orthonormal basis of the space of
real functions on the $2^m$ possible strings, for the inner
product $(u,v)\mapsto\mathbb E(uv)$. In particular
$f=\sum_I a_I\chi_I$ with $a_I=\mathbb E(f\chi_I)$.

The coefficient of $\chi_I$ in a summand of $f$ vanishes
if $I$ contains a coordinate outside that summand. Otherwise the coefficient
is the average of integers over at most $D_0$ signs, so belongs to
$2^{-D_0}\mathbb Z$. Thus $f$ is a multilinear polynomial of
degree at most $D_0$ whose coefficients $a_I$ satisfy
\[
   \|f\|_2^2=\sum_I a_I^2\ge2^{-D_0}\sum_I|a_I|
                         \ge2^{-D_0} f(1,\ldots,1).
\]

We include the elementary fourth-moment argument for
the following special case of Bonami's inequality~\cite{bonami}. For any multilinear
polynomial $g$ of degree at most $k$ one has
$\|g\|_4\le3^{k/2}\|g\|_2$.
This is immediate for constants. For $k\ge1$, induct on the
number of signs by writing $g=u+x_iv$, where $u,v$ use only the
other signs and have degrees at most $k,k-1$ respectively.
Then $\|g\|_2^2=\|u\|_2^2+\|v\|_2^2$. Averaging over $x_i$,
using $\mathbb E(u^2v^2)\le\|u\|_4^2\|v\|_4^2$ by
Cauchy--Schwarz and applying the induction hypothesis gives
\[
 \begin{aligned}
 \mathbb E g^4
 &=\mathbb E(u^4+6u^2v^2+v^4)\\
 &\le 3^{2k}\bigl(\|u\|_2^4+2\|u\|_2^2\|v\|_2^2
                         +\|v\|_2^4/9\bigr)
 \le 3^{2k}\|g\|_2^4 .
 \end{aligned}
\]
For any real function $g$, Cauchy--Schwarz gives
\[
  (\mathbb E |g|^2)^2\le \mathbb E|g|\,\mathbb E|g|^3,
  \qquad
  (\mathbb E |g|^3)^2\le \mathbb E|g|^2\,\mathbb E|g|^4 .
\]
Combining these and cancelling the common factor when $g$ is
nonzero gives $\|g\|_2\le\|g\|_1^{1/3}\|g\|_4^{2/3}$.
Taking $g=f$ and using the fourth-moment bound yields
$\|f\|_2\le3^{D_0}\|f\|_1$. Since $\|f\|_1=\mathbb E f$,
the first estimate proves the claim.
\end{proof}

\begin{theorem}\label{thm:general-root}
Let $G$ be a finite simple graph. Among the feasible families of maximum
score, let $p$ be the minimum number of groups and set $d=\nu(G)-p\ge0$.
Then, with $c=9/(3^{21}2^{11})$,
\[
        20\tau(G)\le49\nu(G)-16d-c\sqrt{\nu(G)} .
\]
\end{theorem}
\begin{proof}
Take $n>0$, since the zero case is immediate. Fix the
auxiliary randomness conditional on heads. Apply
Lemma~\ref{lem:sign-test} to $f=U-t$, with bit values encoded
by signs. This is nonnegative since $U$ bounds the size
of an actual cover from above. At the constant string we have
$U-t\ge3n-t\ge n/2$ by the proof of
Lemma~\ref{lem:local-bills} and Theorem~\ref{main}. Hence
\[
      \mathbb E U-t\ge
       \eta\sqrt n,\qquad
      \eta=3^{-D_0}2^{-(D_0+1)/2}.
\]
Average over the fixed choices. The tails count is always at
least $t$, so the full cut row can use $t+(18/29)\eta\sqrt n$
on the left. Its multiplier is $116$. The comparison gives
\[
                 160t+72\eta\sqrt n\le392n-128d,
\]
which gives $c=9\eta=9/(3^{21}2^{11})$ since $D_0=21$.
\end{proof}

In particular, recall that $\kappa$ is the number of components of the
graph on the triangles of $G$ in which two triangles are adjacent
when they share an edge. The union of the triangles of one
component contains no triangle of another component. Packings,
covers and optimal families can therefore be treated separately
on these edge sets. The maximum score and, subject to it, the
minimum group count are both additive, so $d$ is additive too.
By integrality the positive saving is at least one on each
nonempty component. Thus
\[
                   20t\le49n-16d-\kappa .
\]

\subsection{A saving depending on the degrees}
The preceding argument can be strengthened when few of the
support edges are incident with any small set of vertices.
For $n>0$ let $r$ be the minimum size of a vertex set incident
with at least $n/4$ edges of $O$, counting each edge just once.
This parameter refers to the optimized family after normalization.
Since $|O|\ge3n$, we may select one endpoint of each of
$\lceil n/4\rceil$ distinct edges in $O$. Hence
$1\le r\le\lceil n/4\rceil\le n$. If $\Delta$ is the maximum
degree in $G$, a set of $r$ vertices meets at most $r\Delta$
edges, giving $r\ge n/(4\Delta)$.

A related use of multilinear polynomials to improve the mean
of a random assignment occurs in Håstad's work on constraints
with bounded occurrences~\cite{hastad}. Here we need a lower
bound on the mean of a nonnegative polynomial from one value.
We give the argument since both the direction of the estimate
and the way we bound the occurrences matter.

\begin{lemma}\label{lem:gradient}
Let $g$ be a nonnegative multilinear polynomial on independent
uniform signs, of degree at most $D\ge1$. Suppose each sign occurs
in at most $R$ monomials with nonzero coefficients, where $R\ge1$.
Then
\[
          \mathbb E g\ \ge\ \frac{3^{-3D}}{8R}\,g(1,\ldots,1).
\]
\end{lemma}
\begin{proof}
Write $\mu=\mathbb E g$ and let $A$ be the sum of the absolute
values of the nonconstant coefficients. For each variable $x_i$
write $g=u_i+x_i v_i$ where $u_i,v_i$ are independent of $x_i$.
By the fourth-moment and interpolation estimates in the proof
of Lemma~\ref{lem:sign-test}, and by Cauchy--Schwarz,
\[
 \mathbb E|v_i|\ \ge\ 3^{-D}\|v_i\|_2
 \ \ge\ \frac{3^{-D}}{\sqrt R}\sum_{I\ni i}|a_I|,
\]
where $a_I$ is the coefficient indexed by $I$. Here $v_i$
may have either sign. Summing gives at least $3^{-D}A/\sqrt R$.

Start with uniform signs $x$. Put $\operatorname{sgn}(t)=1$
for $t\ge0$ and $-1$ otherwise. Independently for each coordinate,
with probability $\rho\in[0,1]$ replace $x_i$ by
$-\operatorname{sgn}(v_i(x))$. All decisions use the original
signs. Write $h_i$ for the change in sign value. Conditional
on the original signs,
\[
 \mathbb E[h_i v_i(x)\mid x]=-\rho\bigl(|v_i(x)|+x_i v_i(x)\bigr).
\]
In the expansion of $g(x+h)$ the linear terms in $h$ sum to
$\sum_i h_i v_i(x)$. Their total expectation is
$-\rho\sum_i\mathbb E|v_i|$, since $\mathbb E x_iv_i=0$.
For a monomial of degree $k$ the remaining terms involving
at least two changes have total expected absolute value at most
\[
                 \sum_{j=2}^k\binom kj (2\rho)^j\le 3^D \rho^2
\]
before multiplication by its coefficient. Indeed $|h_i|\le2$, and any specified $j$ changes
require $j$ independent replacement coins to succeed. For the
last inequality use $\rho^j\le\rho^2$ and the binomial theorem.
Consequently
\[
 0\le\mathbb E g(x+h)\le
       \mu-\rho\,3^{-D} A/\sqrt R+3^D \rho^2 A .
\]
Set $\rho=3^{-2D}/(2\sqrt R)$ to obtain
$\mu\ge 3^{-3D}A/(4R)$. Since $g(1,\ldots,1)\le\mu+A$,
the lemma follows.
\end{proof}

\begin{corollary}\label{cor:spread}
Let $G$ be a finite simple graph with $n=\nu(G)>0$ and
maximum degree $\Delta$. Fix any normalized optimal family with
$p$ groups and support $O$. Put $d=n-p$ and let $r$ be the minimum
number of vertices meeting at least $n/4$ distinct edges of $O$.
Then, with $c_1=9/(32\cdot30\cdot21\cdot2^{21}\cdot3^{63})$,
\[
   20\tau(G)\le49n-16d-c_1r.
\]
In particular, $\tau(G)\le \bigl(49/20-c_1/(80\Delta)\bigr)\nu(G)$.
\end{corollary}
\begin{proof}
Fix the auxiliary choices on heads as above. By
Lemma~\ref{lem:local-bills} the count $U$ has at most $C_1n$
terms on at most $D_0$ bits each, with $C_1=30$ and $D_0=21$.
Thus the sum of the degrees of the distinct nonzero monomials
in $f=U-t$ is at most $C_2 n$, where
$C_2=\max\{1,C_1D_0 2^{D_0}\}$. Put $R=C_2 n/r$ and
let $X$ consist of the variables appearing in more than $R$
monomials. Then $|X|<r$. Average $f$ over the signs in $X$,
leaving a nonnegative polynomial $g$ in the other signs.
This deletes all monomials involving any sign in $X$, so the
remaining occurrence counts are at most $R$.

When the remaining signs all agree, fewer than $n/4$ edges
of $O$ have an endpoint in $X$. Every other edge of $O$ is
noncrossing and bought on heads, regardless of the signs in $X$.
Since $|O|\ge3n$ and $t\le49n/20$, we obtain
$g(1,\ldots,1)\ge n/4$. Lemma~\ref{lem:gradient} now gives
\[
              \mathbb E f=\mathbb E g
                  \ge \frac{3^{-3D_0}}{32C_2}\,r.
\]
Average and use the same multipliers as in the proof of
Theorem~\ref{thm:general-root}. This gives the result with
$c_1=9\cdot3^{-3D_0}/(32C_2)$. The last assertion follows from
$d\ge0$ and $r\ge n/(4\Delta)$, since $\Delta>0$.
\end{proof}

For $n>0$, taking the largest of the savings in Theorem~\ref{thm:general-root},
the component inequality and Corollary~\ref{cor:spread}, and
dropping the nonnegative term $16d$, gives the bound in the abstract.

\paragraph{Combining the improvements.}
We can also retain two explicit terms. Let $J_0$ count the
original releases and $k_0$ the inputless blocks, as in
Section~\ref{sec:overlap-prices}. Let $\mathcal V$ denote the
nonclosed regular singles. For $n>0$ the same family gives
\begin{equation}\label{eq:combined-savings}
\begin{aligned}
20t\le{}&49n-16d-\frac{11}{2}(J_0+k_0-D)
                  -\frac{|\mathcal V|}{32}\\
        &\hspace{30mm}{}-\max\{c\sqrt n,c_1 r\}.
\end{aligned}
\end{equation}
Indeed the two rows in Section~\ref{sec:overlap-prices} discarded
$44(J_0+k_0-D)$ units. In the five rows of
Lemma~\ref{lem:overlap-regular} the sums of the two minima
exceed $30+\gamma K$ by
\[
  \frac{1193}{1344},\quad\frac{19}{40},\quad\frac{29}{80},
                  \quad\frac{41}{64},\quad\frac14
\]
respectively. Thus the excess at $S\in\mathcal V$ after
averaging is at least
$p_S/4+(14-2\gamma p_S)(1-p_S)\ge1/4$.
The modification in Lemma~\ref{lem:local-bills} preserves
the same minima. Retain these terms in each comparison
and divide by eight to get the displayed inequality.
For $n=0$ the cover and packing numbers are both zero.

\Needspace{18\baselineskip}
\section*{Formal verification}\label{sec:formal}
The Lean~4 proof and a guide matching all 38 numbered results
to their formal statements are available at
\url{https://github.com/shiruilin2026/tuza-lean}.
We checked the following results in
\href{https://github.com/shiruilin2026/tuza-lean/tree/21e0ce4660bb68af8eec0144fdadbaab7fda9710}{revision \texttt{21e0ce4}} using Lean and Mathlib 4.35.0.

\begin{itemize}
\item \href{https://github.com/shiruilin2026/tuza-lean/blob/21e0ce4660bb68af8eec0144fdadbaab7fda9710/Tuza/Manuscript.lean#L135}{\texttt{Tuza.tuza49}} proves the integer form of Theorem~\ref{main}.
\item \href{https://github.com/shiruilin2026/tuza-lean/blob/21e0ce4660bb68af8eec0144fdadbaab7fda9710/Tuza/CombinedAbstract.lean#L14}{\texttt{Tuza.combined\_abstract\_bound}} proves the bound in the abstract
with the same constants for all graphs.
\item \href{https://github.com/shiruilin2026/tuza-lean/blob/21e0ce4660bb68af8eec0144fdadbaab7fda9710/Tuza/Manuscript.lean#L101}{\texttt{Tuza.Manuscript.all\_graphs}} includes the refined estimate~\eqref{eq:combined-savings}.
\end{itemize}
The formal proof uses Mathlib's separation theorem for the
duality argument in Section~\ref{sec:overlap-prices} and fixes
auxiliary choices by averaging as in Lemma~\ref{lem:local-bills}.

Run \verb|lake build Tuza| and \verb|lake env lean Verify.lean|
to build the proof and check its dependencies. The only axioms
used are propositional extensionality, classical choice and
quotient soundness. The command \verb|lake env leanchecker --fresh Tuza|
replays the proofs in a fresh environment.

\section*{How AI was used}
Ruilin Shi selected the problem, supplied the initial manuscript
and directed the search for a smaller coefficient. OpenAI's Codex
developed much of the argument, including the comparison of the two
covers, the joint treatment of corrections at a released base and
the estimates for the additional savings. The paper builds on the
author's earlier AI-assisted work on book exchanges.

Codex drafted and revised the text, searched the literature, checked
selected exchanges and numerical inequalities, and reviewed the
proof. It then formalized the argument in Lean~4 and revised the
manuscript to give explicit constants and to describe the choices
used in the formal proof. Google's Gemini reviewed the manuscript
and an earlier version of the formalization. Codex checked the
revisions against the Lean statements. The paper remains
unrefereed.

\clearpage
\appendix
\section{Guide to the contact lists and costs}\label{app:guide}

\noindent\textbf{Reading the lists.}
A triple records the numbers of basic tips on the three edges
of one single, usually in decreasing order. An addition is a
contact present only in the full coloring. It uses a released
base, a mark, or both. A marked reserve uses a mark and no
released base. An exterior option uses a released
base and a red edge outside $O^+$. The red class of a contact
is determined by its exterior red edge or the block of its mark.

\medskip\noindent\textbf{First decision.}
Apply the tests in Section~\ref{sec:single} before using the
weak cases below. A strong single is closed if its unused edge
$h_S$ joins the tips of an ordinary book. An ordinary choice
on $h_S$ completes it to a triangle using spokes of two
different ordinary books. At a fan the short lists have the
same sole tip and the long list has at least three tips.

\begingroup\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.38}
\medskip\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.21\linewidth}p{.685\linewidth}r@{}}
\toprule
Case & Distinguishing test or rule & Page\\
\midrule
Strong & Closed singles use a further release. For a nonclosed
single with no ordinary choice, omit $h_S$. & \pageref{sec:special}\\
$\mathcal V$ & Nonclosed with an ordinary choice. Type $0,1,2$
counts demands with a basic spoke contact. & \pageref{lem:overlap-regular}\\
Fan & Group repeated paired reds first. For a unique red check
the special release, change of book and latent omission. & \pageref{sec:fans}\\
$Y$, $Z$ & Remaining fans have either two spoke partners in
distinct books ($Y$) or two single partners ($Z$). & \pageref{guide:Y}\\
\midrule
Weak $2,2,0$ or\newline $2,1,1$ & $I$ protects every incidence.
$P$ has two short designations. $O$ treats four contacts.
$M$ has equal short tips and at least one short spoke. & \pageref{guide:cases}\\
Weak $m,1,0$ & For $m\ge2$ write $f,g,h$ in this order and
let $A$ be the basic contact on $g$. Check growth on $h$
first. If the only addition off $f$ is on $h$ and shares
the red of $A$, use $D'$ or $U$. & \pageref{sec:overlap-third}\\
$D'$ & A single partner at $A$, with zero or one addition on
$g$ when $h$ stays empty. & \pageref{sec:dprices}\\
$K$, $U$, $U_2$ & A spoke partner at $A$ with $h$ still empty.
Use $K$ for no addition or one marked addition on $g$,
$U$ for one exterior addition and $U_2$ for two additions.
& \pageref{guide:K}\\
Further cases on $g$ & Two additions with a single partner at
$A$, or at least three additions with either partner.
& \pageref{sec:overlap-multiple}\\
Weak $m,0,0$ & Include $m=0$. For $m>0$ test first for
$X$, with base contacts in different red classes on $g,h$.
& \pageref{sec:x49}\\
$\mathcal B,\mathcal C,\mathcal L,\mathcal P$ &
Count exterior options on $g$. Two give $\mathcal B$,
at least three give $\mathcal C$. In $\mathcal L$ one option
occurs with at least two marked base contacts on $g$.
In $\mathcal P$, $g,h$ have one option each with a common red. & \pageref{sec:priority49}\\
Weak $1,1,1$ or\newline $1,1,0$ & In the first triple an addition to either list of the
equal-tip pair gives class $G$. Group its paired red
with those of $Z$ before making requests. & \pageref{sec:late}\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip\noindent\textbf{Local names.}
In this table $O$ and $G$ label cases. In the definition
of the optimized family $O$ is the union of the supports
and $G$ is the ambient graph. The structural class
$\mathcal U$ in Section~\ref{sec:tiers} includes $U$, $U_2$
and the members of $K$ with a marked addition.

\clearpage
\subsection*{Converting probabilities to costs}

The final comparison gives weight $44$ to the deterministic
cover and $116$ to the cut cover. The common coin gives
probability $18/29$ to heads and $11/29$ to tails. A cost in
the table is the contribution to the weighted sum if the
purchase is made on the indicated branch or branches.
For example, a specified contact is active with probability
$1/4$ given heads, so buying one edge on its activation
there costs $116(18/29)(1/4)=18$.

\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Event for a purchase of one edge & Heads & Tails & Both\\
\midrule
Always & $72$ & $44$ & $116$\\
A fixed edge has a prescribed crossing status & $36$ & $22$ & $58$\\
One specified contact is active & $18$ & $11$ & $29$\\
At least one of two tips on one demand activates & $27$ & $16.5$ & $43.5$\\
The first of those tips alone activates & $9$ & $5.5$ & $14.5$\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip\noindent\textbf{Which account pays?}
Section~\ref{sec:overlap-prices} starts with one expected
correction per single. Saving $30$ of its $116$ units leaves
$86$. For example, after protecting a long demand whenever
it crosses on either branch, $86-58=28$ units remain.
An omission in the deterministic cover saves $44$ before
paying for any replacement edges. A further release on heads
saves $36$ when it replaces a compulsory purchase by a
noncrossing purchase.

\medskip\noindent\textbf{Contacts between singles.}
The incidence at one end of a contact is its occurrence at
that single. A designation specifies which incidence may
receive permission to omit a payment. Its opposite end then
protects the activation. A transfer for this protection is
added at the requester and subtracted at the recipient.
The following entries refer to the particular requests
admitted in the cited rules. A proof may reserve more
units than the minimum needed.

\begingroup\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.38}
\medskip\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.21\linewidth}p{.685\linewidth}r@{}}
\toprule
Recipient or rule & Amounts in the weighted sum & Page\\
\midrule
$\mathcal V$ & $9$ for both branches or $4$ for heads alone
when enabled, zero when disabled. & \pageref{lem:overlap-regular}\\
$K$ & To protect the long demand allow $1$ with no
addition or $14/3$ with a marked addition. & \pageref{guide:K}\\
$U$, $Y$ & At $U$ allow $8.5$. At $Y$ allow $9$
per incoming request (p.~\pageref{guide:Y}). & \pageref{guide:U}\\
$\mathcal B,\mathcal P,\mathcal L,\mathcal C$ &
For the ordinary short request in Section~\ref{sec:dprices}
allow $7.5$, $7.5$, $0.75$ and $12$, respectively.
& \pageref{sec:dprices}\\
$D'$, $Z$, $G$ & Paired requests or a common red can
change the rule. Check the restricted $D'$ transfer when a
single light use accompanies it. & \pageref{sec:dprices}\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip\noindent\textbf{Uses of a released base.}
Section~\ref{sec:tickets} pools the uses at one original
release. The base gets a single allowance of $14$ units.
A light use contributes $6.75$ on heads. A conditional use
pays for activation with its basic spoke contact inactive,
contributing $5$ for heads or $7.5$ for both branches.
The separate $14$ from a $G$ requirement comes from its
single. Section~\ref{sec:combine49} orders the choices before
the vertex bits are sampled, and Section~\ref{sec:finish49}
sums the accounts.

\end{document}